\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tikz,array,enumitem}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr,needspace}
\definecolor{ink}{RGB}{19,48,70}
\definecolor{teal}{RGB}{0,86,87}
\usepackage[colorlinks,linkcolor=teal,urlcolor=teal,citecolor=teal,bookmarksnumbered,
 pdftitle={Counting prices in generalized n-fold integer optimization}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}

\newcommand{\Z}{\mathbb Z}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\rank}{\operatorname{rank}}

\hypersetup{pdfauthor={Klaus Jansen, Bj\"orn Schumacher},pdftitle={Running-time upper bounds for generalized n-fold integer programs}}
\title{\bfseries\color{ink}Running-time upper bounds for generalized $n$-fold integer programs\\[5pt]\large\mdseries Price restrictions, separate coefficient caps and exact optimization}
\author{Klaus Jansen \quad Bj\"orn Schumacher\\[3pt]{\small Department of Computer Science, Kiel University, Germany}\\{\small\texttt{kj@informatik.uni-kiel.de}\quad\texttt{bsch@informatik.uni-kiel.de}}}
\date{}
\begin{document}
\maketitle
\numberwithin{equation}{section}
\noindent\textbf{Proof status.} The manuscript includes the entire proposed main proof. The internal audit verifies selected local and arithmetic steps, not the global simultaneous continuation, saved-margin persistence, projection and optimization arguments. The sharper asymmetric estimate uses the checked few-row theorem of~\cite{JS}, denoted (F$_{\rm lin}$); (F) denotes its stronger form. We use both as external results, distinct from the remaining checks of our new proof. The results are not presented as independently certified.
\begin{abstract}
Consider bounded generalized $n$-fold integer programs with $r$ linking rows, at most $s$ local rows per brick, and entry bounds $a=\max(1,\Delta_A)$ and $b=\max(1,\Delta_D)$.
For polynomial input dependence, the bound of Chen, Huang, Mao and Zhang~\cite[Eq.~(5.2)]{CH} already implies $f(r,s)a^{O(r)}b^{O(rs)}$. Building on Jansen's independently developed price-restriction approach~\cite{KJ}, we ask how large the factor depending on the rows must be.
For linear costs the price construction targets
$2^{O(rk\log(2k)+\mathbf1_{\{r<s\}}s\log^2(2s))}a^{O(r)}b^{O(rs)}|I|^{O(1)}$, where $k=\max(2,r,s)$. The sharper estimate for $r<s$ uses the checked linear few-row bound (F$_{\rm lin}$). The earlier few-row theorem contradicts the ILP and Strong ILP conjectures of Rohwedder and W\k{e}grzycki (ITCS 2025); the balanced price construction targets a subcubic row exponent for $n$-fold ILP. We give all main proof steps, including feasibility, continuation, counting, mixed coefficients and optimization at arbitrary precision. Secondary input reductions are deferred to the supplement. We also retain the independent augmentation algorithm of~\cite{JS} with explicit coefficient powers for linear and convex objectives and extend its accounting to separate row caps.
\end{abstract}
\section*{Introduction and related work}
\addcontentsline{toc}{section}{Introduction and related work}
An $n$-fold integer program divides the variables into bricks. Each brick satisfies its local equations, and a common set of linking equations couples all bricks. We consider the generalized model, in which the matrices and widths can vary across bricks.

\paragraph{Algorithms for $n$-fold and block-structured IP.}
De Loera, Hemmecke, Onn and Weismantel~\cite{DLOW} proved polynomial-time solvability for fixed repeated blocks. Hemmecke, Onn and Romanchuk~\cite{HOR} obtained cubic dependence on the number of bricks in that setting. Knop, Kouteck\'y and Mnich~\cite{KMn} developed algorithms for the combinatorial model with a local cardinality constraint. For variable blocks, Eisenbrand, Hunkenschr\"oder and Klein~\cite{EHK} used the Steinitz lemma to bound Graver elements. Kouteck\'y, Levin and Onn~\cite{KLO} developed strongly polynomial algorithms based on Graver-best augmentation. Eisenbrand et al.~\cite{EHKLO} developed a broader augmentation framework in terms of treedepth that also covers separable convex objectives.

Jansen, Lassota and Rohwedder~\cite{JLR} used color coding to obtain near-linear dependence on the number of variables for fixed matrix parameters, with a separate factor for the bit lengths of the numerical data. Cslovjecsek, Eisenbrand, Hunkenschr\"oder, Rohwedder and Weismantel~\cite{CEHRW} developed strongly polynomial and near-linear algorithms in the arithmetic-operation model using a relaxation over the local integer hulls. Hunkenschr\"oder, Kouteck\'y, Levin and Vu~\cite{HKLV} obtained near-linear comparison bounds for sparse separable convex integer programs with fixed coefficient bound and dual treedepth. Cslovjecsek et al.~\cite{CKLPP} allow arbitrary linking entries when all linking blocks coincide, by parameterizing the block dimensions and local entry bound.
See Hunkenschr\"oder et al.~\cite{Lower} for conditional running-time lower bounds and unconditional Graver norm lower bounds.

\paragraph{Integer programming with few equations.}
Papadimitriou~\cite{Pap} gave an early pseudopolynomial algorithm for nonnegative standard-form integer programs. Eisenbrand and Weismantel~\cite{EW} used Steinitz-based proximity to obtain a running time of $(mD)^{O(m^2)}$ times a polynomial encoding factor for finite boxes, where $m$ is the row count and $D$ bounds the entries. Jansen and Rohwedder~\cite{JR} improved the algorithms for nonnegative standard form and linked the running times to Boolean and min-plus convolution. Rohwedder and W\k{e}grzycki~\cite{RWS} gave a polynomial-space algorithm in standard form. For bounded variables, recent work by Chen, Mao and Zhang~\cite{CMZF,CMZB} and Chen, Lian, Mao and Zhang~\cite{CLMZ} improves the coefficient powers with the row count fixed, for feasibility and linear optimization. In this paper it is important to track the row factor explicitly.
Knop, Pilipczuk and Wrochna~\cite{KPW} gave complementary conditional lower bounds.

\paragraph{Hexagon results and the present bound.}
The first step in the price-restriction approach was the independently developed, sole-authored Hexagon preprint of Jansen~\cite{KJ}. For balanced row counts $r=s=k$ and common cap $\Delta$, it reports the bound
\[
  (k+\Delta)^{O(k^2\log(2k)/\log\log(4k))}+|I|^{O(1)}.
\]
Here the near-quadratic power is an exponent of $k+\Delta$. At constant $\Delta$ it gives a factor $2^{O(k^2\log^2(2k)/\log\log(4k))}$ when written as a power of two.

The few-row preprint of Jansen and Schumacher~\cite{JS} contributes two further results. Its Theorem~1 supplies the few-row solver and gives the refutation of the ILP and Strong ILP Hypotheses of Rohwedder and W\k{e}grzycki~\cite{RW}. Its Theorem~2 is a Graver augmentation algorithm for generalized $n$-fold programs with linear or separable discrete convex objectives. With $d=r+s$, its running time is
\[
  2^{O(d\log^2(2d)+r^2s\log(rs+2))}
    \Delta^{2r(r+1)(s+1)}|I|^{O(1)}.
\]
This gives a coefficient exponent linear in $s$ for fixed $r$.

Chen, Huang, Mao and Zhang~\cite{CH} use the few-row theorem in their generalized $n$-fold algorithms. Their coefficient exponent is $O(rs)$ with an unspecified computable factor $f(r,s)$. The present paper develops Jansen's price-restriction approach and draws on the input reductions and price comparisons of Chen et al. It gives a proposed factor of $2^{O(k^2\log(2k))}$ at $r=s=k$ and constant entries and separates the caps on linking and local entries. The independent verification still required for the proposed bound is described above.

\noindent\textit{Convention.} We count the explicit binary encoding length $|I|\ge2$, including the objective. Unless a different local meaning is stated, $L=|I|$. All logarithms have base two. Matrix entry bounds are absolute values, increased to at least one.

\paragraph{Guide to the proof.} Sections 1--15 give the complete feasibility argument, including all parameter choices. Sections 16--25 extend it to arbitrary rational linear objectives. Section 26 gives consequences and an independent augmentation algorithm; Section 27 proves a separate few-brick bound. The secondary results on input processing, alternative row regimes and stronger scaling hypotheses are not used in the main derivation. The local price lemma can be read independently. For the main algorithm, first read the invariant and the two algorithms below, then follow the numbered proof sections.
\section*{Principal running times}
Let $a=\max(1,\Delta_A)$ and $b=\max(1,\Delta_D)$ and write
\[
 k=\max(2,r,s),\quad P=r\log(2ra)+rs\log(2sb),\quad
 E=rk\log(2k)+\mathbf 1_{\{r<s\}}s\log^2(2s).
\]
Here $a$ bounds the linking coefficients and $b$ bounds the local coefficients. Set $\Delta=\max(a,b)$ and $\Gamma=a^rb^{rs}$. The following three comparisons use different information about the input.
\begin{description}
\item[Arbitrary input.] Using (F$_{\rm lin}$) when $r<s$, Theorem~\ref{th:full} gives
$2^{O(E)}\Gamma^{O(1)}|I|^{O(1)}$.
\item[Independent augmentation bound.] Proposition~\ref{prop:jsaug} gives the explicit separated powers $a^{2r(r+1)}b^{2rs(r+1)}$ with row factor $2^{O((r+s)\log^2(2(r+s))+r^2s\log(2rs))}$, using (F), for linear and separable discrete convex objectives.
\item[Few bricks.] Using (F), for $m=r+ns$ and any fixed $0<\eta\le1$, Proposition~\ref{fewordinary} gives
\[
 2^{O_\eta(m\log^2(2m))}(a^rb^{ns})^{1+\eta}|I|^{O_\eta(1)}.
\]
The term $ns$ can be much smaller than $rs$.
\end{description}
\paragraph{Few-row theorem (F).}
For each fixed $0<\eta\le1$, the checked theorem of~\cite[Theorem~1]{JS} gives integer optimization in a finite box with $m$ equations of absolute entry bound $D\ge 1$ in deterministic time
\[
  2^{O_\eta(m\log^2(2m))}D^{(1+\eta)m}|I|^{O_\eta(1)} .
\]
This holds for linear costs and, where specified, separable discrete convex costs with exact value oracles, counting the cost and bit length of the answers. The estimate with $m=r+ns$ uses (F) at arbitrary fixed accuracy. The sharper dependence when $r<s$ needs only the following weaker bound (F$_{\rm lin}$): a linear solver with time $2^{O(m\log^2(2m))}D^{O(m)}|I|^{O(1)}$. The balanced bound does not require either few-row result. The secondary-results supplement states stronger hypotheses separately. Both bounds are used as established external results.

\paragraph{Consequences for fine-grained ILP hypotheses (ITCS 2025).}
Rohwedder and W\k{e}grzycki~\cite{RW} propose two conjectures about ordinary bounded ILP feasibility. Their Hypothesis~1 excludes $2^{O(m^{2-\varepsilon})}$ times a polynomial input factor for constant $D$ and every fixed $\varepsilon>0$. Their Hypothesis~3 extends this exclusion to $2^{O(m^{2+\delta-\varepsilon})}$ for $D=2^{m^\delta}$, for fixed $\delta\ge0$ (rounding the cap if necessary). Their Theorem~5 derives a cubic-exponent barrier for square-block $n$-fold feasibility with constant entries from the strong conjecture.

\emph{The few-row result already contradicts both conjectures.} To see this, fix the accuracy in (F) to one, or use (F$_{\rm lin}$) with zero objective. For each fixed $\delta\ge0$ the running time is
\[
 2^{O(m\log^2(2m)+m\log D)}|I|^{O(1)}
 =2^{O(m\log^2(2m)+m^{1+\delta})}|I|^{O(1)}.
\]
Both summands in the exponent are $O(m^{2+\delta-1/2})$. In particular for constant entries the exponent is $O(m\log^2(2m))$. To compare with the polynomial-in-variable-count convention in~\cite{RW}, use their bounded-to-binary reduction (Section~2.5.2): it preserves $m,D$ and produces at most $(mD)^{O(m)}$ binary variables. The new right-hand side can be rejected if its absolute value exceeds the number of columns times $D$; otherwise its encoding length is logarithmic in that product. The reduction and the polynomial input factor in the binary solver therefore only add $O(m\log(2mD))$ to the exponent, apart from polynomial reading/encoding cost. Equivalently, on the binary family of~\cite[Theorem~2]{RW} the input length is polynomial in the variable count and $m$. The implication to binary Closest String, Discrepancy Minimization, Set Multi-Cover and Set Multi-Packing follows from their equivalence theorem. These consequences use the earlier few-row theorem, not the price-restriction proof of this paper.

\emph{The explicit $n$-fold row factor addresses a different question.} In the balanced case $r=s=k$, our proposed main bound for constant matrix entries is
\[
                 2^{O(k^2\log(2k))}|I|^{O(1)},
\]
below the $2^{O(k^{3-\varepsilon})}$ barrier in~\cite[Theorem~5]{RW}, for instance with $\varepsilon=1/2$. This comparison includes bounded instances used in their reduction (their Section~2.6 gives two explicitly bounded choices per brick); the reduction has $r=s=O(m)$ and constant coefficients at $D=2^m$. The binary preprocessing increases the number of bricks by at most $2^{O(m^2)}$, so the polynomial input factor does not undo the subcubic exponent. The reduction remains valid; it is the lower-bound hypothesis that the few-row result rules out. The new balanced algorithm and its independent verification are separate matters.

Chen, Huang, Mao and Zhang~\cite[Section~1.2, p.~4]{CH} already use the few-row theorem of~\cite{JS} and briefly acknowledge its refutation of the Strong ILP Hypothesis. Their stated $n$-fold bound, however, leaves $f(r,s)$ unspecified. Thus the logical consequences of the few-row result also apply to their cited subroutine, but the stated $n$-fold bound alone does not establish a subcubic row dependence for constant entries. Our contribution here is to make the row factor explicit and to identify the implications for the ITCS conjectures. This does not diminish their stronger input-length and convex-objective results.

\paragraph{The distinction between two estimates of Chen et al.}
In~\cite[Section 5.1, Eq.~(5.2)]{CH} the number of linking rows is denoted by $d$ and the local row count by $r$. In our notation their entry restrictions are $b\le N$ and $a\le N^s$. Choose
\[
 N=\max\{2,b,\lceil a^{1/s}\rceil\}.
\]
Then $N\le2\max\{b,a^{1/s}\}$, so for every absolute $c>0$,
\[
 N^{crs}\le 2^{crs}\max\{b^{crs},a^{cr}\}
             \le 2^{crs}a^{cr}b^{crs}.
\]
Consequently the separate powers with an unspecified computable row factor already follow from that estimate. The distinction in Theorem~\ref{th:full} is the explicit row factor. Even products of individual caps can be accommodated with an unspecified row factor by signed digit expansion, as explained in the mixed-cap reduction in Section~\ref{sec:mixed}. This substitution alone does not yield the input dependence of their Theorem~1.1 with the two separated caps.

For $r=s=k$, $a=2^k$ and $b=1$, the common-cap expression $\Delta^{rs}$ equals $2^{k^3}$. The separated product $a^rb^{rs}$ equals $2^{k^2}$. The explicit row factor still costs $2^{O(k^2\log(2k))}$. The same improvement in the coefficient powers is implicit in their equation (5.2). These are comparisons of bounds. They give no lower bound on the time taken by any particular implementation.

When $a=b$, splitting the caps gives no such gain. In particular the common power $O(k^2)$ is already present in~\cite{CH}. Also $L^{O(1)}$ alone does not give a nearly linear scan. If one integer occupies half the input, $\beta$ can be of order $L$. This explains the different question answered by the last two rows. The separate input reductions with their own solver hypotheses are presented in the secondary-results supplement.

\paragraph{Accounting for the geometric scales in Chen et al.}
In their Sections 5.6 and 14.3, translate their linking dimension $d$ to $r$ and their local dimension to $s$. They choose
\[
 p_*=5+2000s(r+1)^2,\quad p_{\rm all}=(8r+4)p_*,\quad
 R_0=2(s+80r p_{\rm all}+1).
\]
Thus $R_0=O(s(r+1)^4)$, and for $F_0=2^{10^6(R_0+r+1)^8}$ we have $\log F_0=O(s^8(r+1)^{32})$. The scales $\mathcal S=(F_0^{100(r+1)}N^{2s})^{10^6}$ and $u_*=F_0^{2000}\lceil N^{1/(r+1)^2}\rceil$ are charged to powers $O(r)$ and $O(r^2)$, respectively, in their estimate (14.3). Consequently
\[
 \mathcal S^{O(r)}u_*^{O(r^2)}\le
 2^{O(s^8(r+1)^{34})}N^{O(rs)}.
\]
With $N=\max\{2,b,\lceil a^{1/s}\rceil\}$ this gives an explicit scale contribution $2^{O(s^8(r+1)^{34})}a^{O(r)}b^{O(rs)}$. For $r=s=k$ the row contribution is $2^{O(k^{42})}$. Other geometric covering, offset and query-construction factors in their proof still need explicit accounting. In particular this is neither a bound on their entire prefactor nor a lower bound on their algorithm. It does not by itself establish a strict improvement of one upper bound over the other.

\clearpage\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup\clearpage
\section*{The two searches}
\addcontentsline{toc}{section}{The two searches}
A search node stores a product of admissible brick choices, local equations, projection data, a list of possible projected integer totals and the restrictions saved at earlier prices. The algorithm knows this product $U$. In the proof, fix one feasible tuple $x$ and follow the branches that can still recover it. The auxiliary product $V$ records this possibility. Neither $x$ nor $V$ is passed to the algorithm.

\paragraph{The invariant and the two products.}
The public state contains the ordinary product $U$, all local equations, the current projected affine lattice, centers and windows, and the restrictions saved at earlier prices. The proof follows a single feasible tuple $x$ in a second product $V$. The two products need not coincide or be nested. A certificate at a state consists of the tuple, its permissible records, the old restrictions and marks, and the chosen centers. Its content is the following.
\begin{enumerate}[label=(\roman*)]
\item The tuple decodes to a solution of all original equations and bounds.
\item All hidden prescriptions hold simultaneously; after projecting to an earlier state, the actual record string is used wherever a substitution might change an earlier restriction.
\item Both local distance bounds hold on their respective endpoint sets. Their ranks and indices are charged along their own histories.
\item Every ordinary image of the tuple satisfies the saved price margins and the current center bound. At least one image witnesses a nonempty site list.
\item All row, rank, center and site budgets remain valid.
\end{enumerate}
The certificate is existential. The algorithm cannot inspect $x$ or $V$. For optimization, $x$ is chosen optimal and the certificate additionally includes the cost restrictions, including their birth prices.
\begin{center}
\begin{tikzpicture}[every node/.style={font=\small}]
\draw[blue!70!black,thick,fill=blue!8] (0,0) ellipse (2.5 and 1); \draw[teal,thick,fill=teal!12,fill opacity=.75] (2.4,0) ellipse (2.5 and 1); \node at (-.8,.4) {$U$: known};\node at (3.15,.4) {$V$: proof only}; \fill (3.6,-.3) circle (2pt) node[right] {$x$};\fill (.5,-.3) circle (2pt) node[below] {ordinary image}; \draw[->,dashed] (3.5,-.3) -- (.65,-.3); 
\end{tikzpicture}
\end{center}
\noindent An ordinary image is obtained using the prescribed record replacements. It need not equal $x$ coordinate by coordinate. Requiring $V\subseteq U$ would be an unjustified stronger invariant.

\paragraph{Algorithm 1. Feasibility in a finite box.}
\begin{enumerate}
\item Convert the bounded problem to the binary representation of Section~3. Initialize the records and the free positions. Apply the cleanup and modular tests of Sections~5--6. Put each surviving initial state on a stack.
\item While the stack is nonempty, remove a state. Construct its centers and activate the required projected coordinates (Section~8). Enumerate the allowed lattice lifts and discard states with an empty list.
\item For each surviving state try direct recovery (Section~9). Decode every answer and test it against the original bounds and equations. Return the first valid answer.
\item Enumerate the finite price trials of Section~11. For each trial test the resolutions, previous margins and inner boxes. Group trials sharing a site and retain the prescribed representative of each bin.
\item For each representative compute the ordinary reference, update the allowances, install the count equations and clean up the records (Section~12). Enforce the rank, row and site budgets of Section~14. Apply the modular and projection updates and push the surviving children. Return to step 2.
\item If the stack empties, report infeasibility.
\end{enumerate}
The proof of step 4 needs only one representative preserving a successful continuation. A successful child need not retain the parent minimizer. Section~13 explains why its old price tests remain valid. Section~14 bounds the entire tree, including unsuccessful trials.

\paragraph{Algorithm 2. Linear costs.}
Scale rational costs to integers and break ties as in Section~16. Keep the best decoded feasible answer. At each node replace the single price list by the calls of Section~22, using the scale bounds of Sections~17--18 and the two types of brick comparisons in Sections~19--20. Install the restrictions of Section~21. Run the recovery procedure of Sections~23--24 on the indicated trials, updating the incumbent using the original objective. Explore every retained child. Return the incumbent or report infeasibility if none exists. The proof follows an optimum and uses Proposition~\ref{pr:optrec} whenever no child carries it.
\clearpage

\section{Results and proof outline}
In brick $i=1,\ldots,n$ the integer vector $x_i$ satisfies
$B_i x_i=b_i$ and finite bounds $\ell_i\le x_i\le u_i$.
The linking equations are $\sum_i A_i x_i=b$.
There are $r\ge1$ linking rows and at most $s\ge1$ local rows
per brick. Widths and both matrices may vary freely.
The entries of $A_i$ and $B_i$ have absolute values at most
$a,b_{\rm loc}\ge 1$, respectively. Set
$\Delta=\max(a,b_{\rm loc})$ and $k=\max\{2,r,s\}$.
All constraint data are integral. The linear costs may
be rational. We use binary logarithms and write $|I|$ for
the length of the explicit binary input.

\begin{theorem}[Main bound]\label{th:full}
The sharper bound for $r<s$ uses the established result (F$_{\rm lin}$).
There is a deterministic algorithm returning an optimal
solution or reporting infeasibility in
\[
  2^{O(rk\log(2k)+\mathbf 1_{\{r<s\}}s\log^2(2s))}
     a^{O(r)} b_{\rm loc}^{O(rs)} |I|^{O(1)}
\]
bit operations. The degree on the input is absolute. More
generally replace $b_{\rm loc}^{O(rs)}$ by $B^{O(r)}$ if $B$
bounds the product of the local row caps in each brick,
taking every cap to be at least one.
\end{theorem}

Without (F$_{\rm lin}$), the same argument gives
$2^{O(k^2\log(2k))}(aB)^{O(k)}|I|^{O(1)}$ in all cases.
In particular at $r=s=k$ it gives
\[
                 (2k\Delta)^{O(k^2)}|I|^{O(1)} .
\]
More precisely the unit-entry factor there is
$2^{O(k^2\log(2k))}$. A running time $2^{O(k^2)}$ at
unit entries would be a different claim. 

\paragraph{Additional bounds.} Separate results on additive input complexity, sparse local row additions and stronger few-row scaling assumptions are in the secondary-results supplement. No proof of the main result depends on them.

\paragraph{Relation to earlier arguments.}
We use supporting prices to restrict the local choices. We count lattice points at several resolutions and prove the required statements about earlier inequalities, correction after projection and reuse of work between cost scales.
We also draw on ideas of Chen, Huang, Mao and Zhang~\cite{CH}.
No generalized $n$-fold algorithm or residual search theorem
from that work is used as a black box.

\paragraph{Why a price can help.}
Suppose that an integer solution is hidden among a product
of choices in the bricks. Near a supporting hyperplane of
their total weights, the solution is nearly optimal for a
linear functional, called a price. Most of its positions
with large reduced cost are then determined. The procedure
can expose such positions in the known product. In a few
bricks the solution may use different positions. We have
to allow for the resulting unknown local loads. Repeatedly
multiplying their error by the full local determinant bound
would lose a factor of order $r$ in the exponent.

\paragraph{How to read the proof.}
\begin{enumerate}
\item Sections~\ref{sec:central}--\ref{sec:sitedata}
give the local inequalities and the representation of
a product by recorded and free positions. The algorithm
maintains a known product $U$. A second product $V$ containing
the desired solution occurs only in the proof.
\item Sections~\ref{sec:phase}--\ref{sec:terminal}
supply disjoint correcting changes, a projection and a
rounding argument. If the hidden means contain a sufficiently
large neighborhood of the projected solution we can recover
a solution by searching near a short list of ordinary means.
\item Otherwise we use prices. Sections~\ref{sec:sitegroup}--%
\ref{sec:sitecount} count the points remaining after a
restriction. A price requiring many new rows must leave
correspondingly fewer points. This proves
Theorem~\ref{th:sites} for feasibility.
Section~\ref{sec:mixed} separates the coefficient caps.
\item Sections~\ref{sec:optstart}--\ref{sec:optcount} give
the additional local arguments for linear costs. For the
geometric reason for the choice of scale, see
Sections~\ref{sec:optgeometry}--\ref{sec:optrecovery}.
Theorems~\ref{th:opt} and~\ref{th:optmixed} complete the
proof of Theorem~\ref{th:full}.
\end{enumerate}

\paragraph{Notation.}
For a centrally symmetric set $S=-S$, we use its linear span $\operatorname{span}(S)$ and write $\dim S=\dim\operatorname{span}(S)$.
Volumes in lower dimension are relative to the span.
For a rational convex set represented by a separation
or optimization oracle we use ordinary rational linear
programming. A spanning tuple of a symmetric body means
a basis chosen from the body. A coordinate bound of two
means that every point of the body has absolute coordinates
at most two in that basis. Such a tuple can be found by
starting from any spanning tuple and doubling its determinant
by replacement whenever the bound fails. Optimization
can use vertices. Their bit bounds give a polynomial
number of doublings. The affine version uses a simplex
and barycentric coordinates.

Write $h_K(p)=\sup_{v\in K}p v$ for the support of a
compact set $K$ in direction $p$. Local estimates reuse
letters such as $m$ for the number of tested rows. The
large constants in the global proof are fixed explicitly
to show which estimates can be used simultaneously.

\section{Restricting several prices at an unknown load}
\label{sec:central}
We give a local result that uses one cost certificate for the
unknown assignment. The reference point is known and can be
tested at several prices. This distinction matters if the
assignment is a solution of a larger system and the reference
is available only after some positions have been fixed.

Let $B$ be an integral matrix with at most $s\ge1$ rows,
columns $b_j$ indexed by $O$, and entries of magnitude at most
$\Delta\ge1$. All positions are binary.
Use $G=(2s\Delta+1)^s$. For $F\subseteq O$ write
$V_F=\operatorname{span}_{\mathbb R}\{b_j:j\in F\}$ and
$\mathcal Z_F=\mathbb Z^s\cap V_F$. On $V_F$ define
\[
 |v|_F=\min\{\|a\|_1:B_Fa=v,\ a\in\mathbb R^F\},\qquad
 I_F=\max_C[\mathcal Z_F:B_C\mathbb Z^{|C|}],
\]
where $C$ ranges over column bases of $V_F$. In dimension
zero set $I_F=1$. At an attainable load $v$, for a row $d$
and a binary vector $y$ with $By=v$, put
\[
  \ell(d,y)=dy-\min\{dz:Bz=v,\ z\in\{0,1\}^O\}.
\]
Thus two arguments $y$ use their own respective loads.
When applying this definition to a subset of positions,
only those positions are varied.

\begin{theorem}[One certificate for a mixture]\label{th:central}
Let $w\in\{0,1\}^O$ be a reference and let
$d^1,\ldots,d^m$ be rows with
$\ell(d^i,w)\le L$. Suppose $0<\beta\le1/m$.
Given $\theta>0$ and $T,E\ge0$, one can compute a set
$F\subseteq O$ and local rows $\mu_i$ with
\[
              |d^i_j-\mu_i b_j|\le\theta
                         \quad(i=1,\ldots,m,\ j\in F).
\]
The following bound holds simultaneously for every binary $x$
satisfying $|B(x-w)|_O\le T$ and
\[
    \ell\left(\sum_i\alpha_i d^i,x\right)\le E,
     \qquad \sum_i\alpha_i=1,\qquad \alpha_i\ge\beta
\]
for some coefficients, possibly depending on $x$.
Writing $a=\dim V_O-\dim V_F$ and $\rho=I_O/I_F$, one has
\[
 \|x_{O\setminus F}-w_{O\setminus F}\|_1+
     |B_F(x_F-w_F)|_F
 \ \le\
 \frac{(40(s+m+1))^{4a+30}}{\beta}
       \rho^3\left(T+G+\frac{L+E}{\theta}\right).
\]
The computation requires no knowledge of the coefficients or of
the load $Bx$. For rational data it takes polynomial time in
the given bit representation.
\end{theorem}

For example, the rows can be $d^0+d^i$ and $d^0-d^i$ for
$i=1,\ldots,h$. It suffices to control the excess of $d^0$
at $x$ and all $2h$ excesses at $w$, using $\beta=1/(2h)$.
Subtracting the computed inequalities in pairs yields local
rows for every $d^i$ with error at most $\theta$. No estimate
on $\ell(d^0\pm d^i,x)$ is assumed.

\subsection{Two elementary estimates}
We recall the arguments to make the quantitative dependence
explicit. First, for any row $d$ and binary $y$ there is an
optimal continuous box multiplier $\lambda$ at $By$. Outside
a set of at most
\[
                   g=(s+1)G+s
\]
positions, the sum of the wrong-endpoint costs of $y$ for
$d-\lambda B$ is at most $\ell(d,y)$. Here a wrong-endpoint
cost is the excess on one bit over the cheaper of zero and one.
Choose an optimum vertex of the continuous box at this load.
It has at most $s$ fractional positions. Discard these and
consider the signed columns for moves from $y$ to the remaining
endpoints. Remove disjoint zero sums until none remain.
The removed moves can be made together from $y$ and have
total saving equal to the sum of their wrong-endpoint costs.
The remaining columns sum to the negative of the at most $s$
fractional moves. The Steinitz lemma~\cite{GS} orders the
combined list with partial sums in $[-s\Delta,s\Delta]^s$.
Between consecutive fractional moves, including the end
intervals, the partial sums differ by integral vectors and
cannot repeat. This gives the bound $g$.
For computation simply omit the $g$ largest wrong-endpoint
costs, or all positions if fewer. By nonnegativity this
is at least as effective as the omitted set in the proof.
No zero-sum subroutine is required to find the exceptions.

Second, put $D_S=I_S\det\mathcal Z_S$, the largest volume
of a column basis of $S$. For $F\subseteq O$, a basis of $F$
can be extended to $O$ by old columns. The volume of the
extension in the orthogonal quotient is at least
$\det\mathcal Z_O/\det\mathcal Z_F$. Indeed a basis of the
saturated sublattice $\mathcal Z_F$ extends to one of
$\mathcal Z_O$. In particular $I_F\le I_O$.
There is an efficiently computed $K=K(O,F)$ with
\[
              1\le K\le (2s+2)^{a+2}I_O/I_F
\]
such that, starting with a particular basis $C$ of $F$, every
coordinate of every old column in \emph{every} extension of
$C$ by old columns is at most $K$ in absolute value.

Here are details. Obtain $C$ by exchanging one column whenever
a coordinate exceeds two in modulus. The volume more than
doubles at each exchange. If $f=|C|>0$, let $N$ be the largest
volume obtained by retaining $f-1$ of its columns and adding
$a+1$ old columns. For $f=0$ use $N=D_O$.
The ratio
\[
                N\big/\big(\vol(C)\det\mathcal Z_O/
                                       \det\mathcal Z_F\big)
\]
bounds all the asserted coordinates by the determinant formula.
For $f>0$ this ratio is at most $2f I_O/I_F$.
In fact write $C=C_*R$ in a largest basis of $F$.
The entries of $R^{-1}$ are bounded by two. Expanding on the
$f-1$ retained columns gives at most $f$ terms, each bounded
by $2|\det R|D_O$, since their coefficients are cofactors of
$R$. Now $|\det R|=\vol(C)/D_F$. For $f=0$ the ratio is
$I_O$. To upper bound $N$, project perpendicular to the retained
columns for each possible omission. Run the same doubling
procedure on the projected columns. In dimension at most $a+1$
the resulting volume multiplied by $(2s+2)^{a+1}$ bounds the
largest one, by the coordinate bound and Hadamard's inequality.
Multiply by the volume of the retained columns to undo the projection.
Use the largest resulting bound in the ratio to obtain $K$,
taking one in dimension zero. Ratios of volumes here are ratios
of integer indices, so ordinary integer normal forms suffice.

A consequence used twice below is the following. For a row
$\delta$ there is a row $p$ agreeing with $\delta$ on $V_F$
with $p b_j$ between zero and $\delta b_j$ on every old
column and
\[
                 \max_{j\in O}|p b_j|
               \le sK\max_{j\in F}|\delta b_j|.
\]
For the empty set use a zero maximum. Work on $V_O$, keep the
equalities on $V_F$ and impose the weak signs of $\delta b_j$
on the remaining columns, with equality at zero. There are no
lines. At a vertex extend $C$ by tight columns of evaluation
zero to get the estimate. Express $\delta$ as a convex
combination of vertices plus a recession direction. Removing
the latter gives $p$, since every recession direction has
the same weak signs and vanishes on $V_F$.

\subsection{The choice of positions}
\begin{proof}[Proof of Theorem~\ref{th:central}]
For each $d^i$ take the multiplier $\mu_i$ at $Bw$ and
the exceptional set from the first estimate. Delete the
union of these sets for the purpose of testing prices.
Call the remaining set $R$. At most $mg$ positions were deleted.
For $d$ a row and $\mu$ a multiplier, put
\[
  J(d,\mu)=\sum_{j\in R}
       \big(-(d_j-\mu b_j)(1-2w_j)\big)_+ .
\]
This is the sum of wrong-endpoint costs of $w$ on $R$.
For any probability vector $z$ of length $m$ write
$d(z)=\sum_i z_i d^i$ and $\mu(z)=\sum_i z_i\mu_i$.
Then $J(d(z),\mu(z))\le L$ by convexity.

For $t\ge L$ let $\mathcal M_t$ consist of pairs $(z,\nu)$
where $z$ is such a probability vector, $J(d(z),\nu)\le t$
and the evaluations $|\nu b_j|$ on all of $O$ are bounded
by a large common number. It is enough to use
\[
 \max_{i,j}|\mu_i b_j|+
       10(s+1)(2s+2)^{s+2}(\sqrt{s}\Delta)^s(\theta+1)
\]
rounded up, or any larger rational bound. The multipliers
are taken on $V_O$. These are bounded polyhedra represented
by linear programs with one auxiliary variable per term of $J$.

Put $A=T+(m+1)g+1$. Start with $t=4(L+E+\theta A)$
and form
\[
  F_t=\{j\in R: |d(z)_j-\nu b_j|\le\theta
                                    \text{ on }\mathcal M_t\}.
\]
Test this condition by linear programming. Stop if
$t\ge 4(L+E)+4sK(O,F_t)\theta A$. Otherwise double $t$.
The sets $F_t$ decrease and
$I_O\le(\sqrt{s}\Delta)^s$. Thus there are polynomially
many trials. For $F$ at termination and
$K_0=(2s+2)^{a+2}\rho$ we have
\[
              t\le8(L+E)+8sK_0\theta A                 \tag{1}
\]
by using $K_0$ also for all earlier trials. The required
residual bound at each $\mu_i$ follows by testing the
corresponding unit vector and that multiplier.

\paragraph{The unknown mixture.}
Fix an eligible $x$ and its coefficients $\alpha$ in the
proof. Write $d_*=d(\alpha)$, $\mu_*=\mu(\alpha)$.
Apply the first estimate to $x$ with this cost, obtaining a
multiplier $\lambda$. With $h=x-w$, outside an additional
set of size at most $g$ we have
\[
               \sum_j ((d_{*,j}-\lambda b_j)h_j)_+\le E .
\]
Write $R_0$ for the positions in $R$ outside this additional
set. We claim
\[
             |(\lambda-\mu_*) b_j|\le 2\theta\quad(j\in F).
                                                               \tag{2}
\]
Otherwise truncate the row $\lambda-\mu_*$ as above and
scale down to obtain a row $p$ with maximum absolute evaluation
on $F$ strictly above $2\theta$ and at most $3\theta$.
Every evaluation lies between zero and the corresponding
evaluation of $\lambda-\mu_*$ and has modulus at most
$3sK\theta$ on $O$, where $K=K(O,F)$.

For a position in $R_0$, the increase in the wrong-endpoint
cost at $w_j$ when passing from $\mu_*$ to $\mu_*+p$ is at
most $p b_jh_j$ plus the wrong-endpoint cost at $x_j$ for
$\lambda$. Indeed if $h_j=0$, interpolation of the two
multipliers on this one column gives the claim. Otherwise put
$e=1-2w_j$, $r=(d_{*,j}-\mu_*b_j)e$, $z=p b_j e$ and
$z'=(\lambda-\mu_*) b_j e$. As $h_j=e$, the assertion reads
\[
           (-r+z)_+\le(-r)_++z+(r-z')_+ .
\]
For $z\ge0$ use the first two terms. For $z<0$ use
$z'\le z$ and $(-r+z)_+=-r+z+(r-z)_+$.
On $R\setminus R_0$, the increase beyond $p b_jh_j$ is
at most $|p b_j|$, since $h_j$ is either zero or $1-2w_j$.
Sum the signed term over $R$. As $|B_Rh_R|_O\le T+mg$,
\[
           J(d_*,\mu_*+p)\le L+E+3sK\theta(T+mg+g)\le t.
\]
The evaluation box also holds. This contradicts the test
for $F$ since the residual at $\mu_*$ is at most $\theta$
there. This proves (2).

\paragraph{Detecting all removed positions.}
In $\mathcal M_t$ use a simplex in its affine hull with
barycentric coordinates bounded in modulus by two on that
polytope. Start with a spanning simplex and replace a
vertex whenever an absolute coordinate exceeds two.
Linear programming suffices and each replacement more than
doubles the relative volume. The dimension is at most
$m+s-1$. Thus for every $j\in R\setminus F$ some selected
pair $(z,\nu)$ has
\[
            |d(z)_j-\nu b_j|>\theta/(2(m+s)).
\]
Fix such a pair, and write $r_j=d(z)_j-\nu b_j$.
Since $\alpha_i\ge\beta$, the vector
$\alpha-\beta z$ is nonnegative. Put
\[
       \bar\mu=\beta\nu+\sum_i(\alpha_i-\beta z_i)\mu_i ,
       \qquad \delta=\lambda-\bar\mu .
\]
This step is the reason for the lower bound on the mixing
coefficients. The residual of $d_*$ at $\bar\mu$ is a convex
combination of the tested residual and the original residuals.
It has modulus at most $\theta$ on $F$, so
$|\delta b_j|\le4\theta$ there by (2). On $R_0$ we have
nonnegative numbers $e_j$ with
\[
  \delta b_j h_j\ge\beta |r_j|\,|h_j|-e_j,\qquad
                   \sum_{j\in R_0} e_j\le J_0:=2t+L+E .
\]
Indeed use $r_jh_j=|r_j||h_j|-2(-r_jh_j)_+$,
charge the other negative terms to the wrong endpoints of
$w$, and use the wrong endpoints of $x$ for $\lambda$.

Choose a row $p$ agreeing with $\delta$ on $F$ and on all
columns with $|\delta b_j|\le\theta$. On the others require
the sign of $\delta b_j$ and magnitude at least $\theta$.
At a vertex of this nonempty pointed system on $V_O$,
the basis $C$ of $F$ extends by tight columns of magnitude
at most $\theta$. Thus $|p b_j|\le4sK\theta$ on $O$.
Delete from $R_0$ the positions with $|\delta b_j|>\theta$
and $\delta b_jh_j<0$. These use at most $J_0/\theta$
changed bits. On the surviving set $S$,
\[
   p b_j h_j\ge
    \frac{\beta\theta}{2(m+s)}\, |h_j|
       \mathbf1_{\{|r_j|>\theta/(2(m+s))\}}-e_j .
\]
For a large evaluation use the prescribed sign and the
magnitude bound. In the other case use equality with $\delta$.
Now $|B_Sh_S|_O\le T+(m+1)g+J_0/\theta$.
Consequently the number of differing positions detected
by this selected pair is at most
\[
   J_0/\theta+
    \frac{2(m+s)}{\beta}
       \big(4sK(A+J_0/\theta)+J_0/\theta\big)
\]
on $R_0$. Multiply by $m+s$ and add $(m+1)g$ to get a
bound $A_1$ on the total removed distance.

Finally $|B_F h_F|_O\le T+A_1$. Express a shortest
representation in an extension of $C$. Its coordinates
outside $C$ cancel, giving $|B_Fh_F|_F\le sK(T+A_1)$.
Using (1), $g\le(2s+1)G$ and $K\le K_0$ proves the
displayed bound. Standard vertex bounds for the linear
programs give polynomial bit lengths in the simplex
calculation and the doubling procedures.
\end{proof}

\section{A product with some unknown settings}\label{sec:framework}
We give the algorithm first for feasibility. The extension to
objectives is discussed separately. Use
\[
  k=\max\{2,r,s\},\qquad \bar k=10^6 k,\qquad D=(100\bar k\Delta)^{10\bar k}.
\]
A fixed polynomial in $k$ and $\log D$, raised to a power
$O(k)$, is $D^{O(1)}$. All implicit constants below are
absolute. In the local estimates use the row limit $s_0=\bar k$
for $s$ whenever new rows are permitted.

\subsection{Binary reduction and elementary changes}
We record the reduction to bits. It also provides a direct
local optimization routine. For the latter consider one
bounded box with $l$ equations of coefficient bound $\Delta$
and any rational linear objective. Solve the continuous
problem at a vertex and round down its at most $l$ fractional
entries. A closest integral optimum, if any optimum exists,
has distance at most
\[
                  l+(l+1)(2l\Delta+1)^l
\]
from the vertex. Indeed, for the proof take the difference
from the continuous vertex to that optimum and truncate
each coordinate toward zero. Use the resulting signed
integral units together with the remaining at most $l$
fractional moves. All share the signs of the difference.
Every integral move is
oriented from the continuous vertex toward the integral
point, and an integral zero sum of those moves can be exchanged
in both directions within the box. Continuous optimality
and then integral optimality contradict a strict decrease in
the distance. Order the list by Steinitz as in
Section~\ref{sec:central}. This proves the bound, including
the case when all entries are integral. A table centered at the
rounded-down vertex with the displayed distance increased
by $l$ and with $l$ row sums now solves the local problem in
$(2l\Delta)^{O(l^2)}$ times a polynomial in the bit length.
Zero rows or an empty system can be dealt with directly.

For the full system let $X_i$ denote the original integral
local sets. Use the relaxation with the product of their
convex hulls and impose the linking target on its means.
The local routine, rational separation and linear programming
give a vertex of the section and integral decompositions
of its components~\cite{GLS}. Reject an empty relaxation.
The dimensions of the smallest local faces containing these
components sum to at most $r$. Otherwise a nonzero two-sided
perturbation in their product preserves the linking equations.
Two integral points of such a face differ by a sum of
sign-compatible minimal zero sums of signed local columns,
each of length at most $G$. A single direction can occur
many times, so one must be careful in rounding a wide interval.
Here is a way to handle this without a bound on the number
of coordinates.

In a local face of dimension $a$ choose a distribution with
the given mean minimizing the expected sum of squares. It
can be computed with a separable convex local oracle. To see
this, the column program can use the entire local set with
the given variable means since the face condition is then
automatic. Pricing is a sum of quadratics and linear terms.
For completeness, first obtain a feasible point by the
linear routine. From a current point try improvements by
positive powers of two times integer kernel vectors of length
at most $G$, respecting the bounds. At a fixed scale a table
on the unscaled local sums and length minimizes the actual
change of the objective. A conformal decomposition of the
difference to an optimum can use at most
$O(t\log(2tG))$ different short vectors for width $t$.
In a representation minimizing the number of types, all
subset sums of the distinct vectors are different. Otherwise
subtract a suitable multiple of one side of a collision
and add the other, eliminating a type. With $h$ types
this gives $2^h\le(2hG+1)^t$. Binary expansion of the
multiplicities now uses polynomially many scaled vectors.
The sum of their individual improvements is at least the
gap by separable convexity and conformity. Thus a best step
closes an inverse polynomial fraction of the gap. After
clearing denominators the bit length of the initial gap
bounds the required number of iterations up to a polynomial
factor. This proves the claimed oracle bound.

Indeed, exchange a single short part of a conformal difference
between two support points. If that part overlaps any other
part in a coordinate, exchanging it on equal positive masses
strictly decreases the squared objective, a contradiction.
Thus the parts have disjoint supports. All lie in the translation
space of the face by the midpoint property. There are at most
$a$, so choosing any support point in each brick gives an
integral local tuple $w$ with $\|Aw-b\|_\infty\le r\Delta G$.

Among original feasible tuples take one nearest to $w$.
In a conformal decomposition of its difference from $w$,
the linking images of the short parts contain no nonempty
zero sum. Such a sum could simply be undone. Append $Aw-b$
and apply Steinitz to the linking images. Their number is
at most $(2r^2\Delta G+1)^r$. Clip all intervals at distance
$G(2r^2\Delta G+1)^r$ from $w$, translate and expand into bits.
The resulting number $N_0$ of bits is at most
$D^{O(r)}|I|^{O(1)}$. If linear optimization is desired, take
an optimal section vertex. All integral points in the
decomposition then minimize cost minus a common linking
price, by LP duality. A zero sum undone at a nearest
optimum would have nonnegative forward cost, so the same
clipping retains an optimum.

\subsection{Local descriptions}
In each brick some positions are represented by a finite list
of settings, called the record. The other positions are free.
Each entry $a$ stores an actual bit assignment $e_a$, its
remaining load $\beta_a$ on the free positions and a weight
$u_a$. Write $L_j$ for free weights, including any rows added
during the algorithm. A choice is
\[
           (a,z),\qquad B_Oz=\beta_a,\quad
           z\in\{0,1\}^O,\qquad
           \text{weight }u_a+Lz .
\]
Keep only entries with a completion. Always distinguish
assignments by their original bits. When a new record is
constructed from an old one and some free positions, its
old weight is obtained by addition. A subset of the list
may be retained. At equal weight and remaining load choose
a single representative. No later condition on free positions
can distinguish two such representations at the time of this
choice. Initially the record consists of the empty assignment.
The product of these known sets is denoted by $U$. We also
write $U$ for its set of total weights when taking supports.

For the proof only, follow an original successful tuple $x$.
If a retained representative replaces a setting at equal load
and weight, use the new tuple. The proof does not require the
same tuple at all stages. In certain marked bricks the
record is fixed at its actual value in $x$, possibly absent
from the list. All remaining free completions are allowed.
Elsewhere the entire known brick is used. This defines the
hidden product $V$. All its weight differences are defined,
since on marked bricks only free bits vary. They project
to the original differences. In any comparison with $U$
one may assign arbitrary constants to the marked records,
keeping the linear maps on the free positions.

The following elementary exchange will be used repeatedly.
For two integral assignments to the same original brick,
prescribe an exchange of the record and, if desired, some
additional differing bits. If $b_0$ differing positions are
prescribed, the exchange can be completed using at most
$G b_0$ differing bits in all. Indeed split the whole
difference into minimal signed local zero sums and use all
parts touching the prescription. Remaining parts use only
free positions when the record was prescribed. Thus the
two new choices meet their respective loads and conserve
their sum of weights. The exchange works between $U$ and $V$,
and also between two choices of either product. A record is
regarded as one occupied position for disjointness. A short
change is measured in actual bits, including the distance of
the record assignments.

\paragraph{Removing small groups.}
At a feasible reference, orient free columns by $1-2z_j$.
Remove every signed type with fewer than $G+1$ copies,
at most $M=(G+1)(2\Delta+1)^s$ positions. On the other
signed columns remove those outside the lineality space of
their nonnegative cone. A linear form is zero on the
surviving types and positive on all types in this second
removal. This follows by separation in the pointed quotient.
The surviving cone is a space and every signed group present
has more than $G$ copies. These two properties will be called
the multiplicity condition. The removed positions can be merged
into the record or set to their reference values in a brick
whose record has already been restricted to the reference.
The bound for this operation is given next.

\subsection{A bound for a sign test}\label{sec:sign}
For a row $q$ of local multipliers put $Z=\{j:qb_j=0\}$.
On $O\setminus Z$ let $r_j$ be the endpoint minimizing
$(q b_j)y_j$ and write $d_q(y)=\sum_{j\notin Z}|y_j-r_j|$.
For a reference load $v$ put
\[
      \alpha(q)=\min_{0\le y\le1}
                      \{d_q(y)+|B_O y-v|_O\}.
\]
Remove also a set $E_0\subseteq Z$ and put $F=Z\setminus E_0$.
For $x,y$ with loads at norm distance at most $T$ from $v$,
\[
 \|x_{O\setminus F}-y_{O\setminus F}\|_1+
      |B_F(x_F-y_F)|_F
          \le 8s\frac{I_O}{I_F}(T+\alpha(q)+|E_0|).       \tag{4}
\]
To prove this choose a minimizer $y^*$ for $\alpha$, and
put $t_j=|x_j-r_j|$, $t_j^*=|y^*_j-r_j|$ off $Z$.
Write $V_0$ for the matrix of columns $(1-2r_j)b_j$ there
and $C$ for a maximum-volume basis of $F$. Then
\[
 V_0t+Cz=h,\quad Cz=B_F(x_F-y_F^*),\quad
 h=B_O(x-y^*)+V_0t^*-B_{E_0}(x_{E_0}-y_{E_0}^*).
\]
Here $|h|_O\le T+\alpha(q)+|E_0|$. In the system
$V_0t+Cz=h$, $t\ge0$, $z$ unrestricted, applying $q$
bounds $t$ and independence then bounds $z$. At each vertex
the positive columns and $C$ are independent. In an extension
to a basis of $O$ every coordinate of any old column is at
most $I_O/I_F$ in absolute value by the determinant argument
of Section~\ref{sec:central}. Thus
$\|t\|_1+\|z\|_1\le s(I_O/I_F)|h|_O$ at the vertices and
everywhere. Apply this to both assignments. The remaining
omitted positions cost at most $|E_0|$ more, proving (4).
For the multiplicity condition above the small groups cost at
most $M$ in $\alpha(q)+|E_0|$, by taking the reference itself
for $y$ in the minimum.

\subsection{Measuring differences}\label{sec:measure}
The following norm construction avoids enlarging a body each
time positions are merged. In a brick use the free columns
$(b_j,L_j)$ and for each pair of distinct entries use
\[
             (\beta_b-\beta_a,u_a-u_b)
                    \quad\text{of length }\|e_a-e_b\|_1 .
\]
Free columns have length one. Take real combinations of total
absolute length at most one with first component zero.
Let $P$ be $J$ times the symmetric convex hull of all their
second components over all bricks. Here $J=D^{O(1)}$ will
dominate the length of every elementary change in the known
products. It is fixed throughout. This polytope has an extended
linear description by absolute values and convex hulls.
Projecting away a newly added coordinate gives the old body
for the same local description. Restricting settings and
moving free bits into the record cannot enlarge $P$.
Indeed a new pair is a sum of the old pair and changed free
positions with exactly the same total length. This statement
does not require a fixed change of basis inside the brick.

Let $\Lambda$ be generated by the free integer kernels under
$L$ and the differences of one completed choice per record
entry from a reference. These data are obtained by integer
normal forms and local optimization. The lattice contains every
within-product difference, including those in $V$. It has
the same span as $P$. To see this, subtract the corresponding
completed differences from each record pair. The rest is a
real free kernel vector, and that kernel is spanned by integral
fundamental relations of length at most $G$. On a restriction
the new lattice projects into the old lattice. In particular
this holds if a recorded representative is replaced by another
available one with identical load and weight.

A full difference in a brick of length $a$ lies in $(a/J)P$.
If the record diameter is $h$, the exchange above partitions
any difference into independent changes of length at most
$G(1+h)$. Choose the completed differences using this exchange
so that they have the same bound. They and the fundamental
relations give a spanning list of lattice vectors in $P$ when
$J\ge G(1+h)$. Every point of $P$ is a linear combination
of this list of absolute coefficient sum at most $10J^2$.
Indeed at most $J$ total absolute record-pair coefficients
are used. Subtract their two short completion differences
per pair and expand the remaining free vector on its
nonbasis coordinates in the fundamental relations. Their
integral pivot multipliers are at least one.

\subsection{Volume and fixed parameters}
Let $d=\rank\Lambda$ and use volume in the current span. Set
\[
  \Psi(P,\Lambda)=\frac{d!\vol P}{2^d\det\Lambda},
   \quad \Psi(\{0\},\{0\})=1,\qquad
   J=D^{50000},\quad X=(JD)^{1000}.
\]
The crosspolytope of an independent spanning list inside $P$
has volume at least $2^d\det\Lambda/d!$. Hence $\Psi\ge1$.
At the root, after enforcing the multiplicity condition by a
merger, $\Psi\le r!(J\Delta)^r\le X^{r/100}$, by projection
onto independent original coordinates. All ratios of volumes
and covolumes in the same span are invariant under invertible
linear changes of coordinates.

If a body and its lattice are restricted by inclusion, this
quantity cannot increase, provided the old body contains
spanning lattice vectors. Indeed, complete a basis of the
new lattice by old spanning vectors in the old body. The
covolume of the resulting lattice is at least the old
covolume. Taking successive double cones from these vectors
and their negatives over the new body gives a subset of
the old body. In dimension $j$ the additional volume factor
is $2h_j/j$, where $h_j$ is the perpendicular height.
This also proves the same comparison if the starting body
of the cones is the section of the old body by the new span,
and the new body takes only a fraction of that section.
The assertions apply after projection to any selected
rational output coordinates.

We use at most $5r$ restrictions by real prices and at most
$6r$ independent weight rows. We prove these budgets below
by considering a prefix up to the first possible violation.
The use of $J$ is justified in Section~\ref{sec:sitedata}. In the
intervening operations no new nonsingleton records are created.
A change of the feasible reference within a brick leaves the
list unchanged. The multiplicity condition only has to hold at
one stored reference when starting a modular calculation.

\section{The weighted local estimate}\label{sec:siteintro}
Our search counts the projected lattice points left by a
sequence of price restrictions. We start with the local
inequality which will allow us to preserve these restrictions.
A cost certificate at the hidden point can use an interior
mixture of several known prices, with a small additional
error. The same test also bounds a weighted sum on the
\emph{surviving} bits. We use this sum to add inequalities
with coefficients of magnitude at most one. These inequalities
will keep the old price constraints valid at future images
of the solution.

\begin{theorem}\label{th:sites}
For $k=\max\{2,r,s\}$, feasibility with arbitrary finite
bounds in the model of Section~\ref{sec:framework} has a
deterministic algorithm taking
\[
                  (2k\Delta)^{O(k^2)} |I|^{O(1)}
\]
bit operations.
\end{theorem}

The proof of Theorem~\ref{th:sites} ends in
Section~\ref{sec:sitecount}. The subsequent sections discuss
separate coefficient caps and optimization.
\subsection{A weighted estimate on the positions that survive}
\label{sec:siteweighted}
We use the local notation of Theorem~\ref{th:central}.
Here $n$ denotes the number of prices and $s_0\ge1$ a bound on
the number of local equations. Use $G,g$ for this row bound,
$\beta=1/(2n)$, $p_0=n+s_0+1$ and
$H\ge 100p_0$. Write $\sigma_j=1-2w_j$. The symbol $L_0$
denotes a local loss allowance.

\begin{lemma}\label{lem:siteweighted}
Suppose $L_0>0$ bounds the loss of $w$ at each cost $d^i$.
The data also include $A\ge 100s_0(n+1)(g+1)$ and
$\tau>0$. Ignore an initial union of at most $ng$ exceptions
using the first estimate in Section~\ref{sec:central}, with
multipliers $\mu_i$. Write $R_0$ for the positions outside
that union. It suffices that each multiplier has total
wrong-endpoint cost at most $L_0$ on $R_0$.

Use the same multiplier test as in
Theorem~\ref{th:central}, on $R_0$, fixing the total test
allowance $t=H^4 L_0$. Start with $\theta=L_0/A$ and
halve it until its surviving set $F$ satisfies
\[
            100s_0 K(O,F)\theta A\le t .
\]
Use the evaluation box for the starting value of $\theta$
or a larger one. Then, with $a=\dim V_O-\dim V_F$ and
$\rho=I_O/I_F$,
\begin{equation}\label{eq:sitetheta}
 \frac{L_0}{2(2s_0+2)^{a+2}\rho A}\le\theta\le L_0/A .
\end{equation}
Use the first nominal row for recording and put
$r_j=d^1_j-\mu_1 b_j$. In particular $|r_j|\le\theta$ on $F$.
Suppose
\[
 \begin{split}
 |B_O(x-w)|_O&\le A,\qquad
       \ell(d_*+h,x)\le L_0,\qquad
       d_*=\sum_{i=1}^{n}\alpha_i d^i,\quad
       \alpha_i\ge\beta,\quad\sum_i\alpha_i=1,\\
 \|h\|_\infty &\le \min(\theta,\tau)/(H^{10}G).
 \end{split}
\]
The bound on $h$ may hold after subtracting a local row.
The following two estimates hold simultaneously:
\begin{align}
 \|(x-w)_{O\setminus F}\|_1+|B_F(x-w)_F|_F
       &\le H^{50(a+1)}\rho^3 A,\label{eq:sitedia}\\
 \sum_{j\in F:\, |r_j|\ge\tau}|r_j|\,|x_j-w_j|
       &\le H^{10}L_0.\label{eq:siteweight}
\end{align}
\end{lemma}

\begin{proof}
The trial polytope is fixed while halving, so its surviving
sets are nested. The final bound $(2s_0+2)^{a+2}\rho$
on $K$ holds also for all previous trials. The stopping
test gives \eqref{eq:sitetheta} by considering the preceding
trial. Write $K=K(O,F)$.

Choose a simplex with barycentric coordinate bound two
in the trial polytope, as in Theorem~\ref{th:central}.
It has at most $p_0$ vertices. For a vertex $(z,\nu)$,
\[
 \bar\mu=\beta\nu+\sum_i(\alpha_i-\beta z_i)\mu_i
\]
is a multiplier for the cost $d_*$. Average these multipliers
with total mass $\kappa=1/16$, giving equal mass to each,
and put the remaining mass on $\mu_*=\sum_i\alpha_i\mu_i$.
Call the resulting multiplier $\mu$. Write
\[
 R_j=(d_{*,j}-\mu b_j)\sigma_j,\qquad
 U_j=\begin{cases}
  \beta\theta/(32p_0^2),&j\in R_0\setminus F,\\
  \beta |r_j|/4,&j\in F,\ |r_j|\ge\tau,\\
  0,&\text{otherwise},
 \end{cases}
 \qquad D_j=(U_j-R_j)_+.
\]
We have $|R_j|\le\theta$ on $F$ and
\begin{equation}\label{eq:siteD}
             \sum_{R_0} D_j\le 2L_0+2\kappa t .
\end{equation}
Indeed, write each oriented residual in the average as
its absolute value minus twice its negative part.
A removed position has a vertex with residual of modulus
above $\theta/(2p_0)$, so the positive contribution
covers $U_j$. On $F$ the mass on $\mu_*$ more than
suffices for the stated contribution of the first row.
The total negative parts have the asserted bound.

Apply the first elementary estimate to the true cost at
$x$. Delete at most $g$ additional exceptions from $R_0$
to obtain $R_1$. Write $E_j$ for the wrong-endpoint costs
there, with $\sum E_j\le L_0$. Set $v=x-w$ and
$\xi_j=1-2x_j$. For an inclusion-minimal nonzero kernel
direction $c$ supported in $R_1$ and oriented from $x$,
we have, whenever it meets the support of $U$,
\[
          d_*c\ge-\sum_j(E_j+U_j/4)|c_j|.
\]
To see this take a primitive integral representative.
Its length is at most $G$ by Steinitz, since the signed
units contain no proper nonempty zero sum by minimality
of support and primitivity. Every positive $U_j$ exceeds
$4G\|h\|_\infty$ unless $h=0$, so apply the estimate at $x$
and absorb $hc$. The same inequality holds after replacing
$d_*$ by $d_*-\mu B$.

Set
\[
 A_j=\begin{cases}
    (-3U_j/4+D_j+E_j)/2,&v_j\ne0,\\
    (R_j)_++(D_j+E_j)/2,&v_j=0 .
 \end{cases}
\]
There is a local row $p$ satisfying $\xi_j p b_j\le A_j$
on $R_1$. Indeed
$2A_j\ge\xi_j(d_{*,j}-\mu b_j)+E_j+U_j/4$
in both cases. Thus $\sum A_j|c_j|\ge0$ on the above
directions. For directions missing the support of $U$ this
last assertion follows from nonnegativity term by term.
Every nonnegative dependence of the columns $\xi_j b_j$
is generated by these directions. The extreme rays have
minimal support, since a dependence on a proper subset
would give a two-sided perturbation. Apply Farkas' lemma.

We verify that $|pb_j|\le2\theta$ on $F$. Otherwise
truncate and scale $p$ by the second elementary estimate
of Section~\ref{sec:central}, getting $\widetilde p$
whose evaluations lie between zero and those of $p$,
with maximum on $F$ strictly above $2\theta$ and
at most $3\theta$, and maximum on $O$ at most
$3s_0K\theta$. On a changed bit in $R_1$,
$\widetilde p b_j v_j\ge-(D_j+E_j)/2$. Therefore
\[
 (-R_j+\sigma_j\widetilde p b_j)_+
       \le(-R_j)_++\widetilde p b_jv_j+(D_j+E_j)/2 .
\]
On an unchanged bit this follows directly from the
definition of $A_j$. On $R_0\setminus R_1$ pay
$|\widetilde p b_j|$ beyond the signed increment.
Thus the wrong-endpoint sum at $w$ for $d_*,\mu+\widetilde p$
is bounded by
\[
  \tfrac32(2L_0+2\kappa t)+L_0/2+
       3s_0K\theta(A+(n+1)g)\le t.
\]
The box has the required margin by the mass $1-\kappa$
at $\mu_*$ and its choice in Section~\ref{sec:central}.
The pair is tested and contradicts survival in $F$.

On $R_1$ we have
\[
       p b_jv_j\ge 3U_j|v_j|/8-(D_j+E_j)/2 .
\]
Truncate $p$ preserving its evaluations on $F$, and
keeping all other evaluations between zero and their
previous values. The maximum is then at most $2s_0K\theta$.
On $R_1\setminus F$ this retains the inequality with
$U_j$ replaced by zero. Sum and use the stopping test
to get
\[
 \frac38\sum_{F\cap R_1}U_j|v_j|
   \le 2s_0K\theta(A+(n+1)g)+(3L_0+2\kappa t)/2.
\]
The at most $g$ further exceptions on $F$ cost at most
$g\theta$ in the first-row residuals. This proves
\eqref{eq:siteweight}.

For counting the removed positions use the vertex
modification at the end of Theorem~\ref{th:central}.
Keep $p$ on $F$ and on columns with $|pb_j|\le\theta$,
and keep the sign with magnitude at least $\theta$ elsewhere.
A vertex has maximum at most $2s_0K\theta$.
First omit from $R_1$ the bits with $|pb_j|>\theta$
and $pb_jv_j<0$. These use at most $J_1/\theta$ bits,
where $J_1=(3L_0+2\kappa t)/2$. On the rest the same
lower bound with $U_j$ holds at the vertex. Hence the
removed distance is at most
\[
 (n+1)g+J_1/\theta+
    \frac{256p_0^2}{3\beta\theta}
         \big(2s_0K\theta(A+(n+1)g+J_1/\theta)+J_1\big).
\]
For the free load multiply the sum of this expression
and $A$ by $s_0K$, as in Theorem~\ref{th:central}.
Use \eqref{eq:sitetheta} and the upper bound on $K$
to obtain \eqref{eq:sitedia}.
\end{proof}

\clearpage
\subsection*{Symbols used in the feasibility argument}
\begin{center}\small
\begin{tabular}{@{}p{.24\linewidth}p{.71\linewidth}@{}}
\toprule
Symbols&Meaning and when the values change\\\midrule
$n,r,s,\Delta,|I|$&Original brick count, row counts, largest entry bound and input length. These stay fixed.\\
$\bar k,D,J,X$&Row budget, bound on local quantities, bound for a short record exchange and common scale for the search.\\
$H,\xi,Z,m$&Safety factor, initial allowance, reciprocal of the residual cutoff and total allowance for tracked bricks. Here $m$ is a budget. In the few-brick theorem $m$ counts equations instead.\\
$R_*,\mathcal R$&Exchange radius and projected room required for recovery. Neither measures the input length.\\
$O,F,R_i$&Currently free positions, positions surviving a restriction and positions reserved for a second local comparison in brick $i$.\\
$A_i,A_i^+,l_i$&Two bounds on distances and the nondecreasing loss allowance. The capital letters with superscripts in this argument refer to bounds, not input matrices.\\
$U,V,w,x$&Known product, proof product, computed reference tuple and the feasible tuple followed only in the proof.\\
$P,\Lambda,T,\Psi$&Body of possible changes, lattice, projection and normalized volume. These are updated at a node.\\
$a,v_a,b_a,B_a,\lambda_a$&Resolution index and its grouping ratio, lower and upper thresholds and rescaling. The index $a$ here is unrelated to $\Delta_A$.\\
$F_j,q_j$&Price installed at step $j$ and size of its family of comparisons. Old prices are evaluated in the coordinates at installation.\\
\bottomrule
\end{tabular}
\end{center}
For the input we use $A_i$ for a linking matrix and $B_i$ or $D_i$ for a local matrix. When discussing a product of local caps we write $B$ without an index. Right-hand sides are vectors. Scalar coefficient caps are always nonnegative.
\clearpage

\section{Parameters and local bounds}\label{sec:sitedata}
Use the following choices in Sections~\ref{sec:framework},
\ref{sec:phase}, \ref{sec:terminal} and \ref{sec:tracking}
when applying their constructions below. Keep $k$ for
the original parameter. Allow up to $\bar k=10^6 k$
local rows, use $s_0=\bar k$ in all local upper bounds,
and set
\[
 \begin{gathered}
 D=(100\bar k\Delta)^{10\bar k},\quad
 J=D^{50000},\quad X=(JD)^{1000},\quad
 H=10^6\bar k\lceil\log_2 X\rceil ,\qquad H^{\bar k}\le D,\\
 \xi=X^{-1000},\qquad Z=X^{10000},\qquad
 m=X^{10^7},\quad R_*=mX^{10^5},\quad \mathcal R=X^{115}.
 \end{gathered}
\]
The symbol $Z$ here is a scalar cutoff. The set in
Section~\ref{sec:terminal} called $Z$ there is unchanged.
Use the local bounds $G,g,M$ defined above with
the indicated row bound. In particular $G,g,M\le D$
and $N=X^{120}$, $\delta=X^{-40}$ and $\epsilon=X^{-4}$. We will not increase $m$ or $R_*$.

Let $a_{\max}=\lceil\log_2(8r)\rceil$. Take $U_0$ to be
the smallest power of two at least $X^{1000}$ whose binary
logarithm is divisible by $2^{a_{\max}}$. For each resolution
$a=0,\ldots,a_{\max}$ define
\begin{equation}\label{eq:siteres}
 \begin{split}
 v_a=U_0^{1/2^a},\qquad
 b_a=m/v_a^{20},\qquad B_a=m v_a^{40},\qquad
 \lambda_a=(U_0/v_a)^{100}.
 \end{split}
\end{equation}
All $v_a$ are integers, $H^{10^5}\le v_a\le U_0\le X^{2000}$.
Put $\rho_*=10U_0^{100}<X^{201000}$ and
$N_h=X^{205000}$. The thresholds $b_a,B_a$ concern the
same price multiplied by $\lambda_a$. We have
\begin{equation}\label{eq:sitenested}
                   B_{a+1}/\lambda_{a+1}\le b_a/\lambda_a .
\end{equation}
These generous constants separate estimates on physical
length from the smaller allowances in the price comparisons.

\paragraph{Why the scales are separated.}
The following checks explain the margins used later. They concern the common-cap parameters of this section.
\begin{enumerate}
\item Let $t=100\bar k\Delta$. Then $\log X=500010000\bar k\log t$. Hence $H\le 10^{15}\bar k^2\log t\le t^{10}$ since $t\ge 2\cdot10^8$. This proves $H^{\bar k}\le D$. In particular $H^{O(r)}=X^{O(1)}$ in the site count.
\item Since $2^{a_{\max}}\le16r$,
$\log v_a\ge1000\log X/(16r)$. The preceding estimate gives $10^5\log H\le10^5\log D/\bar k$, proving $H^{10^5}\le v_a$. Thus one can pay for many brickwise losses without exhausting a price threshold.
\item As $v_{a+1}^2=v_a$, the ratio of the two sides of \eqref{eq:sitenested} is $v_a^{70-80}=v_a^{-10}$. This is the unused margin between adjacent tests.
\item The term $mX^{3400}/Z=mX^{-6600}$ is small even after multiplication by $1+G\le1+D$. This is the error from changing the small residuals in Section~13. The number of high bricks contributes at most $N_h\xi=X^{204000}\le m$.
\end{enumerate}
For $\bar k=10^6 k$ the identity above gives $X=(100\bar k\Delta)^{500010000000000 k}$. This is only an intermediate scale. The full time is $X^{O(k)}|I|^{O(1)}$ and the remaining constant in $O(k)$ has not been optimized. Asymptotic agreement in the power of a parameter does not give agreement of leading constants.

\paragraph{Additional rows.}
Start with the binary reduction and local descriptions
of Section~\ref{sec:framework}. The search can add local
equations and fresh unit bits. All added local coefficients
are $0,\pm1$. A new bit has zero entries in all current
weight rows, and later modular rows can give it a weight.
Also allow a supply of extra unit bits fixed to zero
in the known record, with other fixed values in a marked
record in the proof. Only the needed number is used there.
Thus old and new assignments in a given brick still obey
the same list of equations, allowing exchange on all the
bits, including these extra bits. Regard the fixed supply
as part of the record from its introduction. Deleting the
new coordinates projects every new choice to its earlier
choice, apart from representatives exchanged at identical
load and weight. Local target shifts from the added rows
are allowed. A procedure finding a solution uses the
original equations and ignores all added bits.

Use the body and lattice of Section~\ref{sec:measure}.
Adding rows in this way can only shrink both in the old
weights. In a real combination defining the body or a
formal integral kernel, just erase the new coordinates.
The same is true for a completed pair of records, and
the lengths do not increase. In particular all comparisons
of the volume $\Psi$ remain applicable.

\subsection{Comparing loads}
For a free set $O$ of rank $a>0$, set
\[
 \chi_O(v)=\frac{1}{I_O}\max_C
            |\det_{\mathcal Z_O}(C,v)|,\qquad
 W_O=H^{100a} I_O^{10} .
\]
Here $C$ ranges over lists of $a-1$ columns in $O$,
and determinants are taken in a lattice basis of the saturated
lattice $\mathcal Z_O$. In rank zero put $\chi_O(0)=0$ and
$W_O=1$. The following properties are useful:
\[
  \chi_O(v)\le |v|_O\le s\chi_O(v),\qquad
  I_F\chi_F(v)\le I_O\chi_O(v)
  \quad(F\subseteq O,\ V_F=V_O).
\]
The first inequality follows by expanding a shortest
representation. For the second, express $v$ in a largest
basis by determinants. The last follows by inclusion of
the lists $C$. Also $1\le W_O\le X$ and $H<X$, by
$I_O\le(\sqrt{s}\Delta)^s$ and the definitions of $D,J,X$.
One may enumerate bases on the distinct column types to
compute $I_O$.

\paragraph{Two types of bounds.}
The known product $U$ always uses actual records. A
tracked brick has only a single one. In the proof mark
every tracked brick and some further bricks, as specified
below. As before the hidden product $V$ fixes at a mark
the actual record of the followed feasible tuple $x$.
Previously marked bricks stay marked. Apart from changing
representatives and extending by new bits the same $x$
is followed. For price comparisons we declare some bricks
high in the proof. They all become marked. Before the
first such declaration a brick is called low. There are
at most $N_h$ high bricks over a whole successful path.
A further operation can switch a known tracked brick
permanently to a single bound. We will allow this for at
most $H^2 N_h$ bricks, whether or not they are high.

A known allowance $l_i\ge\xi$ starts at $\xi$, never
decreases, and is $\xi$ on every untracked brick. Require
\begin{equation}\label{eq:sitel}
                      \sum_{i\ {\rm tracked}} l_i\le m .
\end{equation}
In particular there are at most $m/\xi$ tracked bricks.
At a real step we may first raise the allowances and
track the bricks with increased allowances. Restriction
to a singleton record in such a brick takes place at
the end of the step.

Let $O$ be the free positions of a brick. Use the
determinant norm $\chi$ above.
For a pair of full choices $y,w$ write $e(y,w)$ for the
Hamming distance of their records. The public bound is
\begin{equation}\label{eq:sitelow}
           e(y,w)+\chi_O(B_O(y-w)_O)\le A_i .
\end{equation}
It holds for every pair in the known brick and also between
each hidden and each known choice if the brick is low or
has switched. Thus it always applies in an unmarked brick.
At a brick which has not switched we also maintain a known
set $R_i\subseteq O$, initially $O$, with a larger bound
\begin{equation}\label{eq:sitehigh}
 e(y,w)+\|(y-w)_{O\setminus R_i}\|_1+
          \chi_{R_i}(B_{R_i}(y-w)_{R_i})\le A_i^+ .
\end{equation}
This holds for both kinds of pairs even in high bricks.
The set $R_i$ is used only to compute estimates.
All of $O$ is free in the hidden brick, subject to its
record and the equations. No information about the
declarations in the proof is needed.

For a brick which has not switched the numerical bounds are
\begin{align}
 D^{12}l_i/\xi\le A_i&\le
 \begin{cases}
   D^{20000}l_i/\xi &\text{if untracked},\\
   X^{301}l_i/\xi &\text{otherwise},
 \end{cases}\label{eq:siteamax}\\
 X^{3000}(l_i+Z\rho_*)\le A_i^+
        &\le X^{3001}(l_i+Z\rho_*).\label{eq:siteaplus}
\end{align}
Raise $A_i$ to at least $X^{300}l_i/\xi$ in a tracked
brick. After a switch take $l_i\ge\rho_*$ and keep
\[
 X^{300}l_i/\xi\le A_i\le X^{3010}(l_i+Z\rho_*).
\]
Initialize at the lower bounds, using the initial cleanup
of Section~\ref{sec:framework}. After increasing $l_i$, raise
the bounds to the new lower limits if necessary. We will
prove the stated upper limits from the individual updates.

\paragraph{Immediate consequences.}
At an untracked brick the record diameter is at most
$D^{20000}$. In a tracked one the known diameter is zero.
Thus the length $J$ suffices for elementary changes, also
in the hidden product in which a marked record is fixed.
For the comparison between products one has
\begin{equation}\label{eq:sitelength}
 \sum_{\text{marks}} e(x_i,w_i)
                    \le mX^{3100}\qquad(w\in U).
\end{equation}
In fact charge the public bound at ordinary low marks.
Use the larger bound at all high or switched marks.
The latter contribute at most
$X^{3010}(m+(H^2+2)N_h Z\rho_*)$ up to the extra
untracked allowances, which are at most $N_h\xi$.
The same estimates apply to a hidden tuple in place of
$x$. A short exchange of all marked records costs at
most $mX^{3200}$ bits. The extra supply of units at
a new step will likewise have bounded cardinality.
Thus the estimates of
Sections~\ref{sec:terminal} and~\ref{sec:tracking}
using the exchange budget remain valid, with
$mX^{3300}$ as a common upper bound. In particular the
Lipschitz estimate \eqref{eq:Lip} holds with the present
$R_*$, whenever \eqref{eq:center} holds.

\paragraph{Dimension and time accounting for the local bounds.}
Here is the bookkeeping principle we will use. Ignoring
fresh rows, suppose a public update from $O$ to $F$ multiplies
a bound by at most
\[
     H^{500(a+1)}(I_O/I_F)^6,\qquad
                        a=\dim V_O-\dim V_F ,
\]
at a real step, including its final cleanup. We will use the
same bound independently for the transition of $R_i$, with
its own dimensions and indices. A modular operation with
rank loss can instead use $H^{100a}(I_O/I_F)^6$. At equal
rank it will use only a factor $I_O/I_F$ and an additive
term at most $X^{160}$ inside this factor, in a tracked
brick. These estimates allow the following convention:
take the indicated upper bounds as the actual updates.
At an insertion of $q$ equations, each extending the
relevant old columns and having a fresh unit column,
the rank goes up by $q$. The index of the enlarged set
is at most $\bar k^q$ times its previous index.
Indeed the new span is the old span times the new
coordinate space. Expand a determinant in the new rows.
There are at most $\bar k^q$ nonzero terms after expanding
down to the old rows. We apply this also to $R_i$, where
some of the added rows are identically zero and are omitted.

For clarity a step with an insertion and then a cleanup
uses the above real-step bound for the restrictions just
before insertion and again for the cleanup. A cleanup with
no rank loss can use this same bound. Up to the limits of
$5r$ real steps and $\bar k$ total local rows, the sum of
rank losses in either chain is at most $\bar k$. The
product of the decreasing index ratios is at most
$D\bar k^{\bar k}\le D^2$. The total multiplicative factor
in either chain is at most
$H^{500(\bar k+10r)}D^{12}\le D^{1000}$.
A switch starts a new public chain with a copy of the
larger bound times at most $H^{10}$. The additive terms
at equal rank in at most $(5r+1)H$ modular tests fit
inside $X^{200}$ before the multiplicative factor.
All lower limits are nondecreasing. These calculations
give \eqref{eq:siteamax}--\eqref{eq:siteaplus} and the
switched limits with room for rounding positive bounds
up to integers. One may use the exact integer ceilings
of the baseline bounds and take rational index ratios.

\section{A batch of modular restrictions}\label{sec:phase}

We will need a correction at an unknown tuple. Its records on
marked bricks need not occur in the known product. In particular,
a test which only certifies a correction at the known reference
would be insufficient.

Use the parameters and bounds of Section~\ref{sec:sitedata},
including $\epsilon=X^{-4}$ and $\delta=X^{-40}$.
Fix a known tuple $w$ with the multiplicity condition
throughout this calculation. Write $v_i=B_Ow_O$ in
brick $i$. To initialize, apply the cleanup of
Section~\ref{sec:framework} with reference $w$. Equation (4)
at zero load difference gives diameter plus load norm
at most $D^9$ by comparison through $w$. Thus the initial
lower bounds with $R_i=O$ on the resulting free set suffice.
All known records initially have a completion.

\begin{lemma}[One modular batch]\label{lem:batch}
Start with $\Psi\le X^r$, the reference and the bounds above,
and use the row and length budgets of Section~\ref{sec:framework}.
There is a deterministic calculation independent of the hidden
data with the following conclusions.
\begin{enumerate}
\item Some bricks are restricted to their reference records,
and some of their free positions are added to those records,
at reference values. The same positions in the hidden product
are fixed at their actual values. Mark all such bricks.
At exit the bounds of Section~\ref{sec:sitedata} hold,
subject to the additions and switches proved below.
Newly disabled bricks are tracked. Previously marked bricks
keep their marks. The reference still
satisfies the multiplicity condition. The maximum diameter
of the known records does not increase.
\item The calculation makes at most $H$ successful tests.
A test may adjoin one integral row to the weights. Each row
retained multiplies $\Psi$ by at most $X^{-36}$. A successful
test without a retained row either drops rank or multiplies
$\Psi$ by at most $1/2$.
\item In the resulting hidden product, from \emph{every}
tuple and avoiding any $N/2$ or fewer prohibited positions,
there are at most $X^{102}$ disjoint changes of length at
most $J$ each. Their subset sums of weights contain
\begin{equation}\label{eq:reserve}
                        z+(10dP\cap\Lambda)
\end{equation}
for an attainable subset sum $z$, with the final $d,P,\Lambda$.
A whole record counts as one position. All subset sums lie
in $X^{102}P$ and all the changes together use at most
$X^{103}$ actual bits. The changes and witnesses for
\eqref{eq:reserve} are constructible given the product, the
tuple and the prohibitions.
\end{enumerate}
\end{lemma}

The construction uses a grid on the space of characters, a
test on each brick, and finally a subset sum calculation.
We give details including why the tests work when record
values are unknown.

\subsection{Extending phases on free bits}
Write $\|u\|_{\mathbb R/\mathbb Z}$ for distance to the
nearest integer. A phase is taken modulo one, with this
distance as magnitude. Suppose the multiplicity condition
holds at $y$, and free bits have phases $a_j$. If the
phase of every applicable free change of length at most
$G$ at $y$ has magnitude at most $\tau$, then some row
$\lambda$ satisfies
\begin{equation}\label{eq:phaseextend}
         \|a_j-\lambda b_j\|_{\mathbb R/\mathbb Z}
                          \le D^8\tau\qquad (j\in O).
\end{equation}

To see this orient columns and phases by $1-2y_j$.
Every signed type is in a minimal nonempty zero sum of
length at most $G$. Its negative is a nonnegative rational
combination of types, so clear denominators and split into
minimal sums. Such a sum can use any prescribed occurrence
and avoid any other prescribed occurrence of its type,
by multiplicity. Interchanging them shows that phases at
equal signed types differ by at most $2\tau$.

An integral formal kernel vector $h$ has phase of magnitude
at most $D^3\|h\|_1\tau$. For each negative unit add a
minimal zero sum through that position. The nonnegative
result has length at most $(G+1)\|h\|_1$. Split it into
minimal sums with repetitions. Each can be realized using
distinct positions, at a phase error at most $2G\tau$.
Subtract the added sums to obtain the claimed estimate,
since $1+(G+1)(1+2G)\le D^3$.

Use independent coordinate rows of the local matrix and
choose a largest absolute determinant column basis $C$ of
rank $a>0$. The coordinate lattice generated by $C^{-1}b_j$
contains $\mathbb Z^a$ with index at most $|\det C|\le D$.
It has a triangular basis $R$ with entries of modulus at
most one. Indeed, apply column Hermite form after clearing
denominators and scale back. Successive pivot groups contain
the integers and off-diagonal entries can be reduced by the
pivot in their row. Consequently $|\det R|\ge 1/D$ and
every coordinate of $R^{-1}C^{-1}b_j$ has modulus at most
$a!D$ by cofactors. The columns of $CR$ are integral and
have maximum norm at most $s\Delta$. Each is a signed sum
of original oriented columns of length at most
$(2s^2\Delta+1)^s\le D$. Append its negative to a shortest
representation and apply the minimal zero-sum bound.
Define $\lambda$ by the phases on these representations,
choosing arbitrary real representatives. Subtracting the
indicated integer combination of the representations from
a unit vector gives a kernel vector of length at most
$1+a\cdot a!D^2\le D^4$. Its phase is the error in
\eqref{eq:phaseextend}. Undo orientations and extend by
zeros on the omitted rows. Rank zero follows from singleton
changes.

\paragraph{Finding a multiplier despite errors.}
For a specified set of columns suppose a comparison row fits
all but $b$ phases at radius $\rho<1/4$. We can find a row
fitting all but $2b$ at radius $4\rho$ without knowing $b$.
For each unsigned column type take a center of a closed arc
of radius $\rho$ covering the largest possible number of its
phases. Use that number as weight. Find a row maximizing
the weight of centers within $2\rho$ of its evaluations.
In a type where the comparison row fits a strict majority,
its arc intersects the chosen arc. The comparison row
therefore captures this center and its weight is at least
the number of comparison fits there. On all other types
the comparison fits in total number at most $b$. Each
captured center contributes its full weight of actual fits
at radius $3\rho$. This proves the assertion.

The centers are found by sorting on the circle. Restrict
the row to $[0,1]^s$ by integrality. The condition for one
center is a union of $O(1+s\Delta)$ closed strips. At a
maximizer keep one passing strip for each captured center.
A vertex of their intersection with the box is still a
maximizer. Thus it suffices to enumerate intersections of
$s$ independent boundaries from all strips and the box.

\subsection{Characters to test}
A character is a linear form on the span taken modulo forms
integral on $\Lambda$. For $d>0$ take a tuple of $d$
independent vectors from the spanning list in
Section~\ref{sec:measure}. Replace a tuple member whenever
a list vector has corresponding coordinate of magnitude
greater than two. The index of the tuple lattice in
$\Lambda$ more than doubles and is bounded by $\Psi$ by
the crosspolytope estimate. In the final tuple all points
of $P$ have coordinates of modulus at most $20J^2$, by
the coefficient bound of that section.

Grid the dual tuple coordinates modulo one with step at
most $\delta/(320dJ^2)$, using equal intervals. Include
all cosets of the dual tuple lattice modulo the dual of
$\Lambda$, at most $\Psi$ in number. This approximates
every character to within $\delta/8$ on $P$ modulo an
integral form. Test every grid character with no
representative of modulus at most $\epsilon$ on $P$.
Such a small representative would have the unique centered
fractional evaluations on the tuple. Check that the
difference is integral on the generators of $\Lambda$,
and check the modulus on $P$ by linear programming.
Cosets are computed by integer normal forms.

\subsection{A test and its rejection certificate}
In a batch keep a set $\mathcal D$ of bricks whose records
have already been restricted by successful tests in this

batch or at an earlier stage. Call them disabled.
Initially this set consists of the tracked bricks.
For each grid character $\theta$ choose a rational extension
to the ambient coordinates and reduce its coefficients
modulo one. Keep this same extension throughout the test
and when constructing the new row. Individual columns may
lie outside the span of weight differences.
The meaning of rejection is
as follows.
\begin{quote}
At every tuple of every current hidden product, even after
prohibiting any $N$ positions, there remains an applicable
change in one brick of length at most $J$ and phase
of magnitude greater than $\delta$.
\end{quote}
A rejection leaves all data unchanged. The proof of this
assertion uses the bound on marks verified below.

\paragraph{Bricks outside $\mathcal D$.}
Call such a brick active if at $w_i$ some change of length
at most $J$ in the known product has phase of magnitude
greater than $\eta=X\delta$. Write $\mathcal C$ for the

active bricks. Reject if $|\mathcal C|>N_h+N$.

Indeed suppose a tuple admits no change as in the rejection
assertion. Outside $\mathcal D$, at most $N_h$ bricks are
initially marked and at most $N$ bricks meet prohibitions.
In any other brick the known and hidden local sets coincide.
Transport a proposed change at $w_i$ to the tuple. Partition
the difference toward $w_i$ into independent changes of length
at most $J$, as in Section~\ref{sec:framework}. Apply only
the parts touching the proposed change, counting the record
as one position. At most $J+1$ parts are needed. The proposed
change can now be applied with the same increment. Each
endpoint is at distance at most $(J+2)J$ from the tuple.
Partition each of these differences anew into short changes.
The proposed phase has magnitude at most
$2(J+2)J\delta\le\eta$. Thus the brick cannot be active.
In particular, marks made in this batch are never charged
again in the test on $|\mathcal C|$.

On every remaining brick outside
$\mathcal D\cup\mathcal C$ keep the full description.
At $w_i$ use \eqref{eq:phaseextend} and the multiplier
search at radius $D^8\eta$ for phases $\theta L_j$.
All the positions then fit at radius $4D^8\eta$.

\paragraph{Individual tests on $\mathcal D\cup\mathcal C$.}
Test only the free positions of each of these bricks. Use
the sign test of Section~\ref{sec:sign} with $v=v_i$.
Enumerate the sign patterns of $qb_j$ including the all-zero
pattern. On $Z$ use the multiplier search at radius
$D^8\delta$ with phases $\theta L_j$. For the row
returned take $E_0$ to consist of its errors at radius
$4D^8\delta$. Use only patterns with
\[
                        |E_0|\le 2(N+M).
\]
For each such pattern form $F_0=Z\setminus E_0$.
On $F_0$ at $w$ carry out the removal of small groups
and types outside the lineality space, obtaining $F$.

This cleanup is part of the test. Write $\rho=I_O/I_F$.
For enumeration, scale nonzero evaluations to absolute
values at least one. On $V_O$ the resulting polyhedron
has no lines, so there is a vertex where a basis of
evaluations takes values in $\{-1,0,1\}$. Enumerate these
choices over the distinct types. No value on the unknown
assignment is needed in this minimization.

To prove the certificate, suppose again that a tuple $u$
and at most $N$ prohibitions block all required changes.
In a tested brick delete the prohibited free positions,
then signed groups at $u$ with fewer than $G+1$ copies,
for a total of at most $N+M$ deletions. Separate the
lineality space of the remaining cone as in
Section~\ref{sec:framework}, obtaining a pattern $q$.
Every remaining position outside $Z$ is at its preferred
endpoint at $u$. On the remaining positions of $Z$ the
multiplicity condition holds and any short free change
was available at $u$ without touching the prohibited
positions. Hence \eqref{eq:phaseextend} applies at threshold
$\delta$, giving a comparison row. If $b_0$ deleted
positions lie in $Z$ and $b_1$ outside it, the search
gives $|E_0|\le 2b_0$, and $u_O$ in the sign program gives
\[
          d_q(u_O)\le b_1,\qquad
          \alpha(q)\le b_1+T,\qquad T=|B_Ou_O-v_i|_O .
\]
Using (4) on $O\to F_0$ and $I_{F_0}\ge I_F$ shows
\[
             d_q(w_O)\le 40s\rho(T+N+M).
\]

\paragraph{Acceptance criteria.}\label{sec:sitephase}
When any tested brick has no eligible pattern, reject.
Use the following rule to choose among eligible patterns.
For every individual test use the enumeration of
sign patterns and the requirement $|E_0|\le2(N+M)$.
Write $F$ for the final set for the pattern including its
cleanup. Prefer a pattern satisfying
\begin{equation}\label{eq:sitelowphase}
       d_q(w_O)\le H^4(I_O/I_F)(A_i+N+M) .
\end{equation}
If none exists at a switched brick, reject. If there are
more than $N_h$ unswitched bricks requiring exceptions to
\eqref{eq:sitelowphase}, reject. At each exception try the
test again using $H^5 A_i^+$ in place of $A_i$. If any
such test fails reject. On success switch these bricks,
discarding the separate $R_i$ and raising $A_i$ to
$H^5 A_i^+$ and $l_i$ to at least $\rho_*$. These
allowances also suffice before carrying out the restriction:
the triangle inequality and
$|\cdot|_{R_i}\le s_0\chi_{R_i}$ imply
\eqref{eq:sitelow} with the raised allowance. Use
\eqref{eq:sitelowphase} with that allowance.

To verify every rejection, suppose a tuple of the current
hidden product admits no required change avoiding a specified set of at most $N$ prohibited positions. In a tested brick the
comparison pattern constructed at that tuple in
the calculation above satisfies
\[
 d_q(w_O)\le 40s_0(I_O/I_F)
             \big(|B_O(u-w)_O|_O+N+M\big).
\]
Thus every low or switched brick has a preferred pattern.
There can be at most $N_h$ exceptions, and the larger test
works there by \eqref{eq:sitehigh}. This gives exactly
the required rejection certificate. It applies also to
the known product on every successful path by taking
only known choices in these comparisons.

\paragraph{Success.}
If the character passes, disable $\mathcal C$, retaining
in the known product just the reference record in each
such brick. In all disabled bricks keep free just $F$
from their individual tests, including the cleanup.
Each removed position is added to the record at the
reference value. In the hidden product the enlarged record
is fixed at its actual value, and all free completions
remain allowed. The fitted rows continue to fit on the
remaining positions. In particular no cleanup will be
needed after the final rejection certificates are obtained.

\subsection{Updating the bounds}
Each newly disabled brick is tracked with allowance $\xi$
until a switch, raising its public baseline as in
Section~\ref{sec:sitedata}.
We record a consequence of (4) that applies also to the
analytical sets. Write $L_0=3(N+M)$ and $c_0=1000s^3$.
For any $S\subseteq O$, $S'=S\cap F$ and bit assignments
$u,z$ on $S$, write $h=u-z$, $\rho_S=I_S/I_{S'}$ and
$\xi_S(h)=\chi_S(B_Sh)$. Write $a_S(z)=\|(z-w)_{S\cap(F_0\setminus F)}\|_1$. Then
\begin{equation}\label{eq:phasepair}
 \|h_{S\setminus S'}\|_1+\xi_{S'}(h_{S'})
   \le c_0\rho_S\big(\xi_S(h)+d_{q|S}(z)+a_S(z)+L_0\big).
\end{equation}
Here the endpoint distance uses just the columns of $S$.
Apply (4) first on $S\to S\cap F_0$ with reference load
$B_Sz$. The input load norm is at most $s\xi_S(h)$ and
$\alpha\le d_{q|S}(z)$. Apply it again on the cleanup
with the restricted reference load. The separating form
used at $w$ may have wrong endpoints at $z$. For this
second application one can always use
\[
  \alpha+|E_0^{\rm clean}|
       \le M+\| (z-w)_{S\cap(F_0\setminus F)}\|_1 .
\]
Indeed only small groups can be wrong at $w$, even when
using a subset $S$. The two index ratios multiply to
$\rho_S$. If $S$ and $S'$ have equal rank, both separating
forms vanish on the corresponding spans and at most
$L_0$ positions of $S$ are removed. In this case the
determinant norm gives the sharper estimate
\begin{equation}\label{eq:phasesame}
  W_{S'}\big(\|h_{S\setminus S'}\|_1+\xi_{S'}(h_{S'})\big)
       \le W_S \xi_S(h)+2W_S L_0 .
\end{equation}
The new load difference is the old one minus the
contribution of at most $L_0$ bits. Each has old norm
at most one. This proves \eqref{eq:phasesame} without a
repeated factor depending on $s$.

On a success use \eqref{eq:phasepair} with $S=O$ at the
reference $w$. The restricted known record is the record
of $w$. At a rank drop \eqref{eq:sitelowphase} and the
tracked baseline give the public update of Section~\ref{sec:sitedata}. At equal rank only $3(N+M)$ positions are
removed. The determinant estimate
\eqref{eq:phasesame}, before weighting, gives the allowed
equal-rank update. For $R_i$ take $S=R_i$, $S'=R_i\cap F$.
Here $d_{q|S}(w_S)\le d_q(w_O)\le A_i^+$ by the
separation of the two bounds and $I_O\le D$.
Use \eqref{eq:phasepair} in this set. A discrepancy on
the old complement transferred to the record is charged
only once. At equal rank in this set the same determinant
estimate applies. This proves the claimed updates in both
chains. These arguments apply also to arbitrary known
choices in the new product, with the old reference in
place of either endpoint on removed positions.

There is a detail about changing the known endpoint in
these estimates. At every success all new known choices
have the new record values of $w$ on the tested brick.
For the public estimate the remaining load is fixed
by that record. For $R_i$, one can instead apply
\eqref{eq:phasepair} directly to the desired pair on
$S$, using the new known endpoint in place of $w$.
It agrees with $w$ on $O\setminus F$, so that its
$d_{q|S}$ equals that of $w_S$ and its cleanup term
vanishes. This proves the bound for every required pair.

\subsection{The lifted row and the number of successes}
After a success write $P_0,\Lambda_0$ for the restricted
body and lattice in the old coordinates. Extend $\theta$
to the ambient coordinates and reduce its entries modulo
one, which does not affect the character by integrality.
Also reduce each local multiplier $\lambda$ modulo one.
On every remaining free position take the nearest integer to
\[
                        \theta L_j-\lambda b_j
\]
as new weight. On a disabled brick give its fixed record
new constant zero. On other bricks let $0$ index the
reference record, and give record $a$ the nearest integer to
\[
                  \theta(u_a-u_0)+\lambda(\beta_a-\beta_0).
\]
The error here is at most $\eta+4JD^8\eta$. In fact use
a completion of $a$ at distance at most $J$ from the
reference, by the local exchange. Its full change has
phase of magnitude at most $\eta$ by inactivity, and its
free load changes by $\beta_a-\beta_0$.

For the resulting body $P'$ in coordinates $(y,t)$,
\[
                 y\in P_0,\qquad
                 |t-\theta y|\le X^{-38}.
\]
Indeed a record pair has new weight equal, up to twice
the preceding error, to $\theta(u_a-u_b)$ minus
$\lambda(\beta_b-\beta_a)$. The local multiplier thus
cancels on every combination defining the body. Every
distinct record pair costs at least one unit of length,
so the total error is bounded by
$J(2\eta+(2J+1)4D^8\eta)\le X^{-38}$.

Retain the row if it increases rank over the restricted
span of dimension $d_0$. The projection onto $\Lambda_0$
is surjective and the vertical lattice kernel has spacing
at least one by integrality. Integrating the lengths of
the vertical sections gives
\begin{equation}\label{eq:phasevol}
 \Psi(P',\Lambda')\le(d_0+1)X^{-38}\Psi(P_0,\Lambda_0)
                       \le X^{-36}\Psi(P,\Lambda).
\end{equation}
Otherwise discard the row, keeping the restrictions. If
$d_0<d$ charge a rank drop. If $d_0=d$ but the sublattice
is proper, its index is at least two. In the remaining
case the dependent row defines a form $h$ integral on
$\Lambda$. The modulus of $h-\theta$ on the old body
exceeds $\epsilon$ by the choice of character, whereas
it is at most $X^{-38}$ on $P_0$. A central slab of
relative half-width $\xi$ in a symmetric convex body of
dimension $d$ contains at most a fraction $d\xi$ of its
volume. Indeed the central section has greatest area by
Brunn--Minkowski, and the two cones from it to extremal
points lower bound the total volume. Thus in this last
case too the potential falls by at least a factor two.

After a success restart the grid calculation. Stop when
$d=0$ or every tested character has been rejected.
Since $1\le\Psi\le X^r$, within the batch there are at
most $r$ retained rows, at most $6r+r$ rank drops with
no retained row and at most $r\log_2 X$ other successes.
This proves the stated step count.

Each batch adds at most $H(N_h+N)$ tracked bricks,
with new allowance $\xi$ until a switch or a real price
increase. There are at most $H N_h$ switches per batch,
with allowance increment at most $\rho_*$ each.
Consequently these increments over $5r+1$ batches
cost less than $m/10$ in \eqref{eq:sitel}, and the
number of switches fits the stated bound.

\subsection{Disjoint corrections}
For $d=0$ take the empty family. Otherwise fix any final
hidden product, any tuple in it and any allowed prohibitions.
Run $X^{100}$ rounds. In each round add disjoint applicable
changes of length at most $J$ as long as their subset
sums within the round remain distinct. All positions used
are unavailable also in subsequent rounds. A family of $j$
changes with distinct subset sums has
\[
                 2^j\le\Psi(1+40jJ^2)^d .
\]
Indeed all sums are in $jP$ and lie in at most $\Psi$
translates of $\mathbb Z^d$ in the tuple coordinates.
Thus $j<X$, by $d\le6r$ and $\Psi\le X^r$.
Throughout, at most $X^{101}(J+1)<N/2$ new positions
are prohibited. This proves the bounds on total lengths,
the number of changes and the size of their subset sums.
All subsets are applicable because changes in a brick
have disjoint supports, including the record.

Consider any character $\theta$ with no representative
bounded by $2\epsilon$ on $P$. The nearby grid character
was tested, since a representative of modulus at most
$\epsilon$ there would give one of modulus at most
$\epsilon+\delta/8$ for $\theta$. At the end of each
round, the rejection certificate gives a remaining change
with phase of magnitude greater than $\delta$ at that
grid point. Its phase at $\theta$ has magnitude at least
$\delta/2$, because its weight is in $P$. Maximality
expresses this weight as a signed sum of selected weights
of the round with coefficients $0,1,-1$, by equating
two colliding subset sums after adjoining the change.
By Cauchy--Schwarz the squared magnitudes of the selected
phases sum to at least $\delta^2/(4X)$ in the round.

Independently select each collected change with probability
one half. Let $p$ be the distribution of the sum and
$\widehat p$ its Fourier transform on the dual torus of
$\Lambda$. Take a maximizer $z$ of $p$. For the preceding
characters, the inequality
$|\cos(\pi u)|\le \exp(-2\|u\|_{\mathbb R/\mathbb Z}^2)$
gives
\[
             |\widehat p(\theta)|
       \le \exp(-X^{100}\delta^2/(2X))
       < X^{-1000(r+d)} .
\]
By the same tuple count the support has size at most
$X^{200(r+d)}$, so $p(z)\ge X^{-200(r+d)}$.

Take any $v\in 10dP\cap\Lambda$. Every remaining character
has $\|\theta v\|_{\mathbb R/\mathbb Z}\le20d\epsilon
\le X^{-2}$. To show $p(z+v)>0$, put $a=X^{-2}$ and
use the even periodic cutoff which is one up to distance
$a$ from the integers, decreases linearly to zero at $2a$
and vanishes beyond. Multiply it by $e^{2\pi i u}-1$,
calling the result $f(u)$. Cauchy--Schwarz and Parseval give
\[
 \sum_{j\in\mathbb Z}|\widehat f(j)|
 \le \left(\sum_{j\in\mathbb Z}\frac{1}{1+j^2}\right)^{1/2}
 \left(\|f\|_2^2+\frac{\|f'\|_2^2}{4\pi^2}\right)^{1/2}
 \le 100\sqrt a .
\]
Here the support has length $4a$, $|f|\le4\pi a$
and $|f'|\le6\pi$ away from breakpoints. In Fourier
inversion for $p(z+v)-p(z)$ replace the difference
factor $e^{2\pi i\theta v}-1$ by $f(\theta v)$.
This costs at most $2X^{-1000(r+d)}$ by the estimate
on the other characters, with normalized Haar measure.
Each Fourier term of the replacement contributes its
coefficient times $p(z+jv)$ for some integer $j$,
which is bounded in probability by $p(z)$. Therefore
\[
     |p(z+v)-p(z)|\le
           100 X^{-1}p(z)+2X^{-1000(r+d)}<p(z).
\]
The two powers of $X$ in this comparison serve different purposes. The contribution on the small characters is proportional to the maximum atom, even if the atom is tiny. On the other characters division by that atom costs at most $X^{200(r+d)}$, leaving relative error at most $2X^{-800(r+d)}$. A uniform additive error of order $X^{-1}$ on both regions would not suffice.
This proves \eqref{eq:reserve}. A table counting subset
sums finds a maximizer and witnesses deterministically.

The proof actually works for both the known and hidden products with
the larger target
\begin{equation}\label{eq:sitecorr}
                   z+(XP\cap\Lambda).
\end{equation}
Indeed, for the remaining small characters we still have
$2X\epsilon\le X^{-2}$ in that proof. The number of
positions and the physical length bounds there are unchanged.

\subsection{Implementation of a batch}
Each grid uses $X^{O(r)}$ trials, counting the dual
cosets. For a sign pattern or a multiplier there are
at most $(2\Delta+1)^s$ types, giving
$(2s\Delta)^{O(s^2)}$ trials per brick. All center
calculations, normal forms and tests of linear programs
use polynomial bit complexity. In particular a grid
is reconstructed from the current integral data at each
restart. The rounding uses representatives in $[0,1)$
in each ambient or local coordinate. It is enough to
store differences of record weights from the reference.
If old free weights and record differences are bounded
in modulus by $A\ge J\Delta$, the newly adjoined row
has entries and record differences bounded by $30kA$,
using $|\beta_a-\beta_0|_\infty\le J\Delta$.

For tests of activity and for greedy choices at a given
point, try a change of record separately, then tabulate
free changes by length at most $J$, local sum change
and increment of the current weights. This uses at most
\[
       (1+2J\Delta)^{O(s)}(1+2JA)^{O(r)}
\]
keys up to polynomial factors when $A$ bounds the
current coefficients as above. Exclude prohibited
positions. For a fixed record choice, a single realization
per key suffices. A table of signed sums tests whether
an added change would destroy distinctness. These
tables, and the final subset sum table, have $X^{O(r)}$
possible sums by the tuple count. Their count entries
need at most $1+X^{101}$ bits. Retaining predecessors
supplies actual changes and witness subsets. The
calculation is polynomial in the description length
apart from the displayed parameter factors and the
stated grid and enumeration costs. This completes the
proof of Lemma~\ref{lem:batch}.

\section{Prices at an unknown tuple}\label{sec:cut}
Let $T$ map the current weight span onto a space of dimension
$e$, retaining the original linking differences. Use consistent
affine origins. Section~\ref{sec:tracking} describes the choice

of $T$. Use the parameters of Section~\ref{sec:sitedata}.
An image of $x$ is a known-product tuple obtained by exchanging
the marked records with any point of $U$, using the short
exchange, leaving unmarked bricks unchanged. The procedure
carries a point $b_0$ in the projected affine span satisfying
\begin{equation}\label{eq:center}
          Ta(z)\in b_0+R_* TP\quad
                    \text{for every image }z ,
\end{equation}
on one branch carrying a successful tuple. Here $a$ denotes
the weight map. Other branches need not have this property.

\subsection{Approximation on the hidden product}
Write
\[
 f(p)=\max_{y\in U}p(Ta(y)-b_0),\qquad
 F(p)=\max_{v\in V}pT(a(v)-a(x)).
\]
For $g=F-f$ we have
\begin{equation}\label{eq:Lip}
       |g(p)-g(p')|\le 2R_* h_{TP}(p-p').
\end{equation}
Take maximizers $v$ for the first hidden price $p$ and $y$
for the second known price $p'$. Exchange their marked settings
to obtain $u\in U$, $v'\in V$. Each exchange changes at most

$mX^{3200}$ bits on each side by \eqref{eq:sitelength}
and the short exchange.
Comparing $v$ with $x$ and $u$ with any image $z$ gives
\[
        a(v)-a(x)-(a(u)-a(z))\in mX^{3300} P .
\]
Indeed in a marked brick the hidden record difference vanishes.
The remaining expression uses the pair of known records of
$u,z$ and the difference of the two short free corrections.
Their first components in the definition of $P$ cancel.
Compare the maxima at $p,p'$ with $u,v'$ respectively.
Conservation of both sums bounds $g(p)-g(p')$ by $p-p'$
on $T(a(v)-a(x))-(Ta(u)-b_0)$. Now use \eqref{eq:center}
and interchange the prices.

We say the tuple has projected room if
\begin{equation}\label{eq:room}
             \mathcal R TP \subseteq T(\operatorname{conv}a(V)-a(x)).
\end{equation}
On failure, separation gives a $p$ with
$h_{TP}(p)=1/\mathcal R$ and $F(p)\le1$. In dimension zero the

condition holds automatically.
\section{Keeping track of the projection}\label{sec:tracking}

Let $\pi$ denote the original linking coordinates. Initially
$T=\pi$. Whenever a batch adds a row, extend $T$ by
zero on it. If the span shrinks, restrict the old map and
use independent image coordinates. At times we will append
a functional, as specified below. Thus $\pi$ always factors
through $T$. Choose a known weight in $U$ as affine origin
at every stage. All comparisons of centers use the known
translations of these origins. Write
\[
           \Psi_T=\Psi(TP,T\Lambda).
\]
Since $T$ is rational, $T\Lambda$ is a lattice in the
image span. The projection of a spanning list in $P$
contains a spanning list in $TP$, so $\Psi_T\ge1$.
At the root $T$ is injective and $\Psi_T=\Psi$.
At later nodes we bound $\Psi_T$ by telescoping
the changes described below.

\subsection{Propagation of centers}
Here are details on how to maintain \eqref{eq:center}
on some successful path. The image of $x$ means a
choice after short exchanges into $U$, as in
Section~\ref{sec:cut}. In one product, the weights of
any two images differ by at most $mX^{3300}P$. This follows
by subtracting their exchange corrections. On marked
bricks use the known pair of records and the free
corrections, as in the proof of \eqref{eq:Lip}.
At the root, before any restrictions, a feasible tuple
has no marks. Start at its prescribed projection, testing
for consistency with the affine span. Run the initial
batch before the first price step.

Consider one real step, followed by its batch, or the
initial batch alone. Denote the projected bodies before
and after by $D_1=TP$ and $D_2=T'P'$, writing them in
the same old output coordinates. We have $D_2\subseteq D_1$
and $T'\Lambda'\subseteq T\Lambda$. Use
$R_1,R_2$ for the successive $R_*$, with $R_1\le R_2$.
The new known product projects into the old known
product. On a successful branch the projected weights
of new images are in
\[
                        b_0+2R_2D_1 .
\]
To see this consider first the new actual tuple before
any replacement by a representative. Changes on old
marked records are absent. In old marked bricks compare
the new image to the old one via their two exchanges.
The old record of the new image and that of the old
image are both known records of the old brick. Their
distance plus the two free corrections gives a valid
length in the old body, since the identical actual
old record cancels. In newly marked bricks the actual
old setting was already known. In the other bricks a
replacement conserves the total old weight and load,
and any subsequent short exchange can be measured
from this replaced known setting. These comparisons
also work through a batch, since the actual settings
are simply fixed on successive subsets. In old
coordinates their total length is bounded by the
two exchange budgets times four, at most
$8mX^{3200}$, which proves the assertion.

Only centers near the new affine span are needed.
Intersect the last window with that span and cover
using translates of $R_2D_2/4$. The number of
centers required is at most
\begin{equation}\label{eq:netcharge}
          k^{O(r)}\frac{\Psi_{T,\rm old}}{\Psi_{T,\rm new}} .
\end{equation}
Indeed, translating the intersection to one of its
points puts it inside $4R_2$ times the section of
$D_1$ by the new linear span. Tile by cubes in a
spanning tuple of $D_2$ with absolute coordinates
at most two on $D_2$. Use side $R_2/(8e+8)$.
Keep tiles meeting the window, using linear programming.
Each is contained in the enlargement by $R_2D_2/4$.
Its volume is at least $(32e+32)^{-e}$ times
$\vol(R_2D_2)$ in the new dimension. Compare by
the cone argument in Section~\ref{sec:framework}.
This gives \eqref{eq:netcharge}. The tile for any one
new image covers all others after extension to the
radius $R_2$, with substantial slack. One can enumerate
occupied tiles by successive coordinate intervals
even if an axis-aligned bounding box gives many empty
tiles. For a fixed prefix of indices impose the
corresponding closed intervals. The next coordinate
ranges over a single interval by convexity. Every
prefix so generated has an occupied extension.

\subsection{Adding a projected direction}
At a node after a batch, test for a point of
$\operatorname{conv}a(U)$ with image in $b_0+R_*TP$.
If there is none the branch may be discarded.
Construct the sets $\mathcal O,K,Z,\Lambda_T$ of
Section~\ref{sec:terminal}. In particular $K$ contains
$6R_*P$ by the point just found. A zero kernel needs
no additional direction.

Otherwise compute a spanning tuple of $Z$ with coordinate
bound two. In these coordinates use an LLL basis with
parameter $3/4$ of the kernel lattice. If every
Gram--Schmidt length is at most $R_*^{-20}/(d+1)$,
nearest-plane rounding proves \eqref{eq:terminalcover},
since the unit one-norm ball lies in $Z$. If this test
fails, the last Gram--Schmidt length is at least
$2^{-d}R_*^{-20}/(d+1)$. The last coordinate functional
$\phi$ in this lattice basis is primitive integral
on $\Lambda_T$ and $h_Z(\phi)\le R_*^{21}$.
Extend it to a row $\widetilde\phi$ on the whole
weight span with
\[
               h_K(\widetilde\phi)\le R_*^{21}.
\]
This follows from the real extension theorem for linear
functionals and is computed by rational linear programming.
Use $T^+=(T,\widetilde\phi)$. In the new coordinate
the kernel of $T^+\Lambda\to T\Lambda$ has spacing
one by primitivity. Every fiber of $T^+P$ has length at
most $2R_*^{21}$, giving
\begin{equation}\label{eq:activate}
               \Psi_{T^+}\le R_*^{22}\Psi_T .
\end{equation}

The projected images now sought lie in $T^+\mathcal O$.
To cover this set as before use tiles for $T^+P$
at radius $R_*/4$. The old projections of the tiles
are inside $b_0+5R_*TP$ and their last coordinates
are in an interval of length at most $2R_*^{22}$.
Comparing volumes and using
the same unit spacing gives at most
\[
         k^{O(r)}R_*^{23}\frac{\Psi_T}{\Psi_{T^+}}
\]
tiles. This also covers the case of dimension zero
before the extension. Again any one successful image
can be used, since all the others are close on the
scale of $T^+P$. Repeat the test of the kernel on
these children without a new modular batch.

No discarded independence is later reinstated at no
cost. Each added coordinate reduces the dimension of
the kernel by one. Restriction cannot increase that
dimension, and a new independent modular row increases
it by at most one. Hence there are at most as many
activations on a path as retained modular rows.

\section{Recovering a solution in the presence of projected room}
\label{sec:terminal}
Work just after a modular batch. Use the notation of
Section~\ref{sec:cut}, in particular $R_*=mX^{10^5}$ and
$\mathcal R=X^{115}$. Translate by a known integral weight of $U$
and translate $b_0$ accordingly. The known weights now
belong to $\Lambda$. Let $\pi$ be the original linking
coordinates of these weight differences. By the choice of
$T$ there is a known map $\pi_0$ with $\pi=\pi_0T$.
All the following sets are in the current $d$-dimensional
weight span or its indicated subspaces. Put
\begin{align*}
 \mathcal O&=(\operatorname{conv}a(U)+4R_*P)
               \cap\{u:Tu\in b_0+4R_*TP\},\\
 K&=\mathcal O-\mathcal O,\qquad
 Z=K\cap\ker T,\qquad \Lambda_T=\Lambda\cap\ker T .
\end{align*}

\begin{lemma}[Recovery]\label{lem:terminal}
Assume the bounds of Lemma~\ref{lem:batch}, $\Psi\le X^r$
and the exchange bounds of Section~\ref{sec:cut}. Suppose
the covering condition
\begin{equation}\label{eq:terminalcover}
                  \ker T=\Lambda_T+R_*^{-20}Z
\end{equation}
holds. There is a deterministic calculation on the known
data, taking $R_*^{O(r+s)}|I|^{O(1)}$ time with the
description bounds of the algorithm. It returns an original
feasible tuple whenever a successful hidden tuple $x$
satisfies \eqref{eq:center} and \eqref{eq:room}. Every
answer is checked directly in the original problem.
\end{lemma}

The proof has two parts. We first produce a short list of
lattice points one of which is attainable as a mean after
pinning a reserve in the hidden product. Then we show how
to find a solution from this list without knowing any
of the pins or even the hidden product.

\subsection{Alignment of weights and pinning}
In the proof choose an image of $x$ and denote its known
weight by $z$. For $v\in V$ define
\[
                 \widehat a(v)=z+a(v)-a(x).
\]
Only differences on the hidden product enter this expression.
All $\widehat a(v)$ belong to $\Lambda$, and
$\pi\widehat a(v)=\pi z$ implies that $v$ meets the
original linking equations. Neither $z$ nor the alignment
is needed in the calculation. By \eqref{eq:center},
$z+3R_*P\subseteq\mathcal O$, so $\mathcal O$ has full
dimension on a successful branch. On other branches a
failure of this dimension test permits skipping the calculation.
If $d=0$, exchange the marked settings of $x$ with the
known reference. This gives a hidden tuple within
$mX^{3200}$ bits of the reference. Every hidden tuple has the same linking weight as $x$,
so the final search below suffices. Henceforth $d>0$.

At one point of $V$ take two disjoint reserves from
Lemma~\ref{lem:batch}, using the positions of the first
as prohibitions for the second. Their total number of
positions is at most $2X^{103}$, counting a record as one.
Set each reserve to the subset giving its central translate
in \eqref{eq:reserve}. Let $V_{12}$ be the product obtained
by pinning all these positions at the resulting values.
Let $V_1$ pin just the first reserve. Both products are
nonempty. A change of subset on a pinned reserve can be
performed after releasing its pins at any tuple having
the prescribed values. Indeed all affected bits and any
record that changes have the same starting values there,
and each subset has the same local load.

Every tuple of $V$ can be sent to $V_{12}$ with weight
change in $X^{110}P$. Exchange with the chosen tuple at
the two central subsets. In each touched brick prescribe
all the pinned positions and the record. The distance is
at most $2X^{103}(1+J)G$, by the exchange of
Section~\ref{sec:framework}. The weight estimate follows
from the definition of $P$. By support functions and
\eqref{eq:room},
\[
 T\operatorname{conv}\widehat a(V_{12})
                      \supseteq Tz+(\mathcal R-X^{110})TP .
\]
Choose $p\in\operatorname{conv}\widehat a(V_{12})$
with $Tp=Tz$. On releasing the second reserve we have
\begin{equation}\label{eq:meanp}
        p+P\subseteq C:=\operatorname{conv}\widehat a(V_1).
\end{equation}
In fact the convex hull of $10dP\cap\Lambda$ contains
$P$. Take independent spanning lattice vectors in $P$,
express a point of $P$ in that basis and independently
round each coordinate to a neighboring integer so as
to preserve its mean. Every rounded point lies in
$(1+d)P\cap\Lambda$. The reserve supplies all these
displacements at each tuple of the pinned distribution.

We will use the following exchange more than once.
For $v\in V_1$ and $u\in U$, exchange all marked records
and all pins of the first reserve, again prescribing the
record in every touched brick. This gives
$\bar u\in U$ near $v$ and $\bar v\in V_1$ near $u$.
The sum of bit vectors is preserved, and
\begin{equation}\label{eq:termexchange}
  \widehat a(v)+a(u)=a(\bar u)+\widehat a(\bar v),\qquad
                      \widehat a(v)-a(\bar u)\in R_*P .
\end{equation}
Indeed, fixed hidden records cancel and all other record
terms are exchanged or retained in pairs. The Hamming
distance moved on each side is at most
$mX^{3200}+2X^{103}(1+J)G\le R_*$. To bound the aligned
difference, use the same comparison with the image of
$x$ as in \eqref{eq:Lip}. In each marked brick one uses
the known pair of records and the free corrections in the
two exchanges, whose local components cancel. The extra
pinned bricks contribute only the additional prescribed
record and bit distances and their short completions.
Thus the total defining length is bounded by
$mX^{3300}+4X^{103}(1+J)G\le R_*$. The opposite weight
difference in \eqref{eq:termexchange} satisfies the same
bound. Consequently
\[
          C\subseteq\operatorname{conv}a(U)+R_*P,
          \qquad
          \operatorname{conv}a(U)\subseteq C+R_*P .
\]
In particular $p\in\mathcal O$ and $\mathcal O\subseteq C+5R_*P$.

\subsection{Listing attainable means}
Choose a center $c\in\mathcal O$ with
$c+\rho K\subseteq\mathcal O$, where $\rho=1/(4d+4)$.
For example take the barycenter of a spanning simplex
whose barycentric coordinates on $\mathcal O$ have
modulus at most two. The coordinate differences of two
points are then bounded by four. Such a simplex is found
by linear optimization, replacing a vertex whenever a
coordinate bound fails. Each replacement more than
doubles its volume.

Let $\eta=R_*^{-6}$ and $n=(1-\eta)p+\eta c$.
From \eqref{eq:meanp} and $\mathcal O\subseteq C+5R_*P$
we obtain
\begin{equation}\label{eq:roomtube}
     n+\eta\rho K+\tfrac12P\subseteq C .
\end{equation}
Indeed, for each point of $c+\rho K$ take its counterpart
in $C$ and absorb the error after scaling by $\eta$ into
the allowance $(1-\eta)P$. We use
$5\eta R_*+1/2\le 1-\eta$.

Compute a net $\mathcal N\subseteq\mathcal O$ such that
$\mathcal O\subseteq\mathcal N+R_*^{-12}K$. Take a
spanning tuple in $K$ with coordinates of modulus at
most two on $K$, again by doubling. Subdivide the
coordinate cube of radius two about one chosen member
of $\mathcal O$ into boxes of side at most
$R_*^{-12}/d$. From each box meeting $\mathcal O$ take
one point by linear programming. This gives
$R_*^{O(d)}$ points and the claimed error, by the
triangle inequality. All these optimization and
intersection calculations use the local optimization
routine for $U$, the extended formulation of $P$ and
rational linear programming. The constraints on $Tu$
and membership in a difference or sum of two bodies
use separate copies of the corresponding variables.

Take $q\in\mathcal N$ within $R_*^{-12}K$ of $n$.
Because $Tp=Tz$, $Tc\in b_0+4R_*TP$ and
$Tz\in b_0+R_*TP$, some $v\in 5\eta R_*P$ satisfies
$T(n+v)=Tz$. By \eqref{eq:terminalcover} applied to
$n+v-z$, there is a lattice point $\lambda$ with
\[
  \lambda\in z+\Lambda_T,\qquad
  \lambda\in n+v+R_*^{-20}Z .
\]
In particular $\pi\lambda=\pi z$ and
\begin{equation}\label{eq:tube}
   \lambda\in q+D_0,\qquad
              D_0=R_*^{-11}K+R_*^{-4}P .
\end{equation}
For the projection correction, $Tn-Tz=\eta(Tc-Tz)\in5\eta R_*TP$, so the stated $v$ exists by symmetry. Then $\lambda-q$ is a sum of the net error, the projection correction and the kernel error. These are contained in $R_*^{-12}K$, $5R_*^{-5}P$ and $R_*^{-20}K$, respectively. Their sum lies in $D_0$.
A kernel error in $Z$ may be large in the norm of $P$.
It is for this reason that the net uses $K$ and that
the following lattice search uses both bodies.

For every net point try every integer vector $b'$ in
\[
             \pi_0 b_0+[-R_*J\Delta,R_*J\Delta]^r .
\]
There are $R_*^{O(r)}$ trials, including $\pi z$ by
\eqref{eq:center}. Each original row has modulus at most
$J\Delta$ on $P$ because a record difference is charged
its actual length. Compute the affine lattice of points
of $\Lambda$ with $\pi$-image $b'$ by integer normal
forms. Skip empty lattices. It suffices to find a point
$y$ of this lattice in $q+R_*D_0$ whenever it meets
$q+D_0$. Neither $Tz$ nor a list of all projections in
$T\Lambda$ is required.

Here is the rounding argument. Work in a spanning tuple
of $D_0$ with coordinates of modulus at most two on
$D_0$. In these coordinates the body contains the
unit one-norm ball and is in the cube of radius two.
Use an LLL basis with parameter $3/4$ for the lattice
of differences~\cite{LLL}. Apply nearest-plane rounding
to $q$ relative to an affine origin, taking coefficients
in reverse order of Gram--Schmidt. To verify the bound,
suppose a point within $D_0$ exists, at Euclidean distance
at most $2\sqrt d$. If the computed point differs, let
$j$ be the last coefficient on which they differ.
With Gram--Schmidt lengths $g_i$ the comparison point
has error at least $g_j/2$ in direction $j$. For $i\le j$
the rounded point has error at most $g_i/2$, and
$g_i^2\le 2^{j-i}g_j^2$ by reduction. The later
components and the error perpendicular to the lattice
span are unchanged. Thus the one-norm error is at most
$2^{d+2}d<R_*$. A zero-dimensional affine lattice just
uses its sole point. The procedure works in rational
coordinates after clearing denominators.

Keep these computed lattice points. At the correct
net point and projection \eqref{eq:tube} ensures that
one of them satisfies
\[
    \pi y=\pi z,\qquad
    y\in n+(R_*^{-12}+R_*^{-10})K+R_*^{-3}P
                                               \subseteq C
\]
by \eqref{eq:roomtube}. This is a list of
$R_*^{O(r)}$ points even when the attainable means
extend very far in a kernel direction.

\subsection{From a hidden mean to a known reference}
At this node number all $N_{\rm cur}$ current bit positions, including auxiliary units and the actual bit positions underlying the records. Use the same numbering on the two sides. A surplus position fixed throughout each product contributes only a constant on that side and may be omitted. Distinct choices are distinguished by their actual bit strings. If two labels encode the same string, identify them. Assign bit number $j$ the auxiliary cost $B^j$, where
$B=4X^r+1$, and write $c_*(v)$ for their total cost.
Recorded assignments use their actual bit costs. The
auxiliary costs only choose solutions of linear programs
in this argument.

For either $U$ or $V_1$, and any linear price on the full
weight span, two minimizers of auxiliary cost minus price
times weight differ in at most $dJ$ bits, with weight
difference in $dP$. Indeed split their difference into
independent changes of length at most $J$ as in
Section~\ref{sec:framework}. All changes preserve the
pins where relevant. Each has zero cost after subtracting
the price, by optimality and additivity. If there are more
than $d$, their weights have a nontrivial integral relation
with coefficients of modulus at most $\Psi$. To see this,
take a maximal independent subset of the weights, complete
it to dimension $d$ with spanning lattice vectors in $P$
and expand one other weight. In lattice coordinates every
determinant used in Cramer's rule has modulus at most
$\Psi$ by the crosspolytope bound. Clear the basis
determinant. The relation would also cancel the auxiliary
costs. As the changes have disjoint nonempty supports,
including actual bits on a changed record, this gives a
nonzero signed sum of distinct powers of $B$ with
coefficients of modulus at most $X^r$. Its highest power
cannot cancel. This proves the assertion.

\paragraph{Why all current bits are needed.}
Consider an auxiliary equation $u_1+u_2=1$ after the original coordinates have been fixed, with both units of weight zero. The choices $(1,0)$ and $(0,1)$ tie if only original positions receive costs. Their difference is a nonempty change and has zero weight. In the relation argument above its coefficient would multiply no power of $B$. Charging both positions avoids this problem. More generally, if $q$ is the greatest exponent with nonzero coefficient, the lower powers contribute in absolute value at most
\[
 X^r\frac{B^q-1}{B-1}<B^q/4 .
\]
This estimate also covers a change of weight zero. The example explains the convention and is not a counterexample to recovery.

Consider the successful listed $y$. In the proof only,
minimize the expected auxiliary cost over distributions
on $V_1$ with mean aligned weight $y$. By finite linear
programming duality, every support tuple minimizes
$c_*-\omega\widehat a$ for a common price $\omega$.
Take one such tuple $v$. The diameter bound just proved
gives
\[
                   y-\widehat a(v)\in dP\cap\Lambda .
\]
Release the first reserve to correct this difference,
using its pinned central subset. Its actual distance
cost is at most $X^{103}$ bits. The resulting tuple is
feasible for the original problem by $\pi y=\pi z$.

To find it without $V_1$, take in the proof a minimizer
$u$ of $c_*-\omega a$ on $U$ and apply the exchange
\eqref{eq:termexchange} to $v,u$. Since both the auxiliary
cost and the aligned total weight are conserved, both
optimality inequalities are equalities. Thus $\bar u$
is also a minimizer on $U$, is within $R_*$ bits of $v$,
and has known-product weight
\[
                      a(\bar u)\in\Lambda\cap(y+2R_*P).
\]
For every listed $y$ enumerate the lattice points of
this last region. Use the tuple of
Section~\ref{sec:phase} and the at most $\Psi$ cosets
in its coordinates. It suffices to enumerate a cube of
radius $40R_*J^2$ in each translate of $\mathbb Z^d$,
since the coordinates of $P$ have modulus at most $20J^2$.
This takes $R_*^{O(r)}$ trials.

At every enumerated weight solve the fractional problem
of minimum expected auxiliary cost with that mean on $U$.
Skip infeasible means and take one integral tuple of an
optimal decomposition otherwise. This uses rational
linear programming with the local pricing oracle. One
can optimize over brick distributions, coupling only
their mean sums. The product of optimal brick distributions
then gives an optimal tuple distribution, so one may
choose any support point in each brick. The auxiliary
costs have $O(N_{\rm cur} r\log X)$ bits. The initial reduction uses $N_0$ bits. There are $X^{O(1)}$ further positions per brick by the count bounds and the path length estimate of Section~\ref{sec:sitecount}. In particular $N_{\rm cur}\le N_0+nX^{O(1)}$. This extra cost fits the stated bound and is local to the node. We do not pass these tie-breaking costs down the tree. At $a(\bar u)$ the
point mass on $\bar u$ is optimal and every support
tuple of every optimum minimizes $c_*-\omega a$ by
the same price comparison. The recovered tuple therefore
lies within $dJ$ bits of $\bar u$. The calculation does
not need the price $\omega$.

\paragraph{Finishing in the original coordinates.}
At least one recovered reference is within
$dJ+R_*+X^{103}\le 3R_*$ bits of an original solution.
For each reference use a table on the original bits
tracking the distance up to $3R_*$, the changes in the
$r$ linking rows and the changes in the at most $s$
current local rows. Require zero local change at each
brick boundary and the prescribed linking discrepancy
at the end. Each coordinate has modulus at most
$3R_*\Delta$. Retained predecessors give a solution,
verified after undoing the binary reduction. The table
uses $R_*^{O(r+s)}$ keys up to polynomial factors.
The net calculations, integer normal forms, lattice
reduction, fractional optimizations and the number of
references respect the stated bound. This proves
Lemma~\ref{lem:terminal}.

\section{Size of the intermediate calculations}\label{sec:time}
The following estimates will apply throughout the price search.
Here are more details on the size of the calculation. Store
weight differences in a brick relative to one reference,
with a common translation for the total. If $A$ bounds
free entries and record differences per unit Hamming
distance, a merger preserves the bound by additivity of
distance on disjoint positions. A retained row can increase
it to $30k\max(A,J\Delta)$ by Section~\ref{sec:phase}.
In fact a pair of distance $h\ge1$ has new entry difference
at most $6rAh+s\Delta h+1$ by the rounding rule applied
to both entries. Thus $A\le X$ throughout. This argument avoids multiplying
by the diameter at every merger. The table for the real
merger is run only in untracked bricks, using interval
length $O(JX)$ per coordinate. The stored records, their
witnesses, the grids, all load searches and the price list
therefore have size at most
$X^{O(k)}|I|^{O(1)}$. Operations requiring an
optimization over a known brick try each entry and use the
linear oracle on the free load. For the auxiliary convex
hulls we use the rational separation and optimization
equivalence, including production of a vertex and an
optimal decomposition~\cite{GLS}. The number of successive
oracle reductions within any one operation is bounded
by an absolute constant.

We spell out why repeated changes of coordinates do not
raise the input length to a parameter-dependent power.

Keep all historical tests in the
coordinates in which they were derived. Numerical updates
of the load bounds use rational index ratios and rounded
baselines as above.
For $T$ and the center the following bit count suffices.
The vertices of $\operatorname{conv}a(U)$ have
$O(\log(N_0+2)+\log X)$ bits per coordinate after a
known translation. The vertices of $P$ have
$k^{O(1)}\log X$ bits, by expressing the local section
as a simplex of signed columns with at most $s$ additional
equalities and projecting its basic points. Facets in their
affine spans satisfy the same bounds up to a polynomial
in $k$ by determinants. These bounds require no enumeration.
In a fixed number of sums, affine intersections, projections
and polar operations on these bodies, the coordinates of
vertices and relative facets thus have bit lengths at most
\[
           k^{O(1)}\big(B+\log(N_0+2)+\log X\big)
\]
if the incoming rational map and center use $B$ bits.
For a projection use that a vertex is the image of a
vertex, working in relative coordinates in lower dimension.
This estimate also covers the extended bodies used for
a spanning tuple, since each chosen point can be taken
to be a vertex of the fixed body even as the optimization
directions change.

For kernel lattices, clearing denominators, taking integer
normal forms and using a lattice basis in a spanning tuple
respect this linear bit bound up to polynomial factors
in $k$. Indeed the normal form entries can be bounded by
maximal minors, using a basis of the ambient weight lattice
first. An LLL-reduced basis has lengths at most $2^{O(k)}$
times the maximum input basis length by the successive
minima bounds, with the same common denominator after
scaling. Extending the functional takes a vertex of the
bounded set of extensions. A center can be taken at a tile
center in a spanning tuple, with integral indices of bit
length bounded by the coordinate ranges using the inverse
tuple matrix. For a lower-dimensional affine intersection
use a vertex as origin. This gives the displayed linear
bit recurrence, with a different absolute exponent on $k$.

This recurrence is applied $O(r)$ times, since
modular batches extend the existing map only by zeros.
Consequently the bit bound is
$k^{O(r)}(\log(N_0+2)+\log X)$.
All polynomial work in these sizes fits $X^{O(k)}|I|^{O(1)}$.

\section{Grouping price trials at a common integer total}
\label{sec:sitegroup}

Carry the same projection $T$ and centers as in
Section~\ref{sec:tracking} with the constant $R_*$ above.
Write $P_h=TP$ and $e=\dim P_h$. We may take the
initial center to be the prescribed linking total,
testing affine consistency. At the end of each batch
use the terminal test and the additional projected
coordinates of Sections~\ref{sec:terminal} and
\ref{sec:tracking}. The terminal calculation is made
before price trials are grouped. Use all current bits in
its perturbation, including the added units. The hidden
extra units are fixed on each side so they supply no
additional varying cost. The final distance table erases
these units and works on the original bits. The proof of
recovery uses only exchanges, the volume and length bounds,
the reserve, and the center and room conditions. These
are just as in that proof by \eqref{eq:sitelength} and
\eqref{eq:sitecorr}. In dimension zero it suffices to do
the terminal computation.

\paragraph{Windows.}
Work in the projected affine space. At each node after
choosing the center introduce a box about it containing
$2R_*P_h$ and contained in $H^3R_*P_h$, using a
spanning tuple of $P_h$ with absolute coordinates at most
two. Each facet can be given slack at least
$R_*$ times the support of its normal on $P_h$ at every
point within $R_*P_h$ of the center. For example take
coordinate radius $8R_*$. Keep all old boxes as well,
using the old projections. We also retain nonnegative
affine price tests $F_j\le B_{a(j)}/2$ introduced below.
All earlier projected totals are affine functions of
the new projected total, including when a coordinate is
added. Denote the intersection of these inequalities
and boxes with the projected known hull by $\mathcal W$.
A site is a point in $\mathcal W$ belonging to the
projected affine lattice.

On a successful path we will maintain the following
margin property. Every image of $x$ belongs to the window
and is in the box of half the stated coordinate radius
for each earlier center. It satisfies
$F_j\le B_{a(j)}/4$ for every old price. To verify the
claim for boxes it suffices to compare with an image at
the birth of the box. On projecting all later assignments
back to that node, the only changes are the two exchanges
of marked settings, and possibly changes to representatives.
A replacement in a still unmarked brick has identical
projected weight. On a brick marked later, all earlier
replacements cost at most $2J$ bits per real step at
that brick. The erased new units cost nothing. Thus by
\eqref{eq:sitelength}, the total length used in the old
body is at most $mX^{3400}$, including the known record
pairs as in Section~\ref{sec:tracking}. This is much
smaller than $R_*$. The price margins are proved in
Section~\ref{sec:sitepersist}.

\paragraph{Trial prices.}
Take nonzero projected dimension. We use minimization,
writing
\[
         Q_p(y)=p y-\min_{z\in T a(U)}p z
\]
on projected totals. Choose affine origins as in the
projection argument above. On hidden differences use the same row
$pT$ on full weights. On failure of projected room there
is a price with $h_{P_h}(p)=1/\mathcal R$ whose loss at $x$ in
the hidden product is at most one. A finite list contains
a price with this last bound relaxed to four and
\[
                     1/(2\mathcal R)\le h_{P_h}(p)\le 2/\mathcal R.
\]
Indeed use the Lipschitz comparison \eqref{eq:Lip}, changing
the sign for minimization. In the dual coordinates of a
spanning tuple of $P_h$ tile the cube of radius $2/\mathcal R$
by boxes of side at most $1/(10eR_*)$. In each box minimize
the known loss expression $p b_0-\min_{z\in T a(U)}p z$
by linear programming. The box containing the required
price gives the assertion by \eqref{eq:Lip}. Discard
members failing the norm bounds. This takes $X^{O(r)}$
oracle calculations. A member as guaranteed above is
called a required trial in the proof.

For each price $p$ use all resolutions of \eqref{eq:siteres}.
At resolution $a$ the actual price is $\lambda_a p$,
and its known loss is $Q=\lambda_a Q_p$. At a required
trial the true loss at $x$ is at most $\rho_*$ at all
resolutions. With $N_0'$ denoting the number of sites
in the current window, count
\[
 n_a=|\{y\text{ a site}: Q(y)\le b_a\}|,\qquad
 n_a^+=|\{y\text{ a site}: Q(y)\le B_a\}|.
\]
Set $Y=X^{10^{10}}$. Use the first resolution satisfying
\begin{equation}\label{eq:sitesuccess}
                    (n_a^+)^2\le Y N_0' n_a .
\end{equation}
Discard the price if no resolution works or if $n_a=0$
there. For a required trial a resolution works by the
counting proof below.

\paragraph{Inner boxes of the caps.}
Fix a retained resolution, write $b=b_a$, $B=B_a$,
and put $K_Q=\{y\in\mathcal W:Q(y)\le b\}$.
Require a point $w_*$ of the known projected hull
satisfying $Q(w_*)\le b/2$, the old price constraints
with half their bounds, and the old and current center
constraints in their half boxes. This is a linear
program. For a required trial exchange $x$ with a known
minimizer of the trial price. The known image $\widehat z$
satisfies
\begin{equation}\label{eq:sitematch}
                         Q(Ta(\widehat z))\le\rho_* .
\end{equation}
Indeed the loss of this image against the known minimizer
equals the comparison of $x$ with the complementary
hidden tuple. It has the required margins. In addition
$K_Q$ contains a translate of $X P_h/2$ at a required
trial. Use the reserve \eqref{eq:sitecorr} in the known
product starting at $\widehat z$. Its movements have
length at most $X^{103}$ and cost at most $2\rho_* X^{103}$
at the current price. They stay within the old price
bounds by the margin proof in Section~\ref{sec:sitepersist}.
The convex hull of $XP\cap\Lambda$ contains $XP/2$,
by rounding in independent lattice vectors in $P$
with error at most $6rP$, as in Section~\ref{sec:terminal}.

Choose a spanning tuple of $K_Q-K_Q$ with coordinates
of modulus at most two on that body. Write $D_Q$ for
its column matrix and $c_Q$ for the average of all
$2e$ endpoints used. Skip a lower dimensional cap.
The box $c_Q+D_Q[-1/(2e),1/(2e)]^e$ lies in $K_Q$,
by assigning weights $(1\pm t_i)/(2e)$ to each pair
of endpoints for $|t_i|\le1$. Use its inner half.
Any site $v$ there has
\begin{equation}\label{eq:siteinner}
           v+(K_Q-K_Q)/(8e)\subseteq K_Q .
\end{equation}
Require that the inner half contains at least
$(100e)^{-3e} n_a$ sites.

Here is why this passes for the required trial. The inner
box has at least $(16e)^{-e}$ of the volume of the cap and
contains a translate of $XP_h/(16e)$ by the preceding
inclusion of a translate and the coordinate bound.
The projected lattice has independent spanning vectors
in $P_h$, hence a fundamental region inside $eP_h$.
For example, round in these vectors, using a fixed
translation-invariant rule to choose among nearby
lattice points, with ties decided by the displacement.
For a convex set containing a translate of $tP_h$,
$t>e$, counting these regions compares the lattice count
times the covolume with its volume up to the factors
$(1\pm e/t)^e$. This follows by the inner contraction
and outer dilation about that translate. Applying this
to the cap and box gives the required count.

Group trials at the same resolution and in the same
dyadic range of $n_a$ by a common site $v$ in their
inner boxes. Section~\ref{sec:sitecount}
gives the number of groups and the greedy algorithm for
choosing them. For two trials in a group, with losses
$Q_i,Q_j$, one has
\begin{equation}\label{eq:sitecross}
                  0\le Q_i\le (8e+1)b\quad\text{on }K_{Q_j}.
\end{equation}
For $y$ in this cap use nonnegativity at
$v-(y-v)/(8e)$ in \eqref{eq:siteinner} and $Q_i(v)\le b$.

\subsection{One family of nonnegative affine tests for a group}
\label{sec:sitefamily}
Write $j$ for the current real step, $b_j=b_a$,
$B_j=B_a$ for its thresholds, and use the same subscripts
on earlier steps in this subsection. All functions are
affine on projected totals. The statements about losses
on a product use their increments, so no value on an
unknown record is needed.

Within a group fix one trial and take a spanning tuple
of differences of the losses from that trial in the vector
space of affine functions. Require coordinates of modulus
at most two by determinant doubling, and denote the tuple
by $G_{jt}$, $1\le t\le e+1$, omitting unused entries.
Split the coordinates of the trials into bins of side
$H^{-100}$. There are $H^{O(r)}$ bins. Choose one
representative in each nonempty bin and denote its
loss by $Q_j$. A required trial in the bin has loss
\begin{equation}\label{eq:sitebin}
        P_j=Q_j+\sum_t \theta_{jt} G_{jt},\qquad
                   |\theta_{jt}|\le H^{-100}.
\end{equation}
The algorithm never needs the coefficients of the
required trial.

\paragraph{Paying for center inequalities.}
For each sign of $G_{jt}$ use linear programming
duality for maximization on $K_{Q_j}$. On the whole
current projected known hull this gives
\begin{equation}\label{eq:sitedual}
 \pm G_{jt}(y)\le
   H^4\left(Q_j(y)+\sum_{i<j}\frac{b_j}{B_i}F_i(y)+b_j\right)
                              +g_{jt}^{\pm}(y-w_*) ,
\end{equation}
where $w_*$ is a point passing the margin test at $Q_j$
and $h_{P_h}(g_{jt}^\pm)\le H^4 b_j/R_*$.
Indeed the objective is bounded on the cap in modulus
by $(8e+1)b_j$ by \eqref{eq:sitecross}. Comparing the
optimal Lagrange bound with evaluation at $w_*$ gives
a bound $2(8e+1)b_j$ on the sum of all nonnegative
multipliers times their slacks there. The slacks for
the loss and old price tests are at least $b_j/2$ and
$B_i/4$. For a center inequality the slack is at least
$R_*$ times the support of its normal in the corresponding
earlier body. Pulling back to the current projected body
does not increase this support. Keep the sum of the
center terms in increments at $w_*$, bounding their
constant part by the same slack estimate. This proves
\eqref{eq:sitedual}. A rational dual solution can be
obtained with the linear optimization oracle on the
known hull, by minimizing the upper bound with an
epigraph for the remaining support function.

Put
\[
 \begin{split}
 C_{jt}(y)&=(g_{jt}^++g_{jt}^-)(y-w_*)/2,\\
 G'_{jt}(y)&=G_{jt}(y)-(g_{jt}^+-g_{jt}^-)(y-w_*)/2,\\
 \gamma_{ji}&=b_j/B_i,\qquad
 Q_j^0=Q_j+\sum_{i<j}\gamma_{ji}F_i+b_j,\qquad
 F_j=Q_j^0+H^{-10}\sum_t C_{jt}.
 \end{split}
\]
This is the stored test. On the whole projected known hull
we have
\begin{equation}\label{eq:sitepos}
       F_j\ge \tfrac12 Q_j^0 + H^{-10}\sum_t |G'_{jt}|.
\end{equation}
In fact \eqref{eq:sitedual} gives
$|G'_{jt}|\le H^4 Q_j^0+C_{jt}$. Sum and use $e+1<H$.
Every old assertion \eqref{eq:sitepos} holds on this
hull by inclusion. On the current window the sum of
the center terms after multiplication by $H^{-10}$
has modulus at most $b_j$ by its diameter in $P_h$.
Thus $F_j\le H^2 b_j$ on $K_{Q_j}$.
At the image $\widehat z$ of \eqref{eq:sitematch}
the same bound, with $H^3$, holds for a representative
of the required trial's bin. Indeed
$Ta(\widehat z)$ belongs to the required trial's cap
and \eqref{eq:sitecross} applies.

\paragraph{The price used only in the proof.}
Starting at the first step, follow the bin containing
a required trial. Define
\[
             P_j^*=P_j+\sum_{i<j}\gamma_{ji}P_i^* .
\]
Each $P_i^*$ uses its own earlier projected coordinates.
On the current hidden product the loss of $x$ for $P_j^*$
is at most $2\rho_*$. Every earlier loss can only
decrease on projection to a restriction, since $x$
keeps its total and the projected product is a subset.
Moreover $\sum_{i<j}\gamma_{ji}\le H^{-1000}$ by
\eqref{eq:siteres}. This proves the assertion by induction.

Expanding the lower triangular recursion for
$P_j^*-F_j$ on increments gives
\begin{equation}\label{eq:siteexp}
       P_j^*-F_j=\sum_{i\le j,t}
                W_{ji}\theta_{it}G'_{it}+h_j,
  \qquad W_{jj}=1,\quad 0<W_{ji}\le2\gamma_{ji}
                      \quad(i<j).
\end{equation}
In fact $W_{ji}=\gamma_{ji}\prod_{i<l<j}(1+b_l/B_l)$
for $i<j$, by enumerating the chains. The remaining
row $h_j$ is a sum with these same coefficients of
the center errors in \eqref{eq:sitebin} and in $F_i$.
Every earlier body contains the projection of the
current one. Hence
\begin{equation}\label{eq:siteerr}
                       h_{P_h}(h_j)\le H^{10}m/R_* .
\end{equation}

Set $\gamma_{jj}=1$. The known family consists of $F_j$
and the rows
\begin{equation}\label{eq:siterows}
                  F_j\ \pm\ H^{-12}\gamma_{ji}G'_{it}
                    \quad(i\le j,\ \text{all }t).
\end{equation}
It has $q_j\le 1+10r(6r+1)$ members. Each function
lies between zero and $2F_j$ on the known hull by
\eqref{eq:sitepos}, first at birth and then in the
present sum. Their average is $F_j$. Equation
\eqref{eq:siteexp} means that $P_j^*-h_j$ is, on
increments, a mixture of these costs with all coefficients
at least $1/(2q_j)$. Start with equal coefficients and
change each opposite pair by opposite amounts of modulus
at most $H^{12}H^{-100}$. This works for every possible
history of the unknown coefficients.

In applying the weighted lemma in a brick we use linear
extensions of the price rows to evaluate free columns,
with the extensions chosen linearly in the row. The
restriction of $h_j$ to the free bits can be reduced
modulo a local row to have maximum entry at most
$H^{10}m/(JR_*)$. Indeed the bound on $P_h$, by
the definition of the body, bounds that linear form
on the free kernel at unit one-norm by this number.
Extend on the one-norm ball or use linear programming
duality. The difference vanishes on the kernel.
On any two ordinary choices of bit distance $D_0$
the error on the full increment is also at most
$D_0 H^{10}m/(JR_*)$, by the same body definition.
Neither application requires computing $h_j$.

\paragraph{The reference and the spending rule.}
Choose a known tuple $w$ minimizing $F_j$.
Write $l_i^0$ for the sum of the losses of its brick $i$
in the $q_j$-member family, counting the central cost once. These losses are computed on the whole known
brick. Their sum is at most $2q_jH^2 b_j$. In fact each
whole-product minimum is nonnegative, the family is
at most twice the central cost, and the central minimum
is at most $H^2 b_j$. Raise $l_i$ to at least $l_i^0$,
tracking any brick newly exceeding $\xi$. One can round
an increased allowance up to a multiple of $\xi$.
The sum of all increases and new tracked allowances
at a step is at most $10q_jH^2 b_j$. Since every $v_a$
is at least $H^{10^5}$ these costs and the costs of
the modular steps satisfy \eqref{eq:sitel} over the
entire path.

In the proof declare high any brick where the loss of
$x$ at $P_j^*$ on its current hidden brick exceeds $\xi$.
The sum bound $2\rho_*$ gives at most $2\rho_*/\xi$
new declarations per step, as required. All these bricks
are marked when making the restriction, including any
not tracked by the calculation. Earlier high and marked
bricks retain their status.

\section{Restricting bits and adding unit equations}
\label{sec:sitecut}
Work in one brick at the chosen reference. Suppress the
brick index on bit vectors. Keep $l_i,A_i,A_i^+$ for
its allowances, after their possible increases.
For the local costs of the preceding family, take the
initial multipliers and exceptions at $w_O$,
with its old record fixed. Use $F_j$ as the first price.
Write $r_t$ for its free residual at position $t$.
Apply Lemma~\ref{lem:siteweighted} with
\[
            A=s_0 A_i,\qquad L_0=4l_i,\qquad \tau=1/Z .
\]
Let $F$ be the surviving set, $a_0=\dim V_O-\dim V_F$
and $\alpha=I_O/I_F$. Set
\[
                   M_i=H^{100(a_0+1)}\alpha^3 A_i .
\]
This test is valid for $x$ in every low or switched brick.
Its load bound follows from \eqref{eq:sitelow}, and its
true loss is at most $\xi$ in a low brick and $2\rho_*$
in a switched brick. Fixing other coordinates can only
reduce the loss.

When the brick has not switched, apply the lemma also
on $R=R_i$, with
\[
              A=s_0 A_i^+,\qquad L_0=4(l_i+\rho_*),
                      \qquad\tau=1/Z .
\]
Use the \emph{same} initial multipliers and the restrictions
of the same exceptions. Their wrong-endpoint bounds hold
by restriction. This calculation applies at $x$ even
in a high brick. Use $R'$ for its surviving set,
$a^+=\dim V_R-\dim V_{R'}$, $\alpha^+=I_R/I_{R'}$,
and
\[
                  M_i^+=H^{100(a^++1)}(\alpha^+)^3 A_i^+ .
\]
We have $R'\subseteq F$. In fact the second initial
threshold is at most $4/X^{3000}$, whereas the first
final threshold in an unswitched brick is at least
$X^{-1400}$ by \eqref{eq:sitetheta}. The second test
allowance is larger, and the evaluation box can include
the restriction of the entire first test. Every first
test therefore remains available on $R$.
Even for the second calculation and after a switch,
the final thresholds exceed $X^{-16000}$, using
$(2s_0+2)^{s_0+2}I_O\le D^2$ and the stated bounds on
$A_i,A_i^+$. Thus \eqref{eq:siteerr} more than suffices
for the perturbation hypothesis. Every public threshold
is at most $\xi$, since $A_i\ge D^{12}l_i/\xi$.
In particular $|r_t|\le\xi$ on $F$.

\subsection{Which records are kept?}
Temporarily put the positions of $O\setminus F$ into
the record. At a tracked brick use the record of $w$.
In every marked brick the hidden record uses $x$.
At an untracked brick test for the following two conditions
on an ordinary record. Require distance at most $2M_i$
from the enlarged record of $w$, and
\begin{equation}\label{eq:siterec}
 |\mathcal R_i(y)|\le H^{20}\xi,\qquad
 \mathcal R_i(y)=F_j[y-w]-
                          \sum_{t\in F}r_t(y_t-w_t).
\end{equation}
Brackets denote the increment in this brick in old
coordinates. The expression depends only on the record:
between completions of one record the omitted linear
term is a local row on a kernel vector. The record of
$w$ always passes. Keep only completable records, also
after the new equations below have been introduced.

Here is why $x$ passes if it is still unmarked.
The distance bound follows from \eqref{eq:sitedia}
and the old record bound. In the old ordinary product
exchange from $w$ toward $x$ the old record and the
changed bits outside $F$, obtaining a completion $y$
of that new record. The distance is at most $2GM_i<J$
by the untracked bounds and the index estimate.
The complementary point is a choice in the old hidden
brick since it coincides there with the ordinary brick
as a choice set. Hence
$P_j^*[y-w]\le \xi$. The error $h_j$ costs at most
$J H^{10}m/(JR_*)<\xi$. The nominal mixture at $w$
has loss at most $l_i=\xi$, so the same mixture of
the individual nominal losses at $y$ is at most $3\xi$.
The central row has coefficient at least $1/(2q_j)$.
Consequently $0\le F_j[y-w]\le6q_j\xi$.
On $F$, changes of $y$ are a subset of the changes of
$x$ from $w$. The terms of magnitude at least $1/Z$
in the last sum of \eqref{eq:siterec} therefore cost
at most $4H^{10}\xi$ by \eqref{eq:siteweight}. The rest
cost at most $J/Z$. This proves the claimed admission.
The short witness $y$ need not obey any new equation.
The new equations are checked at the actual assignment
before changing representatives.

\subsection{The count equations and their surplus}
Split $F$ into $R'$ and $F\setminus R'$ if the second
test was used, and otherwise take just $F$. Within each
part group the positions with $|r_t|\ge1/Z$ by intervals
$[b',v_a b')$ with successive lower endpoints
$b'=1/Z,v_a/Z,v_a^2/Z,\ldots$ at the chosen resolution
$a$ of this price step. In this paragraph the subscript
$a$ of $v_a$ always refers to the resolution.
For every nonempty group $J'$ add one row with fresh
unit bits:
\begin{equation}\label{eq:siteunit}
    \sum_{t\in J'} |y_t-w_t|=\sum_{\nu=1}^{N_{J'}} u_\nu,
                  \qquad N_{J'}=\lceil H^{20}l_i/b'\rceil .
\end{equation}
These bits are free and initially zero at $w$.
For the proof allow also a fixed surplus on the right,
zero in all ordinary records, using extra units in the
hidden record. In a marked brick use the fixed value
\[
 \left(\sum_{t\in J'} |x_t-w_t|-N_{J'}\right)_+ .
\]
Take as many of the free units as possible at $x$.
In a low or switched brick this surplus is zero by
\eqref{eq:siteweight}. It is therefore zero at every
unmarked brick. On $R'$ the same estimate in the second
test gives a total surplus of at most
\begin{equation}\label{eq:siteover}
                         4H^{10} Z\rho_* .
\end{equation}
Indeed, for each group with positive surplus subtract
$b'N_{J'}\ge H^{20}l_i$ from its weighted allowance.
The term $4H^{10}l_i$ is thus covered if there is at
least one such group. This leaves $4H^{10}\rho_*$
and $b'\ge1/Z$.

There is one more equation in a brick with a second
test and a nonempty $F\setminus R'$. Require
\begin{equation}\label{eq:sitewhole}
         \sum_{t\in F\setminus R'}|y_t-w_t|
                   =\sum_{\nu=1}^{\lceil 4M_i^+\rceil} u'_\nu
\end{equation}
with fresh units and no surplus. The left side at $x$
is bounded by $A_i^++M_i^+$ by the incoming bound
and \eqref{eq:sitedia} on $R$. In particular this
also bounds the sum of all surpluses in the groups
of this complement. The equation controls \emph{all}
ordinary and hidden completions on the complement
irrespective of their future prices. Every position
occurs in at most two of the fresh rows. They use at
most $25\cdot 2^a$ rows since
$\log_{v_a} Z\le10\cdot 2^a$.

\paragraph{Simultaneous completion of the count equations.}
The following elementary statement isolates one part of the continuation argument. Let $x$ be the assignment followed in the proof and $w$ the known reference. For each disjoint group $J$ of free positions, put $c_J=\sum_{t\in J}|x_t-w_t|$. The new equation has $N_J$ free unit bits and a prescribed hidden surplus $(c_J-N_J)_+$. In addition, a separate row limits the changes on a possibly overlapping set $C$ to $K$.
\begin{lemma}[Simultaneous insertion of count rows]\label{lem:count-extension}
If $\sum_{t\in C}|x_t-w_t|\le K$, and every row has its own fresh unit bits, then $x$ extends to all the new count equations without changing any old bit or old equation. If the new units have zero old linking weight, the old linking total is unchanged. With all surpluses zero, the extension satisfies the ordinary count equations.
\end{lemma}
\begin{proof}
In group $J$ choose exactly $\min(c_J,N_J)$ free bits equal to one; the prescribed surplus accounts for the rest. In the separate row choose exactly $\sum_{t\in C}|x_t-w_t|$ of its $K$ units equal to one. The unit supplies are disjoint, even if an old bit occurs in two rows. All other coordinates remain unchanged. The claims follow immediately.
\end{proof}
For example, if a group has three changes and two free units, its hidden surplus is one. A complement row containing two of those changes uses two of its own units, not the group units. In an ordinary record every surplus must be zero. Lemma~\ref{lem:count-extension} does not prove that the record passes the price and distance tests. Nor does a short exchanged witness used to establish record admission replace the followed assignment $x$. To prove the full invariant one must establish those tests, the existence of compatible images with earlier records, and both endpoint bounds for their entire domains. In the two weighted tests, containment of the second surviving set in the first also needs the restriction of the first evaluation box to be available in the second and the second threshold to be no larger than the first final threshold. These conditions are checked in the preceding weighted tests; the next subsection checks the two bounds for all admissible endpoints.

\subsection{Checking the two bounds after insertion}
Use $F$ together with all new free units as the next
public set. For the other set use $R'$ together with
just the units of the groups contained in $R'$.
Inactive surplus columns do not belong to either set.
First check the public bound. Distances on the enlarged
record are at most $2M_i$ from $w$ at every admitted
point. This holds also at $x$ when low or switched,
including a tracked brick, by \eqref{eq:sitedia} and
the absence of surplus. The old load difference of
every such choice on $F$, relative to $w$, has
$\chi_F$ at most
\[
                      \alpha(A_i+2M_i).
\]
In fact the load on $O$ is determined by the old
record. Subtract the changed columns on $O\setminus F$
and use $I_F\chi_F\le I_O\chi_O$ on the new span.
To see this also when rank drops, append columns of
$O$ spanning a basis of the quotient $V_O/V_F$ to
the determinant in the definition of $I_F\chi_F$.
In a basis of $\mathcal Z_O$ extending one of
$\mathcal Z_F$ the determinant is multiplied in absolute
value by a nonzero integer. The rank zero case is immediate.
This applies to arbitrary hidden completions at low
or switched marks since their enlarged record is fixed.
In the enlarged matrix represent the load difference
by the same combination on $F$ and correct its new
coordinates by unit columns. The actual new-coordinate
difference is zero. Since each old column was extended
by at most two entries of modulus one, the new norm
is at most three times the old one-norm of representation.
Use $|\cdot|_F\le s_0\chi_F$ and compare two endpoints
via $w$. The public update of Section~\ref{sec:sitedata}
therefore suffices.

For the other bound, every endpoint now has distance
on the enlarged record from $w$ at most $10M_i^+$,
using \eqref{eq:siteover} and \eqref{eq:sitewhole}.
Indeed for a marked record use its actual $x$,
the old distance on the complement of $R$, and the
second test on $R$. In the ordinary brick
$2M_i\le M_i^+$ by the parameter separation.
Every endpoint differs from $w$ on the new free
complement in at most $15 M_i^+$ positions:
\eqref{eq:sitewhole} bounds the old positions and
also the total number of nonzero free units outside
the new second set, up to a factor two.

For the load take any such endpoint projected to the
preceding product. The induction hypothesis on $R$
holds for this endpoint and $w$. Its changes from $w$
on $R\setminus R'$ cost at most $15 M_i^+$ using the
enlarged record and \eqref{eq:sitewhole}. Consequently
the old load difference on $R'$ has determinant norm
at most
\[
                     \alpha^+(A_i^++15M_i^+).
\]
This uses only the index ratio for $R$ to $R'$.
For the new coordinates on this set the only extra
difference consists of the fixed surplus on these
groups. The other new rows vanish on this set.
The same representation argument with unit columns
therefore bounds the load norm after insertion by
$2s_0\alpha^+(A_i^++15M_i^+)+4H^{10}Z\rho_*$.
Comparing via $w$ proves the indicated update for
the second bound.

\paragraph{Cleanup and computation.}
Finally clean up the new free columns at $w$ by the
multiplicity rule. Merge the removed positions into
the record. In an untracked brick keep all completable
settings from this operation up to choice of representative.
In a tracked brick use just the reference setting.
At a mark fix the hidden values as usual. On both sets
the sign estimate (4) applies using $w$ on the respective
set, with total error in the sign test and explicit
deletions bounded by $M$. Indeed the small groups are
the only possible wrong endpoints at $w$. Thus the
indicated updates for the cleanup suffice on each
set, including when a pair is compared through $w$.
On the second set a discrepancy already on the old
complement which passes to the record is counted only
once.

The new record list is computed on untracked bricks
by a table. In the first
merger store the old record, the distance and the
load and weight of the added positions. These data
suffice for \eqref{eq:siterec}. The expression is the
price increment of the enlarged record plus the first
local multiplier applied to the increment of the remaining
load on $F$. In the cleanup the same load and weight
table uses the enlarged local rows. Test existence of
a completion with the local optimization oracle.
Representatives at identical load and weight can be
chosen among the admitted settings, retaining the one
at $w$ if necessary. At an unmarked brick this preserves
the followed point up to replacement. All new rows use
ordinary unit columns with target shifts computed from
the reference. The surplus in the proof is never searched.

\paragraph{Decrease of the body.}
For a pair of admitted records before the cleanup, its
$F_j$-increment after subtracting the multiplier on
the local component in Section~\ref{sec:measure}
has modulus at most $2H^{20}\xi$, by
\eqref{eq:siterec}. In a tracked brick the pair is
absent. Every remaining free residual has modulus at most
$\xi$ and the new units have zero current weight.
Consequently, including cleanup,
\begin{equation}\label{eq:siteslab}
                        h_{TP'}(F_j)\le 2JH^{20}\xi .
\end{equation}
Here and below the support on a body uses only the
linear part of an affine function. In the parent the
chosen trial has norm at least $1/(2\mathcal R)$. All earlier
$F_i$ have the bound \eqref{eq:siteslab} on the current
body and the center terms cost at most $H^{10}m/R_*$.
It follows that $h_{TP}(F_j)\ge1/(4\mathcal R)$. At unchanged
full rank the slab estimate therefore gives
$\Psi'/\Psi\le X^{-10}$. Since initially $\Psi\le X^{r/100}$,
with the same volume gain per retained modular row,
there are at most $r$ retained rows, at most $2r$
dimension losses in all and at most $5r$ real steps.
This uses no count of sites.

\section{Persistence of earlier losses}\label{sec:sitepersist}
The count equations are needed because the image matched
to a required price need not be the one used later.
We verify the margin claim and include the short movements
needed for the inner boxes.

\paragraph{A small instance showing the difficulty.}
Take two bricks with two bits each, local equations $x_{i1}+x_{i2}=1$ and linking equation $x_{11}+x_{21}=1$. The two feasible assignments exchange the roles of the bricks. For the price equal to the total of the first bits, each ordinary brick minimizes the price by choosing its second bit. The product minimizer therefore misses the linking target. Suppose an additional restriction requires the first brick to choose its second bit. The old feasible image with $x_{11}=1$ disappears, but the other image still has total one. A comparison valid only between two surviving images cannot be applied to the discarded one. This example illustrates the logical issue, independently of how the algorithm chooses a restriction.

\paragraph{Order of the induction.}
Freeze the price, the free sets, the multipliers and all $l_i$ at installation. First compare two ordinary images that both satisfy the new equations. Next compare a parent image with one admissible child image, using a one-sided estimate. Finally compare that child image directly with each future image. Adding a separate error at every future step would give a different estimate.

Fix the birth of $F_j$ and write $v=v_{a(j)}$ for
its grouping ratio. Quantities $l_i$ in the following
calculation are taken at that birth. For two ordinary
choices $y,y'$ in a brick just after this installation,
projection to the old weights gives
\begin{equation}\label{eq:sitevariation}
       |F_j[y-y']|\le H^{30}v l_i+\|y-y'\|_1/Z .
\end{equation}
Indeed, the record terms differ by at most $2H^{20}\xi$
by \eqref{eq:siterec}, or agree in a tracked brick.
On an endpoint the contribution in absolute value
of one group is at most
$v b' \lceil H^{20}l_i/b'\rceil\le 2v H^{20}l_i$
since $b'\le\xi$ for every occupied group.
Add over all groups and both endpoints, using
$25\cdot 2^{a(j)}<H$. The remaining positions cost
at most $1/Z$ per difference. Cleanup only restricts
the admitted choices. The estimate applies to projections
of all later ordinary choices to this product.

\paragraph{The first image after the restriction.}
Let $\widehat z$ be as in \eqref{eq:sitematch} and
let $y$ be an arbitrary ordinary image just after
the new restrictions. The estimate
\eqref{eq:sitevariation} cannot be applied directly
to $\widehat z$, since it was obtained in the parent.
It may violate the new equations. We give the needed
one-sided comparison.

In a brick write $\ell_i(z)$ for its nonnegative loss
at $F_j$ on the ordinary parent. Its minimum occurs
at $w_i$. In the parent decompose the difference from
$w_i$ to $\widehat z_i$ into independent changes.
Keep the combined piece for the old record and every
other piece meeting $O\setminus F$. Their total length
is at most
\[
             J+G\|(w-\widehat z)_{O\setminus F}\|_1 .
\]
Each of the remaining pieces consists entirely of free
bits in $F$. Its increment is the sum of the signed
residuals there, and is nonnegative by optimality.
The sum of their increments is at most
$\ell_i(\widehat z_i)$. To see this, every piece moves $w_i$ to an admissible parent choice when taken alone. Its price increment is therefore nonnegative, including for pieces that we kept aside. Additivity gives the full loss when all pieces are taken. Removing the pieces kept aside cannot increase that sum. The total negative part of
the oriented residuals on $F$ is at most $4l_i$
by the initial multiplier bound. In particular for
the tail $D_0=\{t\in F: |r_t|<1/Z\}$,
\[
 \sum_{D_0}|r_t|\,|\widehat z_t-w_t|
     \le\ell_i(\widehat z_i)+8l_i+
         \frac{J+G\|(w-\widehat z)_{O\setminus F}\|_1}{Z}.
\]
Here is the calculation of the coefficient eight. On the pieces supported entirely on $F$, let $P_+$ and $P_-$ be the sums of positive oriented residuals and of absolute negative oriented residuals, respectively. Conformality counts each changed bit at most once. Thus
\[
 P_++P_-=(P_+-P_-)+2P_-\le\ell_i(\widehat z_i)+8l_i.
\]
Restricting the absolute sum to $D_0$ only decreases it. Each bit in the pieces kept aside contributes less than $1/Z$ to that restricted sum. This proves the displayed tail bound without assuming that $\widehat z_i$ satisfies a count equation.

The two endpoints $y_i,\widehat z_i$ have projected
bit distance $d_i$ in this parent. The tail at $y_i$
costs at most $d_i/Z$ more. On $O\setminus F$ the
assignment $y_i$ equals $w_i$ in a tracked brick,
and differs in at most $J$ bits otherwise. Adding the
record term and the count equations at $y_i$ proves
\begin{equation}\label{eq:sitefirst}
     \ell_i(y_i)\le\ell_i(\widehat z_i)+H^{30}v l_i+
                        \big((1+G)d_i+(1+G)J\big)/Z .
\end{equation}

For the last substitution use the triangle inequality on $O\setminus F$. It gives
$\|(w-\widehat z)_{O\setminus F}\|_1\le J+d_i$.
The discarded pieces therefore contribute at most $(J+G(J+d_i))/Z$, and the change of tail costs at most $d_i/Z$. Their sum is precisely the last term of \eqref{eq:sitefirst}. The term $8l_i$ and the admitted record and group contributions fit in $H^{30}v l_i$.

Only bricks marked by this time need the estimate.
All others have unchanged weight up to replacement.
On the marked bricks the sum of $d_i$ is at most
$mX^{3400}$ by the two short exchanges and the earlier
bound on replacements. The number of terms is at most
$m/\xi+N_h$. The sum of their birth allowances is
at most $m+N_h\xi\le2m$. As $F_j(Ta(\widehat z))\le H^3 b_j$,
summing \eqref{eq:sitefirst} gives
\[
                         F_j(Ta(y))\le H^{40}v m .
\]

\paragraph{Any later image.}
Compare directly with this $y$ in the ordinary product
at birth. For a later image, erase all subsequent
coordinates. In all bricks still unmarked the weights
agree up to replacements preserving the old weights.
The two exchanges and all intervening representative
changes on eventually marked bricks cost at most
$mX^{3400}$ in distance there by \eqref{eq:sitelength}.
One may also allow a movement of at most $X^{103}$ bits
at the later image. Over the affected bricks the sum
of $l_i$ at birth is at most $3m$: tracked allowances
can only increase, previously untracked bricks that
now have a mark but remain untracked are among the
at most $N_h$ high bricks, and extra movement touches
at most $X^{103}$ others. Thus \eqref{eq:sitevariation}
gives
\[
           F_j\le H^{50}v m< B_j/4 .
\]
The same extra movements fit the center constraints
by their earlier margins. This proves persistence
inductively. In particular the loss bounds used in
the grouping proof hold before every application and
there is no need to identify the matching image.

\paragraph{Checking the sum over bricks.}
There is no factor $n$ in the tail error. In the first comparison, summing the last term of \eqref{eq:sitefirst} gives at most
\[
 \frac{1+G}{Z}\left(mX^{3400}+J(m/\xi+N_h)\right)
 \le 6mX^{-6599},
\]
using $G,J\le X$, $N_h\le m$ and $\xi^{-1}=X^{1000}$. For a later image, the total displacement bound changes by at most $X^{103}$. The further movement can touch that many previously unaffected bricks, adding at most $X^{103}\xi$ for previously untracked allowances. Finally
$4H^{50}vm/B_j=4H^{50}/v^{39}<1$ by the lower bound on $v$. The application to $\widehat z$ at a new trial uses persistence only for prices installed strictly earlier. For the initial trial this list is empty.

\section{Counting sites and finishing the feasibility search}
\label{sec:sitecount}
\paragraph{Why grouping by sites saves a factor.}
The depth bound and the bound on branching are different. In Section 12 of this proof, a restriction by a real price confines the body of projected differences to a thin slab. At unchanged rank the normalized volume potential $\Psi$ decreases by a factor at least $X^{10}$. The initial bound $\Psi\le X^{r/100}$, the volume accounting for retained modular rows, and the lattice-volume lower bound give at most $r$ retained independent modular rows and at most $2r$ dimension losses. The resulting budget is at most $5r$ real price steps, independently of the count of sites. The proof uses the potential before and after each operation, so a prefix up to the first budget violation suffices. The exact numerical estimates are in Sections 5, 6, 8 and 12.\par

Here is the quantitative mechanism of the tree estimate. Write $N$ for the current number of sites and $X$ for the base parameter (with $\log X=O(k\log(2k\Delta))$ in its common-cap balanced analysis). For a required price, its matching image belongs to nested windows with counts $n_j\le n_j^+$, where $n_j\ge1$ and $n_{j+1}^+\le n_j$. A resolution succeeds if $n_j\ge(n_j^+)^2/(YN)$ for the chosen base $Y=X^{O(1)}$ of sufficiently large fixed power. A sequence of failures gives
\[n_j^+/N\le Y^{-(2^j-1)}\]
by induction (start at $j=0$). Thus a required trial cannot fail all resolutions after the right side falls below $1/N$. At the first success the surviving window pays for row additions, which grow with $2^j$.
\begin{center}
\begin{tikzpicture}[every node/.style={font=\small}]
\draw[fill=blue!5] (0,0) rectangle (8,2.5); \draw[fill=blue!12] (1.1,.35) rectangle (6.7,2.15); \draw[fill=teal!20] (2.25,.68) rectangle (5.5,1.82);\draw[fill=teal!35] (3.2,.95) rectangle (4.7,1.55);\foreach \x/\y in {.5/.5,1.7/1.1,2.75/1.35,3.9/1.25,4.9/1.45,6.2/1.5,7.3/1.9}{\fill (\x,\y) circle (1.5pt);} \node at (4,2.8) {Nested site windows: schematic};\node at (4,-.35) {A required trial keeps at least one matching site.};
\end{tikzpicture}
\end{center}
Group successful trials by $n\le n_j<2n$. The covering estimate proved in Section~11 gives at most $X^{O(1)}N/n$ representative bins, including the dyadic groups and resolutions. Each representative has enlarged count at most $\sqrt{2YNn}$. Hence summing squared counts over all price children gives
\[\sum_{v}(N_v^+)^2\le X^{O(1)}N^2.\]
The count $n$ cancels: fewer children are needed for larger inner windows. This is why paying the entire price grid at every recursive edge would be too pessimistic.

\begin{center}
\begin{tikzpicture}[every node/.style={font=\small},level distance=1.05cm, level 1/.style={sibling distance=4.7cm},level 2/.style={sibling distance=2.2cm}]
\node[draw,rounded corners,fill=blue!10] {$N^2$}
 child { node[draw,rounded corners] {$M_1^2$} child {node[draw] {$N_{11}^2$}} child {node[draw] {$N_{12}^2$}} }
 child { node[draw,rounded corners] {$M_2^2$} child {node[draw] {$N_{21}^2$}} };
\node[right] at (3.1,-.95) {price bins};\node[right] at (3.1,-2) {center children};
\end{tikzpicture}
\par\smallskip\small Site counts determine the mass passed to children; the ratios telescope along a path.
\end{center}
\begin{lemma}[Tree accounting]\label{lem:tree}
Suppose at every nonempty node with site count $N$ the proposed price children have positive enlarged counts $M_j$ with $\sum_j M_j^2\le X^cN^2$. After a price proposal, at most $h$ center children can be retained; their counts are at most $qM_j$. Assume along every path the depth is $O(r)$, the product of the $h$ and the product of the $q$ are each $X^{O(r)}$, and $N_{\rm root}\le X^{O(r)}$. Then the number of nonempty search nodes is $X^{O(r)}$.
\end{lemma}
\begin{proof}
Distribute the mass at a node to proposal $j$ in proportion $M_j^2/(X^cN^2)$ and then equally among at most $h$ center children. Unassigned mass may be discarded. For a child of count $N'$ the received fraction is at least $(N')^2/(q^2hX^cN^2)$. These ratios telescope along a path. Since every surviving count is at least one, every nonempty node receives mass at least $X^{-O(r)}$. The total mass at a given depth is at most one. Summing over depths proves the bound.
\end{proof}

The detailed argument below establishes the required budgets for this accounting; the lemma alone is not a correctness proof.
A child's sites project to parent sites, since it
inherits all price and box inequalities and its known
product projects into the old one. The affine lattice
also projects into the earlier affine lattice by the
record and kernel construction. A change of affine
origin uses the corresponding translation. Except when
a new direction is activated in the projection, there
is at most one site above a parent site. At an activation
the new coordinate has spacing one on a fiber and
the corresponding center box limits the number of
lifts to at most $R_*^{25}$ per site. This follows
from the same extension bound $h_K(\widetilde\phi)\le
R_*^{21}$ as in Section~\ref{sec:tracking} and
$P\subset K$ there. Impose a center box also after
each activation.

The initial number of sites is at most
$X^{2\cdot10^7 r}$ by the root box and $\Psi\le X^r$.
For example, after the initial modular batch, the
original projection has normalized volume at most its
root bound: projected restrictions are monotone and
the new rows project away. A box in a spanning tuple
of $P_h$ at radius $H^3R_*$ can be counted by the
fundamental-region argument for lattice generators
in $P_h$. There are at most $r$ activations, since
each decreases the dimension of the kernel of the
projection and at most $r$ independent modular rows
were added. Consequently, writing $N_{\rm root}$ for
the initial number, we have
\begin{equation}\label{eq:siteinit}
      N_{\rm root}\,(R_*^{25})^r
                 \le X^{4\cdot10^8r}\le Y^{r/10}.
\end{equation}
For an explicit root enumeration one can also use
independent coordinates of the original linking rows,
each of modulus at most $J\Delta$ on the initial body,
and test membership by integer normal forms. Later
lists are obtained by projection from the previous
list, testing affine lattice membership, the affine
span, and the window by linear programming. At an
activation lift each projected site by integer normal
forms and enumerate the permitted interval at spacing
one. Empty windows of sites are discarded.

\paragraph{Existence of a resolution and payment for rows.}
At a real step put $N'=N_0'$ for the current number
of sites. For a required trial, $1\le n_a\le n_a^+\le N'$
for every resolution by the matching image. In fact
$N'\le Y^{r/10}$. By \eqref{eq:sitenested},
$n_{a+1}^+\le n_a$. A failure of \eqref{eq:sitesuccess}
implies
\[
           n_a/N'< (n_a^+/N')^2/Y.
\]
Inductively $n_a^+/N'\le Y^{-(2^a-1)}$ whenever
all preceding resolutions failed. Failure at the
last resolution is impossible for a required trial,
since it gives $n_{a_{\max}}<1$. Every other trial
retained at its first success has the same upper
bound on the enlarged count, independently of whether
it was required.

The new window enforces $F_j\le B_a/2$. By
\eqref{eq:sitepos} this implies $Q_j\le B_a$.
Thus the child projects into the representative's
enlarged cap.
Writing $q$ for the number of activations before
the next real step, the child's count is at most
$(R_*^{25})^q n_a^+$. Summing logarithms to base $Y$
on a nonempty path, \eqref{eq:siteinit} gives
\[
                    \sum (2^a-1)\le r/10 .
\]
Even counting one further attempted resolution with
$2^a\le16r$ and the $5r$ real steps, fewer than
$25\cdot22r$ rows are introduced. This is within
$\bar k$ together with the original local rows.
All budget arguments may formally be applied to a
prefix ending just before the first violation. The
bounds for that prefix leave room for the operations
just described. Explicitly enforce them, also on
branches not carrying a solution.

\paragraph{Number of price children.}
At one resolution group also by dyadic range
$n\le n_a<2n$ before choosing common sites.
The inner boxes of that group each contain at least
$n/(100e)^{3e}$ sites. Repeatedly take a site meeting
the greatest number of yet unassigned boxes, and assign
those trials to it. This takes at most
\[
             (100e)^{3e}(1+\ln M')\,N'/n
\]
groups up to an absolute factor, by averaging. Here
$\ln M'$ denotes the natural logarithm of the number
$M'\ge1$ of trials before grouping. It is $O(r\log X)$
by the finite price grid. The bins cost $H^{O(r)}$
per group. For every representative the square of its
enlarged count is at most $2YN'n$ by
\eqref{eq:sitesuccess}. Multiplication and summation
over the $O(H)$ resolutions and dyadic ranges gives
\[
       \sum_{\text{price children}} (n_a^+)^2
                         \le X^{O(1)} (N')^2 .
\]
Indeed the factor $1/n$ from greedy covering cancels the factor $n$ from the squared count. In this calculation $n$ denotes the lower endpoint of the dyadic range, independently of the input brick count. No factor equal to the full number of trials is paid on a recursive edge.
Here $H^{O(r)}=X^{O(1)}$. This is an upper bound on
all proposals even when an attempted restriction fails.

For completeness assign probabilities to the price
proposals proportional to $(n_a^+)^2$ divided by this
common upper bound, leaving any unused mass unassigned.
Split evenly over the center children at the subsequent
updates of Section~\ref{sec:tracking}. The product of
their cardinalities along any path is $X^{O(r)}$,
by \eqref{eq:netcharge}, the estimate \eqref{eq:activate}
and its following count, with $R_*$ fixed. The same
centers can be used after imposing inherited windows
by discarding empty children. If there are $q$ activations
on an edge to a nonempty child, the enlarged count
is at least the child's count divided by $R_*^{25q}$.
Thus the factors from the squares of the counts
telescope, giving every nonempty node mass at least
$X^{-O(r)}$ by \eqref{eq:siteinit}. Counting separately
at each depth proves an $X^{O(r)}$ node bound.
At a node, failed proposals before a nonempty child
can be paid for by one trial list and the subsequent
work per proposal. Even a direct bound $X^{O(r)}$
on the latter lists per node suffices.

\subsection*{Following one solution through all restrictions}

We make explicit the induction used for correctness. A certificate at a node consists of one tuple $x$ in the hidden product, the history of the two sets of local bounds and the marks, and the chosen centers. Its original bits solve the input equations. Require the bounds of Section~\ref{sec:sitedata} for the indicated endpoint sets, and the margins of Section~\ref{sec:sitegroup} for \emph{every} ordinary image of this tuple. The certificate is existential. Only the ordinary product, the numerical bounds used by the tests and the chosen branch are needed for computation. The assertion is that a node with a certificate yields an answer or has at least one retained child with a certificate.

\paragraph{Projection to a prefix.}
At a merger store, for purposes of proof, the actual string realizing each retained record. Expand it before erasing units born after the prefix. This gives an earlier local choice, since the table used a completable record, retained its load, and only the surviving free positions enter the new counts. There are two separate comparisons here. A new string projects to a permissible old string. Changing the representative of an unmarked string preserves its old weight and load but need not preserve its bits. The new string can be used with the same free completion. After marking, use the actual hidden string at every later merger. Consequently a projected hidden tuple satisfies the old hidden restrictions in every brick, including any previously fixed surplus. In an unmarked brick it was permissible to use either representative. In particular every change of representative made on the followed tuple preserves the original linking total.

\paragraph{One simultaneous extension.}
Start with the given solution and no marks. At a batch, perform the successful tests in order. Fix the union of the prescribed positions to their values in this same tuple on the hidden side. Repeated prescriptions agree. A switch changes the set used to estimate a distance and makes no demand on the values of the tuple. The rejection argument in Lemma~\ref{lem:batch} is uniform in tuples and prohibited sets, so the final reserve applies after these fixings. A rank loss restricts the old projection to its new span. A new modular row extends the old map by zero. Neither operation asks that a hidden record be realized in the ordinary product.

If recovery does not apply, take the required trial and its matching image in \eqref{eq:sitematch}. That image is a site, since it is an actual ordinary tuple. Use the representative of its bin, keeping the required member in \eqref{eq:sitebin} for the proof. Declare all new high bricks before making any local changes. Apply both local estimates to the same parent values. For each group with count $c$ at $x$ put $\min(c,N_{J'})$ ones on its free units and $(c-N_{J'})_+$ ones on its fixed surplus. The complementary count in \eqref{eq:sitewhole} has a separate supply, so a position read by both equations imposes no conflicting assignment. The estimates preceding \eqref{eq:siteover} give zero surplus wherever an ordinary record must be admitted. Check admission with the actual completion before replacing records. All these operations are local, hence their product gives one extension. The short completion used to prove admission is never substituted for the full solution.

\paragraph{Re-establishing the certificate.}
The public and second bounds after insertion concern all their specified endpoints. In applying them, restrict each old set first, then insert its relevant unit columns, then perform cleanup. A drop in the rank of one set need not drop the other rank. Charge the corresponding index ratio only along that set's sequence, using the insertion estimate of Section~\ref{sec:sitedata}. For the windows, compare at the birth of each price by Section~\ref{sec:sitepersist}. This argument uses the parent's margins to choose the trial, then the new local bounds to prove the child's margins. It never uses a margin to prove itself. Choose the tile of one new image. The diameter estimate of Section~\ref{sec:tracking} covers all images there. On a further activation first choose the lift of that image and repeat the same argument. The bit string is unchanged during these choices. Its ordinary image witnesses a nonempty site list after every update. Thus the restrictions, projection choices and numerical tests succeed on one branch simultaneously. The prefix budgets proved above exclude termination of that branch by a budget test.

\paragraph{Implementation and correctness.}
Run the initial cleanup and batch, choose centers and
activate projected directions as needed. Try recovery
at every node before the price step. If projected room
holds on a successful branch the recovery lemma returns
an answer. Otherwise a required trial exists. It passes
the resolution, margin and inner-box tests. Its bin
retains a representative, whose restriction carries
the same successful tuple in the hidden product with
the stated extensions and replacements. The phase and
center constructions preserve such a branch. By the
depth bound it cannot continue indefinitely. Every
returned solution is checked against the original input.

Each local description has at most $\bar k$ rows with
coefficient bound $\Delta$. The number of fresh bits
per brick and per step, including any needed surplus,
is $X^{O(1)}$ by the explicit numerical bounds.
The tables for the records are used only on untracked
bricks with diameter below $J$. Their dimensions,
including all local and linking rows, are $O(k)$.
The original local routine, the phase calculations
and the implementation details of Section~\ref{sec:time}
apply with $s_0=\bar k$. This costs $X^{O(k)}|I|^{O(1)}$
per node including the enumerations. The large allowances
and the local row counts do not enter the exponent
of the input length.

All inequalities in the window are on projected totals.
Use a rational affine origin in the known product. For
the additional bit-length check the new inequalities
and dual multipliers use linear programs in $O(k^{O(1)})$
dimensions, with the projected known hull supplied
by optimization. Equivalently use its implicit facet
description, whose bit bound follows from determinants
in these dimensions. In the dual problems use the
epigraph of the support function with constraints from
the vertices of the known hull. In each real step a
bounded number of successive such calculations and
the explicit formulas for $F_j,G'_{jt}$ increase the
incoming bit bound by at most a polynomial in $k$
times the incoming bound plus the original coefficient
and length bounds. Spanning tuples in these calculations
are chosen among vertices or among the supplied vectors.
At a modular test no old price or center is recomputed.
Keep an earlier inequality in its birth coordinates,
pulling it back only when needed. Thus the same linear
bit recurrence as in Section~\ref{sec:time} applies
over $O(r)$ price steps and activations.
The allowance updates use integer ceilings or explicit
ratios of indices. This verifies the claimed bit cost.
Since $X^{O(k)}=(2k\Delta)^{O(k^2)}$, the proof of
Theorem~\ref{th:sites} is complete.

\section{Separate coefficients and unequal row counts}
\label{sec:mixed}
Let $a,b\ge1$ be bounds for linking and local entries,
respectively. More generally, suppose that the product of the
local row caps in each brick is at most $B$, taking every
cap to be at least one. Thus $B=b^s$ always works. In this
section set
\[
  \bar k=10^6 k,\qquad
  D=(100\bar k)^{20\bar k}(aB)^{10},
  \qquad
  \Gamma=a^r B^r .
\]
Keep the other definitions in Section~\ref{sec:sitedata}
with this $D$. In particular $H^{\bar k}\le D$. For example,
writing $t=(\log_2 D)/\bar k\ge20\log_2(100\bar k)$,
it suffices that $10^{15}\bar k^2(t+1)\le 2^t$.

\begin{theorem}[Product of the local caps]\label{th:mix}
The feasibility problem with finite bounds has a deterministic
algorithm using
\begin{equation}\label{eq:mix}
  2^{O(rk\log(2k)+\mathbf 1_{\{r<s\}}s\log^2(2s))}
                 \Gamma^{O(1)}|I|^{O(1)}
\end{equation}
bit operations, returning a feasible solution when one exists.
For $r<s$ this estimate uses (F$_{\rm lin}$).
Without that theorem the argument still gives
$2^{O(k^2\log(2k))}(aB)^{O(k)}|I|^{O(1)}$.
\end{theorem}

With $B=b^s$, the coefficient contribution is
$a^{O(r)}b^{O(rs)}$. For $r\le s$ and $r\ge\log(2s)$
the row exponent in \eqref{eq:mix} is $O(rs\log(2s))$.
The distinction between the two caps is useful even at
equal row counts.

\subsection{The elementary version}
In each local matrix pad the caps $c_1,\ldots,c_{\bar k}$
by ones. Every new row has cap one. Use the bounds
\[
 G=\prod_{\nu=1}^{\bar k}(2\bar k c_\nu+1),
 \qquad M=(G+1)\prod_{\nu=1}^{\bar k}(2c_\nu+1)
\]
locally, or uniform upper bounds $(3\bar k)^{\bar k}B$
for $G$ and $(G+1)3^{\bar k}B$ for $M$. Indeed, apply
Steinitz after dividing row $\nu$ by $c_\nu$, and count
integral differences of partial sums in the original coordinates.
In particular, in the elementary local table with $l$ rows
the factor $(2l\Delta+1)^l$ is replaced by
$\prod_{\nu=1}^l(2lc_\nu+1)$.
All determinant bounds used for the local columns follow
by the same scaling on independent rows, giving at most
$\bar k^{\bar k/2}B$. When bounding the length of a signed
representation in the proof of \eqref{eq:phaseextend}, the
additional column in row $\nu$ has modulus at most
$\bar k c_\nu$. Use $\prod_\nu(2\bar k^2 c_\nu+1)\le D$
there. In particular all occurrences of the elementary
local bounds in the volume and length estimates fit the
new $D$. The evaluation boxes of multipliers may always
be enlarged accordingly.

On original linking coordinates use $a$ for the entry
bound. The initial clipping uses $G(2r^2aG+1)^r$ and the
root volume is at most $r!(Ja)^r$. In bounding the growth
of new integral weights use $\max_\nu c_\nu\le B$ for the
local contribution. The record and free weight bounds
of Section~\ref{sec:time} still fit $X$. All tables with
$O(k)$ coordinates of ranges $X^{O(1)}$ and the enumeration
of bases or sign patterns among $D^{O(1)}$ column types
cost $D^{O(k)}$ up to polynomial input factors. Every
other step of Theorem~\ref{th:sites} is unchanged. This
proves the elementary version and \eqref{eq:mix} when
$r\ge s$.

\subsection{The local oracle for the case $r<s$}
We now reduce the cost of the local computations from
$D^{O(k)}$ to $2^{O(k\log^2(2k))}D^{O(r)}$. Three issues
have to be considered. A list of residual loads can be too
large, maximizing a determinant by enumerating column bases
can be too expensive, and the same is true of enumerating
all sign patterns in the modular test. We address them in
turn. Throughout the proof a local oracle cost means this
last time bound multiplied by a fixed polynomial in the
encoding length of the data supplied.

We use the following consequence of (F$_{\rm lin}$).
A finite integral box with $l$ integer equations of row caps
$d_j\ge1$ permits linear integer optimization in
\[
         2^{O(l\log^2(2l))}\Big(\prod_j d_j\Big)^{O(1)}
\]
times a polynomial in the input length. Clear denominators in
a rational objective. For $l>0$ take
$h=\lceil \sum_j\lceil\log_2(1+d_j)\rceil/l\rceil$.
Write the coefficients of a row in signed base $2^h$ digits,
placing the sign of the coefficient on all its digits. Use
one equation per digit and integral carries. For $q$ digits,
base $C$, digit forms $L_\nu$ and right-hand side $d$ the
equations are
\begin{equation}\label{eq:digits}
 L_\nu(x)+z_{\nu-1}-Cz_\nu=d_\nu\quad(0\le\nu<q),
          \qquad z_{-1}=z_{q-1}=0 .
\end{equation}
Use Euclidean digits of $d$ with the whole remaining quotient
in the highest digit. Multiplication by $C^\nu$ and summation
prove necessity of the original equation. Successive division
proves existence of the integral carries for every original
solution. The absolute bound $1+\sum_j\max(|\ell_j|,|u_j|)$
suffices for all carries by induction on the nonfinal rows.
There are at most $2l$ digit equations with cap $2^h$.
Apply (F$_{\rm lin}$), which gives a coefficient exponent linear in the row count on the common cap. The product bound follows from $2^{hl}\le 2^{O(l)}\prod_j d_j$.
This proves the claim. The zero-row case is immediate.

In particular we may use the current local equations,
$O(r)$ additional equations of cap $X^{O(1)}$ and a constant
number of equations of cap $X^{O(r)}$. Inequalities can be
handled by bounded slack variables using the box. All
right-hand sides and linear objectives may have polynomially
many bits in the supplied data. For the quadratic pricing in
Section~\ref{sec:framework} use the same augmentation proof.
At one scale replace each unscaled change by at most $G$
positive and $G$ negative unit bits, capped by the available
movement in that direction. Charge each bit its successive
marginal cost at the given scale. A length row counts both
signs. Optimal bits of each sign may be taken in prefix
order by monotonicity. Opposite movements cancel at
nonincreasing cost by convexity. Conversely every permitted
change has a representation of its exact cost. This implements
the augmentation without enumerating partial sums.

The final search of Section~\ref{sec:terminal} tries each
linking increment and each permitted distance separately
within a brick of the original binary problem. These are
$r+1$ rows. A table across the bricks uses just the accumulated
linking increment and distance. Their ranges give $X^{O(r)}$
calls and states up to polynomial factors. This also handles
the zero-dimensional terminal case.

\subsection{Access to all records without storing their loads}
\label{sec:mixrecords}
For this implementation keep all completable records passing
the tests. No representative is substituted. Store the successive
tests as conditions on the bit vector of a complete choice.
At each stage they concern only its record at that stage.
This record consists of a subset of the present recorded
positions. The true local equations, including all count
equations, remain in force. Thus every current choice projects
to a possible completion at each earlier time as soon as the
earlier record tests hold. A tracked brick simply has its
record fixed, all earlier tests being settled. A cleanup
in an untracked brick needs no test since all its completable
settings are retained. The restrictions on an untracked
brick are the following.
\begin{enumerate}
\item At a real step store the distance test of
Section~\ref{sec:sitecut}. This is one linear inequality
against a prescribed bit string. Store also the price test
described below.
\item At each retained modular row store one variable for
the rounded weight of the then current record. The rest
of the contribution to that row comes from the bits free
at that time, with their specified integral coefficients.
The original coordinates are linear on the actual bits.
\end{enumerate}
There are $O(r)$ such tests and retained rows combined.
These are descriptions for a local oracle only. They are
not additional equations in the free matrix used for
exchange, since they concern recorded positions only.

\paragraph{Modular rows.}
A rounded record weight is uniquely determined by the
inequality of radius $1/4$ about the form
\[
             \theta(u_a-u_0)+\lambda(\beta_a-\beta_0)
\]
of Section~\ref{sec:phase}, with each multiplier rounded
to mesh $X^{-10}$. Indeed, all input differences here
have coordinates bounded by $X^2$ by the diameter and
weight bounds. Their total rounding error is below $1/16$.
At every eligible record the original form was within
$1/16$ of its rounded value by inactivity. Write the
differences linearly in the earlier stored variables and
recorded bits, using the fixed reference at birth. In
particular a load difference is minus the local matrix
on the difference of the recorded bits. After clearing
the mesh, the two inequalities have caps $X^{O(1)}$.
The new variable can be restricted to $[-X^4,X^4]$.
This procedure uses the exact rounded weights from the
algorithm. The rational multipliers on the free columns
are used once, as before.

\paragraph{The record price test.}
We allow an intermediate threshold in \eqref{eq:siterec}.
The algorithm must accept every eligible record with
$|\mathcal R_i(y)|\le H^{20}\xi$ and accepts only records
with $|\mathcal R_i(y)|\le H^{21}\xi$. The proofs of
\eqref{eq:siteslab}, \eqref{eq:sitevariation} and
\eqref{eq:sitefirst} apply with $H^{21}$ in the record
term of the slab bound. Their subsequent estimates use
only $2JH^{21}\xi$ and $H^{30}v l_i$, which suffice.
The crucial one-sided inequality is
\begin{equation}\label{eq:mixfloor}
                     \mathcal R_i(y)\ge-J\xi .
\end{equation}
It holds once the preceding tests and the current distance
test have passed, on any complete choice in the parent.
Indeed exchange the new record with $w$, using at most
$2GM_i<J$ bits as in Section~\ref{sec:sitecut}. The
resulting choice with this record has nonnegative
$F_j$-increment by minimality at $w$. Its remaining
sum in \eqref{eq:siterec} has modulus at most $J\xi$.
The record expression is independent of the completion.
This proves \eqref{eq:mixfloor} even on branches unrelated
to the hidden solution.

Write $\mathcal R_i$ as a linear form on the old-weight
increment of the enlarged record and on the remaining
load increment. Both vectors have entries of modulus
at most $X^2$ under the same conditions, by the distance
test. Multiply by $C=X^{1100}$, then round the coefficients
of this form to integers before substituting the recorded
variables and bits. The resulting integral affine form $E$
has error at most $X^4$ relative to $C\mathcal R_i$.
Its coefficients can be large. Set
\[
 M_0=2X^{1200},\qquad T_0=2 C H^{20}\xi,\qquad
                  E_0=M_0/2+E .
\]
Under the preceding conditions $E_0\ge0$. The desired
test is $E_0\in[M_0/2-T_0,M_0/2+T_0]$, which has the
stated two threshold properties. Use Euclidean division
on each coefficient, including the constant, to write
$E_0=M_0 Q+R$. Enforce just
\[
        R-M_0 z\in[M_0/2-T_0,M_0/2+T_0]
\]
with a new integer variable $z$, bounded using the box
of the variables of $R$. These two inequalities have
small coefficients. The missing condition is $Q+z=0$.

For a local query minimize all omitted quotients $Q+z$
lexicographically in chronological order, followed by
the actual linear objective. Use one integral linear
objective with successive place values larger than the
full range of the trailing part, bounded from the boxes.
Bit lengths add. If a quotient is the first nonzero one,
it is positive. In fact all earlier record tests were
then satisfied, earlier rounded weights were exact and
\eqref{eq:mixfloor} gives $E_0\ge0$, with a remainder
in $[0,M_0-1]$. This induction is valid even if later
conditions were imposed simultaneously. Conversely every
complete choice passing the intended tests extends to
this system with all quotients zero. Reject a local
query if infeasible or if the minimum has a nonzero
quotient. Otherwise the answer optimizes exactly over
the prescribed set. The large coefficients were used
only in the objective.

\paragraph{Changes, bodies and generators.}
For activity, or for adding a change to a disjoint family,
fix the starting complete choice. Its Hamming distance
is now linear in the unknown choice. Fix prohibited bits
and the entire record if prohibited. Try all integral
weight increments in the $O(r)$ coordinates in the short
range $[-X^3,X^3]$. A feasible local query gives a witness,
so only $X^{O(r)}$ trials per brick are needed. This
also decides whether an increment avoids collisions of
subset sums. All of these tests use only the permitted
number and sizes of rows.

For the body $P$ it is important to avoid a Hamming
distance \emph{between two unknown records}. In its
definition give every distinct pair in an untracked
brick the common length
\[
                   (j+1)D^{30000}
\]
after $j$ real steps, including the initial cleanup at
$j=0$. There is no pair in a tracked brick. This length
dominates the actual distance, is less than $J/4$, and
increases by more than the distance on all newly
recorded bits of a pair at a real step. Indeed the final
diameter is at most $D^{20000}$. It follows that the
body still projects into the old one after merging.
For a modular restriction untracked descriptions either
stay unchanged or lose every pair. A pair with equal
records may be included with the common length, since
its vector is zero.

In the tests and disjoint families use actual length at
most $J/2$ instead of $J$. Every elementary piece needed
in a decomposition has length at most $G(1+D^{20000})<J/2$.
Every tested change therefore lies in $P$, since even
the additional charge for a record is less than $J/4$.
Transport and the proof of the modular row use such
decompositions and short completions. All original
bounds on the number of bits touched remain valid.
In comparisons of unrestricted choices an actual
distance $d_0$ now gives a weight difference in
$d_0 P$, by charging at most $J$ per changed bit.
Consequently the last error bound before the spending
rule in Section~\ref{sec:sitefamily} can be replaced
by $d_0H^{10}m/R_*$. At the short witness used for
admission this is still less than $\xi$. Contributions
of marked pairs to the image and exchange bounds
increase by at most $J$ per affected brick, already
covered by $mX^{3300}$. Bounds on individual free
columns and on original projections of $P$ are unchanged.

To optimize on the convex hull of the normalized pair
vectors, maximize and minimize the same linear function
of a completable record independently. These two oracle
calls implement the difference because the denominator
is common. Take the symmetric convex hull with the free
columns and intersect with the zero load space as in
Section~\ref{sec:measure}. The intersection is made
within each brick, before the final convex hull.
Rational optimization and separation~\cite{GLS} apply
to each operation. In particular we have access to $P$
even if no list of load vectors was ever formed.

For $\Lambda$ compute the free kernel lattices by
integer normal forms. For each brick use one fixed
reference, and include every weight increment from
that reference obtainable at distance at most $J/2$.
These vectors have just been enumerated for the change
test. They include a short completion for each record,
so together with the free kernels they give precisely
the required lattice. For the spanning tuple of
Section~\ref{sec:phase} use the enumerated short increments
and the integral fundamental relations from free columns.
The proof of the absolute coefficient bound $10J^2$
is unchanged. There are $X^{O(r)}$ possible increments
per brick regardless of the number of distinct residual
loads.

\subsection{Computing the local bounds without listing bases}
\label{sec:mixvol}
In this implementation only, replace $I_S,\chi_S$
in the feasibility search by the following quantities.
For rank $f>0$ put $K_S=\operatorname{conv}\{\pm b_j:j\in S\}$
and
\[
 I_S=\frac{f!\vol K_S}{2^f\det\mathcal Z_S},\qquad
 \chi_S(v)=
 \frac{\vol(K_S+[-v,v])-\vol K_S}{f\vol K_S}.
\]
Here $[-v,v]$ is the line segment. At rank zero use
the previous conventions, with $K_\varnothing=\{0\}$ and
relative volume one for a single point. The following properties are
sufficient, with $s_0=\bar k$ and $F\subseteq O$:
\begin{align}
  1\le I_F\le I_O\le D,\qquad
       &\chi_F(v)\le |v|_F\le s_0\chi_F(v),\label{eq:mixedvol}\\
  |v|_F\le s_0(I_O/I_F)|v|_O
       &\quad(v\in V_F),\label{eq:mixgauge}\\
             I_F\chi_F(v)\le I_O\chi_O(v)
       &\quad\text{if }V_F=V_O .\label{eq:mixsame}
\end{align}

The crosspolytope of a column basis proves the lower
bound one. Projection onto independent original coordinates
gives the upper bound $s_0!B$ since the projected saturated
lattice has determinant at least one. More generally, for
$T$ any list of old columns completing $V_F$ to $V_O$,
let $d(T)$ be their absolute quotient determinant, in the
quotient of the saturated lattices. Taking successive
double cones over $K_O\cap V_F$ gives
\[
 I_O\ge d(T)I_F\,\frac{\vol(K_O\cap V_F)}{\vol K_F}.
\]
Use the empty list in equal rank. This proves monotonicity.
For $v$ a point of the section, normalize a supporting
form of $K_F$ to have support one and evaluation $|v|_F$
at $v$. The central section perpendicular to that form
has largest area. The cylinder bound for $K_F$ and the
two cones from $\pm v$ over its central section show
that $\vol(K_O\cap V_F)/\vol K_F\ge |v|_F/f$.
This proves \eqref{eq:mixgauge}.

The added volume for the segment is twice the length
of $v$ times the perpendicular projection volume, by
integration along lines. Equivalently it is the sum
of the facet areas times the absolute normal evaluations
at $v$, using unit normals. In particular $\chi_F$ is
a norm, and inclusion of the projections proves
\eqref{eq:mixsame}. Dilation by $1+t|v|_F$ contains
$K_F+[-tv,tv]$. Divide the volume increment by $t$
and take $t$ to zero for the upper estimate on $\chi_F$.
For the lower estimate every line parallel to $v$ meets
$K_F$ in a segment of length at most $2\|v\|_2/|v|_F$
by symmetry and convexity. Integration proves
\eqref{eq:mixedvol}.

\paragraph{Evaluation.}
Only ratios of the $I$'s are needed numerically. In
a column basis with coordinate bound two, $K_S$ is
inside a cube of radius two and contains the one-norm
unit ball. Count all grid cubes meeting it using mesh
$1/(100s_0^2 H^3)$ and linear programming. Their union
contains the body and lies in its dilation by
$1+1/(100s_0H^3)$. Multiplication by the basis index
therefore gives an upper estimate for $I_S$ within
$1+H^{-3}$, in $(s_0 H)^{O(s_0)}=D^{O(1)}$ time up
to polynomial input factors. For a ratio $\rho=I_O/I_F$
use an upper estimate $\widehat\rho$ between $\rho$
and $(1+H^{-2})\rho$, by allowing the error in the
denominator. All computed estimates can be rational.
No computation of $\chi$ is necessary.

\paragraph{The coefficient bound in an extension.}
Choose a basis $C$ of $F$ with coordinate bound two.
For an old column $u$ write $u=v+\sum t_j T_j$ with
$v\in V_F$ in an arbitrary extension. By Cramer's rule
in the quotient and the cone estimate,
$|t_j|\le \rho$ since each nonzero denominator is at
least one. Thus $|v|_O\le 1+s_0\rho$ and
$|v|_F\le s_0\rho(1+s_0\rho)$. Its coordinates in
$C$ have modulus at most twice this last bound.
Consequently we can use
\[
        K(O,F)=(2s_0+2)^4\widehat\rho^{\,2}
                      \le (2s_0+2)^5 \rho^2
\]
in all vertex, sign and truncation arguments. It is
valid for every extension. In particular the proof of
(4) works with this $K$ in place of its index ratio,
using this $C$. The maximum true ratio at termination
bounds the true ratios of all prior trials in the
weighted lemma. Enlarge the evaluation boxes to include
the new bound, for example by adding $D^{10}(1+\theta_0)$
to the maximum initial evaluation, with $\theta_0$ the
starting threshold. In the second test on $R_i$ use the
larger of the two box bounds, so every multiplier from
the first test can be restricted to that span. The nested-set and truncation proofs
then give
\[
 \theta\ge\frac{L_0}{2(2s_0+2)^5\rho^2 A},\qquad
 \|(x-w)_{O\setminus F}\|_1+|B_F(x-w)_F|_F
                         \le H^{80}\rho^6 A .
\]
Indeed the final displayed distance calculation in
Lemma~\ref{lem:siteweighted} has at most three factors
of $K$ or its upper bound, including the use of
$L_0/\theta$. The weighted conclusion uses only the
stopping test and is unchanged. The new lower bound on
$\theta$ still exceeds $X^{-1400}$ in the first
unswitched test and $X^{-16000}$ in every test, as
$\rho\le D$ and $D^{10}< X$.

\subsection{The modular test without sign enumeration}
\label{sec:mixphase}
In the notation of Section~\ref{sec:sitephase} put
$T_0=N+M$. We give a replacement for the individual
test. It only has to produce a restriction carrying the
estimates and a multiplier on the surviving set, or certify
failure. Use the same rule for which bricks are tested
and the same limits on exceptions and switches. A newly
tested untracked brick uses its prospective tracked lower
bound. Do all calculations provisionally, committing
them only on success of the character.

Use the current set $O$, with its current reference $w$
and public allowance $A_i$. In the following test write
$\sigma_j=1-2w_j$. The allowance and the second set, if
present, are updated after each removal as specified below.
\begin{enumerate}
\item Discard every unsigned type occurring at most
$4T_0$ times, removing at most $4T_0\prod_\nu(2c_\nu+1)$
bits. A type here is a column before orientation.
\item On the remaining set seek a row $q$ with
\begin{equation}\label{eq:mixedslack}
 \max_{j\in O}|q b_j|=1,\qquad
 \sum_{j\in O}(-\sigma_j q b_j)_+
                              \le H^4(A_i+T_0).
\end{equation}
Use linear programming, trying each column and sign
attaining the maximum. If successful, choose the row
as below, discard all positions where $q b_j\ne0$
and repeat from the first step. This strictly reduces
rank. At rank zero there is no such row.
\item With no such row, seek a phase multiplier as
specified below. Failure ends this individual attempt.
On success discard its errors, at most $2T_0$ positions,
and perform the usual cleanup at $w$. Use the resulting
set and multiplier.
\end{enumerate}

\paragraph{Choice of row.}
Work on the current span. Keep the signs of a successful
row weakly, imposing equality on its zero evaluations.
On this pointed cone the sum in \eqref{eq:mixedslack}
is linear. Fix the attaining evaluation to its prescribed
sign and unit modulus, dropping the other upper bounds.
Minimizing the sum has a vertex with at most the previous
value. Its zero columns have span of codimension one,
by the vertex condition. Renormalize to maximum evaluation
one, which cannot increase the sum. Let $F$ denote the
zero set. The nonzero evaluations before normalization
to maximum one can all be taken integral, using a
primitive coordinate in the quotient by $V_F$.
Their maximum is at most $I_O/I_F$ by the double-cone
bound. Thus with $\rho=I_O/I_F$,
\begin{equation}\label{eq:mixend}
              d_q(w)\le H^4\rho(A_i+T_0).
\end{equation}

\paragraph{Why the multiplier is found when required.}
Suppose an assignment $u$ on the tested brick admits
no permitted free change of phase magnitude greater
than $\delta$ with at most $N$ prescribed prohibitions.
Suppose also that it obeys the incoming public comparison
with $w$. The updates below guarantee the same comparison
on the surviving sets. Only the comparison is needed
for this argument. The discarded values of $u$ need
not equal the ones at $w$. A change confined to survivors
is still an applicable change at the original $u$.

When the third step is reached, on the survivors remove
in the proof the prohibitions and small oriented groups
at $u$, at most $T_0$ positions in all. All unsigned
types remain. If the remaining cone is not a space,
separate it by a nonnegative form positive on at least
one oriented column. Normalize the maximum absolute
evaluation over the current $O$ to one. The wrong-endpoint
sum for $u$ is at most $T_0$. Its difference at $w$
is a signed evaluation of $B_O(u-w)$, of modulus at
most $s_0 A_i$ by \eqref{eq:mixedvol}. This gives
\eqref{eq:mixedslack}, a contradiction. So the multiplicity
condition holds in the proof and \eqref{eq:phaseextend}
gives a comparison multiplier fitting all but $T_0$
positions at radius $\omega=D^8\delta$.

In each type find the center of a closed arc of radius
$\omega$ fitting the largest number of its phases.
A strict majority fits the comparison multiplier, so
every such center is within $2\omega$ of the comparison
evaluation modulo one. Search for a multiplier fitting
\emph{all} centers at radius $2\omega$. Subdivide $[0,1]$
in multiplier coordinate $\nu$ into
$\lceil100s_0 c_\nu\rceil$ equal intervals. On each
resulting box the variation on a column is at most
$1/100$, so at most one integer lift of each arc can
meet the range. Test the lifted inequalities by linear
programming. This costs $(101s_0)^{s_0}B$ boxes up to
polynomial factors. A successful fit has at most $T_0$
errors at radius $4\omega$, because each center covers
at least as many occurrences as the comparison fit.
The empty set needs no test. In the algorithm check
the stated limit of $2T_0$ errors explicitly. The same
box search with all individual phases and with the
inactivity radius works for untested inactive bricks,
where a fit without errors exists.

If a first test fails, the comparison just proved excludes
a blocked tuple at any low or switched brick. At a
previously unswitched exception repeat from the original
incoming data with the higher allowance of
Section~\ref{sec:sitephase}, discarding the provisional
changes of the first attempt. The higher allowance covers
the incoming comparison in every brick, including a high
brick. Thus all rejections have exactly the certificate
needed in Section~\ref{sec:phase}. The proof also covers
an initially untracked active brick, because restricting
the record to $w$ in the computation asks only about
free changes at the compared assignment. On success
apply the usual restriction and tracking rules, using
the indicated fixed values at known and hidden endpoints.

\subsection{Accounting for the modified updates}
\label{sec:mixbook}
We specify the bounds used in this implementation to
ensure that no loss depending on $s$ is repeated too
often. For the real step use
\[
 M_i=H^{120(a_0+1)}\widehat\alpha^6 A_i,\qquad
 M_i^+=H^{120(a^++1)}(\widehat\alpha^+)^6 A_i^+ .
\]
Use an update factor
$H^{500(a_0+1)}\widehat\alpha^{12}$ for the real
restriction including insertion, and likewise with the
appropriate dimensions and estimates on the second set
and for the subsequent cleanup. Indeed, when passing to
the surviving columns one may have to replace the factor
$\alpha$ on the load norm in Section~\ref{sec:sitecut}
by $s_0^2\alpha$, by \eqref{eq:mixgauge}. Correcting
the new coordinates still costs at most three times
a one-norm of representation plus the indicated surplus.
The new loss and distance estimates above suffice for
all insertions. For a cleanup apply (4) with the new
coefficient bound in the extension. The proof of the
two diameter estimates is otherwise identical. In
particular $2M_i\le M_i^+$ before a switch since the
public upper bound there is $X^{1301}l_i$ and even
$H^{120(\bar k+1)}(2D)^6<X$.

For an insertion of $q$ active rows the absolute convex
hull of the extended columns is contained in the old
body times $[-1,1]^q$. The new saturated lattice is the
old one times $\mathbb Z^q$ by the new units. Therefore
$I$ increases by at most $s_0^q$, from the factorial
in its definition. This also applies to the second set
with the inactive rows omitted.

For a modular test apply updates separately to each
removal, treating the final cleanup as a single signed
removal with its small groups. There are at most
$2s_0+4$ removals per individual attempt. At a loss
of rank $a_0\ge1$ in a current set $S$, use
$H^{100a_0}\widehat\rho_S^{\,6}$, where the ratio
uses the actual restricted subset $S'$ of $S$.
At equal rank use
\[
               A'\ =\ \widehat\rho_S(A+X^{140})
\]
with $A$ the corresponding current allowance. To verify
this, each explicit deletion has size at most $X^{130}$.
For a row deletion use \eqref{eq:mixend} on the public
set, with $A_i\ge X^{300}$ after prospective tracking.
On the second set the number of wrong endpoints is at
most the same total, hence at most $A_i^+$ since
$\rho\le D$ and the two bounds are separated before
a switch. In the cleanup the wrong endpoints of the
separating form at $w$ are confined to the small groups.
At a rank drop, (4) with the extension bound therefore
suffices. More explicitly its input load norm is at
most $s_0 A$, its multiplier is at most
$8s_0(2s_0+2)^5\rho_S^2$, and the public endpoint
charge in \eqref{eq:mixend} contributes at most one
additional factor $\rho_S$ when $S=O$. Transfer bits
from the complement of the second set to the record
only once. When rank stays equal the sign row vanishes
on the entire set in question. Only explicit deletions
remain there. Use \eqref{eq:mixsame} and subtract their
columns in the old norm, paying also their number in
the record distance. This proves the equal-rank rule.
For a comparison with an arbitrary surviving ordinary
choice, its endpoint agrees with $w$ on all the
discarded bits of the attempt. Thus the same sign
costs apply throughout. These estimates also prove
the provisional comparison with $u$ used above.

The product of true decreasing ratios in each chain
is at most $D^2$, including the insertions. Rounding
them upwards costs at most a factor two in this product,
since $\big(1+H^{-2}\big)^{(5r+1)H(2s_0+4)+10r}<2$
by the choices of $D,H$ and $s_0$. The total multiplier
in each chain is at most
$H^{500(s_0+10r)}(2D^2)^{12}<D^{1000}$.
The accumulated additive terms before multiplication
are less than $X^{200}$ and occur only on tracked
bricks. A switch may use the same restart as before.
Thus all numerical limits in Section~\ref{sec:sitedata}
hold, including $D^{20000}$ for untracked diameter.
The length budget and the row budget used in the proof
are justified by the same prefix argument.

All modifications have local oracle cost or smaller.
The definition by record tests uses one system with
$O(r)$ additional rows at a time, independently of
the number of previous oracle calls. In particular
the constants in the integer objective for the omitted
quotients are created anew from the stored inequalities.
They need not be incorporated into the geometric price
or center. The old-weight differences used in a test
have coefficients bounded in terms of $X$ and earlier
rounded weight variables, and its rational price and
multiplier are stored once at birth. Hamming tests
and free coefficients do not involve earlier prices.
The bit bounds at the end of Section~\ref{sec:sitecount}
therefore still apply. The optimization on $P$ uses
polytopes in $O(k)$ dimensions with vertices of bounded
bit length by their integral generators, the fixed
denominators for pairs and the zero-load section. The
number of successive optimization and separation
reductions in any query is bounded by an absolute
constant. The global search uses $X^{O(r)}$ nodes and
trials up to polynomial factors. This proves
Theorem~\ref{th:mix}.

\subsection{Objective coefficients of bounded bit length}
\label{sec:mixcost}
There is a direct consequence for linear objectives which
does not require changing either price search.

\begin{corollary}\label{cor:mixcost}
Suppose that, after multiplication of the objective by
a common positive scalar, all coefficients are integers of
absolute value less than $D^{C_0 r}$ for a fixed constant
$C_0$. Linear optimization on the same finite boxes takes
the time in \eqref{eq:mix} with constants allowed to depend
on $C_0$. At $r=s=k$ and common cap $\Delta$, this includes
objectives with $O(k^2\log(2k\Delta))$ bits per coefficient
after scaling. In the latter case the few-row theorem (F$_{\rm lin}$) is
unnecessary.
\end{corollary}
\begin{proof}
Test an integral objective threshold by adding an equality
with a nonnegative integral slack. The sum of the absolute
threshold and a box bound on the absolute objective gives
a finite upper bound on the slack. Use \eqref{eq:digits}
on this row with base $D$, including the slack among the
variables. Place the slack and the carries in a new brick
with no local requirements. All digit equations are linking
equations. This uses $O(r)$ additional linking rows, cap
at most $D$, and no increase of the local cap product.
The new value of $\log D$ is at most a constant times its
old value by its definition. Thus the elementary version
suffices if the new linking count is at least $s$.
Otherwise the second version gives \eqref{eq:mix}.
Binary search over the box range needs only polynomially
many tests in the encoding length and the final one gives
a witness. Common integer factors can be removed after
clearing denominators.
\end{proof}

\clearpage
\subsection*{What changes when costs are present?}
A feasible point certifies success in the preceding search. In optimization the proof must preserve at least one optimum. A node may contain many cheap fractional combinations and no equally cheap integral solution. Therefore the cost is used to order and compare assignments, while the site count still uses only the horizontal coordinates.
\begin{center}\small
\begin{tabular}{@{}p{.18\linewidth}p{.76\linewidth}@{}}
\toprule
Sections&Question to be proved before proceeding\\\midrule
16--18&Which cost scales can affect the trial? Which parts of a cost are shared throughout a bin?\\
19--20&What is the error at a brick missing from the list? Can the substitutions on listed bricks be made simultaneously?\\
21&After adding the rows, does each earlier cost restriction still hold on a continuation carrying an optimum?\\
22&What is the total number of calls over all scales, including failed calls? A bound for a single scale alone is insufficient.\\
23--24&If no child carries the optimum, which finite calculation recovers its value and a witness?\\
25&Which estimates change when a product of local caps replaces the common cap?\\
\bottomrule
\end{tabular}
\end{center}
For example, give the two feasible assignments of Section~13 costs $1$ and $0$ by charging only $x_{11}$. Fixing $x_{11}=1$ preserves feasibility and loses the optimum. This is why the optimization argument must specify which choices survive or recover a solution before discarding them.
\clearpage

\section{Linear optimization at arbitrary precision}
\label{sec:optstart}
We give a version of the search of Theorem~\ref{th:sites}
with a vertical coordinate for cost. We compare objective
scales at a common projected total, order substitutions in
each local column class, and set aside gains before rounding.
A separate recursive call for each cost scale at each level
would introduce an exponent depending on $r$ on the encoding
length.

\begin{theorem}\label{th:opt}
With arbitrary rational linear costs and arbitrary finite
bounds, an optimum or a proof of infeasibility can be found
in
\[
                         (2k\Delta)^{O(k^2)} |I|^{O(1)}
\]
deterministic bit operations, including the cost encoding
in $|I|$.
\end{theorem}

All previous constructions used below are those of
Theorem~\ref{th:sites} unless explicitly modified. Write
$\pi$ for the original linking coordinates, $T$ for the
current projection, $a$ for all weight coordinates and
$P_h=TP$. The projected totals will also be called horizontal.
The new cost $c$ is excluded from $P,\Lambda,\Psi$ and
from the count of sites. We use $c$ as a genuine additional
coordinate when computing the lower convex envelope of
cost on the ordinary product $U$. The proof product is
denoted by $V$. We minimize throughout.

\paragraph{Sizes.}
Keep $\bar k,D,J,X,H,G,g,M,\delta,\epsilon$ of the feasibility
search. Use
\[
\begin{gathered}
 m=X^{10^{12}},\quad R_*=mX^{10^9},\quad
 N=X^{20000},\quad \xi=X^{-10^6},\quad Z=X^{10^7},
 \qquad Y=X^{10^{16}},\\
 \rho_*=N_h=X^{10^{10}},\qquad
 \eta_0=X^{-4\cdot 10^8},\quad
 \eta_1=X^{-3\cdot 10^8},\quad
 \eta_2=X^{-2\cdot 10^8},\quad
 \eta_3=X^{-10^8}.
\end{gathered}
\]
The grouping factors $v_a,b_a,B_a,\lambda_a$ and $U_0$
are as in \eqref{eq:siteres} with this $m$. In particular
$H^{10^5}\le v_a\le X^{2000}$,
$1\le\lambda_a\le X^{200000}$. Write
$\omega=X^{1000}$ and $W=X^{5000}$. In this part $\xi$
continues to denote a small positive scalar.

Use the optimization version of the binary reduction of
Section~\ref{sec:framework} and the integral perturbation
specified in the recovery argument below. All later unit
positions have cost zero. Follow an optimum $x$ in the proof.
In all record mergers take a least-cost admissible
representative at equal remaining load and weight.
A replacement of $x$ cannot improve its cost since it
preserves the original constraints. Thus its cost is
unchanged. A reference needed at a merger can also be kept,
as specified below.

\paragraph{Pins and two sorts of public lists.}
In addition to records we allow the proof to pin at $x$ up
to $X^{1000}$ positions in total on a path. When pinning in
a brick mark it and also fix its record at $x$, counting
the record as a position. Marked records and these proof
pins persist. Transfers and images include all pins, using
the same prescription exchange as for records. Extra bits
prescribed by pins add at most $G X^{1000}$ to the total
transfer length.

There is a distinction between tracking a brick as in
Section~\ref{sec:sitedata} and merely putting it on a
list to compare prices. To avoid ambiguity we refer to
the former operation as \emph{fixing} the brick. A fixed
brick is marked and its ordinary record is a singleton,
permanently. Its numerical allowance is $l_i\ge\xi$.
For other bricks put $l_i=\xi$. The sum bound
\eqref{eq:sitel} applies to fixed bricks.
The second list is called the comparison list.
It is permanent, contains every fixed brick, and has
size at most $mX^{6\cdot10^8}$. Entry on this list by
itself neither fixes a brick nor raises $l_i$.

Declare high every brick with a pin, and every brick where
the gap at a required price, measured at its installation
before any new restriction but with the supporting pins,
exceeds $\eta_0$. The normalized total gap will be at most
$X^{210000}$ at each step. The number of high bricks over
the search path is therefore at most $N_h$. These
declarations, known only in the proof, persist and all
high bricks are marked. The marks are just the high and
fixed bricks. A brick not high is low.

\paragraph{Numerical bounds for records.}
Keep \eqref{eq:sitelow} and \eqref{eq:sitehigh}, including
their assertions for every endpoint in the indicated
products. On a fixed brick replace $X^{300},X^{301}$ by
$X^{30000},X^{30001}$ respectively. On the second set
replace $X^{3000},X^{3001}$ by
$X^{2\cdot10^6},X^{2\cdot10^6+1}$, and in the switched
upper bound replace $X^{3010}$ by $X^{2\cdot10^6+10}$.
We may restart the second set at the entire current free
set in certain bricks outside the comparison list. The
new bound at a restart is its baseline. This operation
will be proved directly. Use
\[
 \sum_{\text{marks}} e(x_i,w_i)
                    \le mX^{3\cdot10^6-100}
\]
in place of \eqref{eq:sitelength}. In fact fixed bricks
charge their weighted sum of allowances, with the largest
multiplier at most $X^{2\cdot10^6+10}$, apart from additive
terms from the high or switched bricks. There are at most
$(1+H^2)N_h$ of the latter and their extra cost is at most
$(1+H^2)N_h X^{2\cdot10^6+10}(Z\rho_*+1)\ll m$.
Thus every comparison of images, including all replacements
between two stages, can use length $mX^{3\cdot10^6}$.
We verify all increases of $l_i$ below. In particular
these lengths are much smaller than both $R_*$ and $mZ$.

\paragraph{Modular tests.}
Use Section~\ref{sec:sitephase} with the new constants.
The bound $X^{160}$ on an additive term becomes
$X^{21000}$, with their sum per brick over all batches
less than $X^{22000}$. A switch costs at most an additional
$\rho_*$ of allowance. Use the same tests including on
bricks with pins. A tuple of the pinned product can be
viewed in the product without those pins, and the pins
can be included in the prohibited positions. All reserve
applications here prohibit fewer than $N/4$ further positions.
For the proof of the active count, bricks with pins are
already among the at most $N_h$ nonfixed marks. The
rejection comparisons therefore apply as before. On a
success the fixed pins stay at $x$ when still free.
The number of newly fixed bricks per batch is at most
$H(N_h+N)$ and the number of switches is at most $HN_h$.
All their allowance increases together over $20r+10$
batches are less than $m/100$. We can use $H^2 N_h$
for the total number of switches.

\subsection{Obtaining a wide translate}\label{sec:optwide}
An auxiliary operation produces a large translate in the
ordinary product or pays for descent. Start at the reference
with the multiplicity condition. At that reference the
convex hull of the increments of admissible single changes
of length at most $J$, together with their negatives, contains
$X^{-1/10}P$. Here is a verification. The short differences
to completed records from this reference can be included
directly. A fundamental integral free relation of length at
most $G$ is, after orientation, a signed sum of at most
$10(G+1)^3$ applicable minimal changes. Indeed for each
negative unit add a nonnegative minimal relation through
its position. The resulting nonnegative relation has length
at most $(G+1)G$ and splits into minimal relations. Any
one of them can be made with distinct copies of the signed
types. Correct each substituted copy by the difference
of two applicable changes through the two respective copies,
as in \eqref{eq:phaseextend}. The spanning estimate $10J^2$
of Section~\ref{sec:measure} proves the assertion.

Run $\lfloor mX^{-3\cdot10^7}\rfloor$ rounds. List all
possible short increments at the reference by the table
of Section~\ref{sec:phase}, retaining witnesses. In each
round choose a spanning tuple of these increments with
coordinate bound two. Fix all bricks used by these changes
at their reference record, prescribe their changed free
positions at the reference and clean up there. In the
proof prescribe their actual values at $x$. Merge the
prescribed positions into the record. At each subsequent
round only free positions can be used in such a brick.
The reference stays fixed. If the dimension vanishes the
operation can stop.

These fixings satisfy the two bounds by (4) and the
determinant estimate of Section~\ref{sec:sitecut}. More
explicitly, at most $6rJ$ positions are explicitly removed
at a round. A cleanup following this operation has at most
$M$ additional exceptional positions. At a rank loss use
the modular rank-loss update, multiplying index ratios on
each of the two sets. At equal rank in that set, no other
positions from it go into the record. Use the equal-rank
update with additive term $X^{21000}$. To allow arbitrarily
many rounds in a brick, increase $l_i$ there by $\xi$ each
time it is touched, including the initial cost of fixing
if applicable. The sum of increases is at most
$12r\lfloor mX^{-3\cdot10^7}\rfloor \xi$ per operation.
For the accumulated additive terms one may bound the
incoming baseline plus all these terms by twice the
baseline at the final $l_i$, before applying the telescoping
multiplicative factors. This follows from
$X^{21000}<X^{30000}$ and
$X^{21000}<X^{2\cdot10^6}\xi$. The calculation of
Section~\ref{sec:sitedata} then applies, independently
after each restart.

\paragraph{The descent test.}
For a comparison with an earlier body and lattice, accept
a dimension drop or a decrease in $\Psi$ by a factor $X$,
using a test accepting all decreases by $X^3$ and only
decreases by at least $X$. To implement this, in equal
dimension take a spanning tuple in each body with coordinate
bound two. The volume of its crosspolytope estimates the
volume within a factor $2^d d!<X^{1/10}$. Test for a
decrease by $X^2$ on the estimates. When comparing across
a modular batch, the retention of a row always gives descent,
even if the dimension did not drop. Otherwise on failure
the final body $P_1$ and lattice $\Lambda_1$ satisfy
\begin{equation}\label{eq:optstable}
       P\subseteq X^4 P_1,\qquad
                    [\Lambda:\Lambda_1]\le X^3 .
\end{equation}
The volume ratio and the index are separately at most
$X^3$. For the inclusion, substitute an arbitrary point
of $P$ for one column of a spanning tuple of $P_1$
and bound the resulting crosspolytope by the old volume.
This bounds each coordinate and hence the one-norm.

If the test fails after the rounds, their choices in the
ordinary product at their start have convex hull containing
a translate of $(mX^{-4\cdot10^7})P$ measured in the
\emph{comparison} body. Indeed in each round the convex hull
of zero and the tuple contains a translate of
$X^{-1} P_1$, using the simplex and the spanning estimate.
Choices from different rounds have disjoint supports,
including the record position, and they combine independently.
Erase later prescriptions when using these choices.
The same assertion holds near any ordinary tuple at the
start of the rounds. First force the values of the
reference on the union of the supports by short exchange,
prescribing also the record in every touched brick.
All choices of all rounds then apply. The distance from
the given tuple is at most $mX^{-2\cdot10^7}$, and at most
that many bricks are touched. This proof works also if
a further restriction occurs before the final test.

At the start of a positive-dimensional node, after the
modular batch and choice of center, run this operation
without a price. On descent follow this single child with
its fixings, and run a batch and propagate centers there.
If there is no descent undo the operation. When testing a
price proposal we will instead use the operation just
after its restrictions, comparing to the parent before
the price. These are separate tentative calculations
with the same parent data.

\section{Caps at different objective scales}
\label{sec:optcaps}
At a real step put $e=\dim P_h>0$. Use the current and
inherited centers and boxes of Section~\ref{sec:sitegroup}.
Take the convex hull of all pairs $(Ta(y),c(y))$,
$y\in U$, and write $f(z)$ for its minimum cost above
$z$. A function of horizontal total and cost will also
be evaluated at horizontal points by using $f$. All
installed prices have positive coefficients of cost.
Their sublevel tests therefore amount to simultaneous
constraints on the same pair. In particular write $\mathcal W$
for the projection of the pairs satisfying the box constraints
and the inherited inequalities $F_i\le B_i/4$. The prices
$F_i$ defined below are affine functions of the pair at
their birth, pulled back to the current pair. The margin
conditions at all images of $x$ use $F_i\le B_i/8$ and
half boxes. The projection of a child window is in its
parent window, even if a least-cost representative has
replaced a setting. A site is as before a point of the
projected affine lattice in $\mathcal W$.

For a horizontal row $p$ use the priced cost
$d_p=c-pTa$ and ordinary loss
\[
           D_p=d_p-\min_U d_p,\qquad
           G_V(p)=1/16+d_p(x)-\min_V d_p .
\]
A hidden cost uses actual bits and price increments,
so the loss does not require the absolute labels of
marked records. The difference of $G_V$ and the function
\[
             \sigma(p)=\max_{y\in U}\{p(Ta(y)-b_0)-c(y)\}
\]
is $2R_*$-Lipschitz in $h_{P_h}$ by the proof of
\eqref{eq:Lip}. Each exchange preserves also the sum of
the costs. Similarly there is an image of $x$ with
$D_p$ at most $G_V(p)-1/16$, by exchanging with an
ordinary minimizer at $p$.

\subsection{The trial needed in the proof}
Given a row $p_*$ in the proof, take the \emph{least}
dyadic $h$ satisfying
\begin{equation}\label{eq:optscale}
 \begin{split}
   G_V(p_*)&\le\omega h,\\
   \{z\in\mathcal W:D_{p_*}(z)\le R_*h\}
       &\text{ contains a translate of }
                              mX^{-5\cdot10^7} P_h .
 \end{split}
\end{equation}
This applies also with the allowed supporting pins.
The unpriced rounds without descent show existence for
large $h$ by taking the translate near an image.
The short movements remain within all inherited tests
by the persistence proof below.

Use the following finite range of prices in the proof.
For the first reference use the zero price at scale
$\sigma_0=(2+2N_0\max_j |c_j|)/R_*$. At an installation
let $\zeta$ be the earliest preceding required fine
price of smallest scale $\sigma$, including that initial
reference. Pull prices back to the current horizontal
span. Only $p_*$ with
\begin{equation}\label{eq:optnear}
           h_{P_h}(p_*-\zeta)\le 2R_*\sigma/W
\end{equation}
will be used. The recovery proof verifies that this
suffices. For each dyadic scale in the range we construct
fine prices, including a $p$ with
\begin{equation}\label{eq:optfine}
 h_{P_h}(p-p_*)\le h/R_*^2,\qquad
 \sigma(p)\le\sigma(p_*),\qquad G_V(p)\le2\omega h .
\end{equation}
Here $\sigma(p)$ denotes the function, distinct from
the scalar $\sigma$. The third inequality follows from
the first two.

To construct the list, work in a spanning tuple of
$P_h$ with absolute coordinate bound two. Mesh the
current box at spacing $m X^{-5\cdot10^7}/(10e)$.
Some grid point lies in the translate in
\eqref{eq:optscale} with half its radius still
available. At each feasible grid point take an LP
supporting slope of $f$. At the indicated grid point,
nonnegativity of $D_{p_*}$ and evaluation on both sides
give a dual distance between the slope and $p_*$
of at most $2R_*h X^{5\cdot10^7}/m$. Tile a dual
cube of twice this coordinate radius around each
slope by boxes of side at most $h/(4e R_*^2)$.
Minimize $\sigma(p)$ by LP in each box. This gives
\eqref{eq:optfine} in the box containing $p_*$.
Both lists have size $X^{O(r)}$ per scale.

For an explicit range use
\[
       (32\omega)^{-1}\le h\le
            R_*^5(1+N_0)^3(1+\max_j |c_j|).
\]
Indeed when a previous price becomes the new reference
its scale is at most $\sigma_0$. Its distance to the
preceding reference is at most $3R_*\sigma_0$ by
\eqref{eq:optnear}--\eqref{eq:optfine}. Norms cannot
increase on pullback. Every change of total on either
product is bounded by the number of current bits in
the norm of $P_h$ by elementary decomposition. Only
the original cost contributes to the vertical range.
The number of auxiliary bits per brick over a path is
below $R_*^2$ by the allowances and count equations
below. Empty original bricks are dropped. These facts
give the displayed upper bound, including dyadic rounding,
and the lower bound follows from the positive floor.
The length of the list of scales can be polynomial in
the input. The cost of this list will be paid once per
node, outside the count of children.

\paragraph{First successful resolution.}
For a fine trial at its scale use the loss $Q=\beta D_p$
with $\beta=\lambda_a/h$ and all resolutions of
\eqref{eq:siteres}. At the required fine trial
\[
                     \beta(G_V(p)-1/16)\le X^{210000}.
\]
It has a matching image $\widehat z$ of $x$ with
$Q(\widehat z)\le X^{210000}$. Use the same counts
$n_a,n_a^+$ of sites and the first success
\eqref{eq:sitesuccess}, before testing any other
requirements. The nesting and existence proof is
unchanged. For that resolution form
\[
                 K_Q=\{z\in\mathcal W:Q(z)\le b_a\}.
\]
Require a point $w_*$ passing at half these bounds and
all old margins and a translate of
\begin{equation}\label{eq:optinner}
                          m X^{-2\cdot10^9}P_h
\end{equation}
in the cap. One can instead test the latter sufficient
thickness by computing coordinate bounds on $P_h$ in
a spanning tuple of $K_Q-K_Q$, accepting every cap
containing the translate and guaranteeing a translate
with radius divided by $100(e+1)^2$. Indeed for the
matrix $D_Q$ of such a tuple the translate implies a
bound $1/(m X^{-2\cdot10^9})$ on the coordinates of
$P_h$, and the average-of-endpoints box gives the
converse with the stated loss. For the required trial,
the matching image gives the margins. The translate
of \eqref{eq:optscale} has $D_p\le2R_* h$ throughout,
by \eqref{eq:optfine} and the current box. Contract it
towards the matching image by $b_a/(4\lambda_a R_*)$.
This proves the required thickness.

For the last calculation the contracted radius is at least
\[
 m X^{-5\cdot10^7}\frac{mX^{-40000}}{4X^{200000}R_*}
     =\tfrac14 mX^{-1050240000}>mX^{-2\cdot10^9}.
\]
The bound uses $R_*/m=X^{10^9}$. It precedes the comparison with the next smaller dyadic scale.
Take the same inner boxes as at \eqref{eq:siteinner}
and require the same count $(100e)^{-3e}n_a$. It holds
for a required trial by \eqref{eq:optinner} and the
fundamental-region proof there. Group across all scales
at the same resolution and dyadic count by a common
inner site $v$, as in Section~\ref{sec:sitecount}.
For each member $Q$ one has
\begin{equation}\label{eq:optin}
               v+(K_Q-K_Q)/(8e)\subseteq K_Q .
\end{equation}

\subsection{A common supporting slope and a common range}
At $v$ take an LP supporting slope $\lambda$ of $f$.
Write $D_j=D_\lambda$ for the current installation $j$,
so $D_j(v)=0$. Write $b=b_a$, $B=B_a$. On the cap
of a member $Q_i=\beta_i D_{p_i}$,
\[
  Q_i(v+u)\ge Q_i(v)+\beta_i(\lambda-p_i)u .
\]
Use \eqref{eq:optin} in both directions together with
\eqref{eq:optinner} to obtain
\begin{equation}\label{eq:optslope}
         \beta_i h_{P_h}(\lambda-p_i)\le X^{3\cdot10^9}.
\end{equation}

We need comparable widths in all directions within a group.
For each $\beta_i$ consider
\[
  Z_i=\{u:v\pm u\in\mathcal W,\
       \beta_i(f(v+u)+f(v-u)-2f(v))\le2b\}.
\]
These symmetric convex sets grow in order of decreasing
$\beta_i$. Each contains $(K_{Q_i}-v)/(8e)$ by
\eqref{eq:optin} and nonnegativity. On $v\pm Z_i$ both
values of $Q_i$ are at most $4b$. Contract towards
$w_*$ of that trial by $1/8$ to obtain a translate
of $Z_i/8$ in $K_{Q_i}$. Group consecutive sets,
taking a spanning tuple of the first with coordinate
bound two. Start a new group when a coordinate first
exceeds $20(e+1)$. Then a copy of the old set scaled
by $1-1/(2e)$ and translated towards the new point
by the remaining fraction misses the old set in
that coordinate. Its volume is at least half the
old volume. The inner and outer radii in
\eqref{eq:optinner} and the current box therefore
give $O(1+e\log X)$ groups. Within a group the widths
of any two caps differ in each direction by a factor
at most $10^5(e+1)^4$, by the two inclusions for $Z_i$.

Use a member $*$ of least $\beta$ and form
\[
             H_i=Q_i-Q_*-(\beta_i-\beta_*)D_j .
\]
These are affine functions of horizontal totals. On
$K_{Q_i}$ one has $H_i\le b$, and at $v$ one has
$|H_i(v)|\le b$. By \eqref{eq:optin} their absolute
values on their own caps are at most $(16e+1)b$.
Width comparison through $v$ bounds all of them on
all the caps of the group by $H^7 b$. Take a spanning
tuple of these functions with coordinate bound two,
denoted $G_{jt}$, and bin the coefficients with mesh
$H^{-400}$. In each bin choose a member $0$ of least
$\beta$. For every member of that bin,
\begin{equation}\label{eq:optbin}
   Q_p=Q_0+\nu_p D_j+\sum_t\theta_{jt}G_{jt},
    \qquad \nu_p=\beta_p-\beta_0\ge0,\quad
                       |\theta_{jt}|\le H^{-400}.
\end{equation}
Distinct positive values of $\nu_p$ increase at least
twofold, since the $\beta$'s use a common resolution
and dyadic scales.

\section{Known and unknown costs in one bin}
\label{sec:optfamily}
Let $b_j=b_a,B_j=B_a$ refer to the current step. Earlier
subscripts on $F_i,b_i,B_i$ refer to installed steps.
Set $\gamma_{ji}=b_j/B_i$ for $i<j$, $\gamma_{jj}=1$.
Apply the dual calculation of \eqref{eq:sitedual} to
$K_{Q_0}$ and each sign of $G_{jt}$. It applies to the
joint hull of horizontal totals and cost, with all
old prices evaluated linearly in these variables.
It gives bounds on the entire current joint hull
\[
  \pm G_{jt}(y)\le
      H^{12}\Big(Q_0(y)+\sum_{i<j}\gamma_{ji}F_i(y)+b_j\Big)
                       +g_{jt}^{\pm}(y-w_*),
       \qquad h_{P_h}(g_{jt}^{\pm})\le H^{12}b_j/R_* .
\]
The center terms act only on horizontal totals. The
slacks are at least $b_j/2$ and $B_i/8$ for the price
tests. The objective bound is now $H^7 b_j$.
As before set
\[
 C^0_{jt}(y)=(g_{jt}^++g_{jt}^-)(y-w_*)/2,\qquad
 G'_{jt}(y)=G_{jt}(y)-(g_{jt}^+-g_{jt}^-)(y-w_*)/2 .
\]
For a scalar $\nu\ge0$ use
\begin{align}
  R_j^0 & =Q_0+\sum_{i<j}\gamma_{ji}F_i+b_j,\nonumber\\
  F_j^0 & =R_j^0+H^{-30}\sum_t C^0_{jt},\qquad
  F_j(\nu)=F_j^0+\nu D_j .
                    \label{eq:optstored}
\end{align}
The installed test will be $F_j=F_j(\nu_q)$ for the
retained member $q$. On the whole ordinary product
\begin{equation}\label{eq:optpos}
 F_j^0\ge (1-H^{-15})R_j^0+H^{-30}\sum_t|G'_{jt}|.
\end{equation}
This follows by summing the dual bounds just as in
\eqref{eq:sitepos}. Each earlier inequality holds on
projection. The center correction on the current box
has absolute value at most $b_j$.
For any $p$ in the bin and $0\le \nu\le\nu_p$,
a pair in the window with $Q_p\le b_j$ satisfies
\[
                F_j(\nu)\le H^3 b_j .
\]
To see this use \eqref{eq:optbin},
the bound $H^7 b_j$ on the $G_{jt}$ on the cap of $p$,
and nonnegativity of $D_j$. In particular this applies
to a matching image for a required $p$.
Conversely in the old window $F_j(\nu_q)\le B_j/4$
implies $Q_q\le B_j$, by \eqref{eq:optbin},
\eqref{eq:optpos} and the bound on the center terms.

\paragraph{The anchor.}
Obtain an ordinary point $w$ minimizing $D_j$ with
horizontal total in $v+6rP_h$. Take an optimal vertex
for the cost in the slice of the product of joint brick
hulls over $v$, keeping all bit and label coordinates
in these hulls. Its smallest face in the product has
dimension at most $e$, by two-sided perturbation.
For any two supported choices in each brick the
independent elementary changes of their difference
belong to the face translation space, by complementary
exchange and the midpoint property. They are linearly
independent on their disjoint actual bit supports.
Thus the sum over bricks of the maximum numbers of
changes between two supported choices is at most $e$.
Take one such supported choice in each brick.
Since all supported choices minimize the adjusted
cost at $\lambda$, this gives $w$ as required.
In particular $D_j(w)=0$, and $w$ minimizes $D_j$
in every brick individually.
For all members of the group
\begin{equation}\label{eq:optanchor}
 Q_p(w)\le b_j+6r X^{3\cdot10^9}\le2b_j,\qquad
 F_i(w)\le B_i \quad(i<j).
\end{equation}
For $Q_p$ use \eqref{eq:optslope} and equality for the
slope $\lambda$ on the support. For the earlier prices
use the short increment bounds proved below on each
of these elementary changes and the window bound at $v$.
In particular $F_j(\nu)(w)\le H^3 b_j$ for every $\nu$.

\paragraph{Rows available to the calculation.}
Use the following family at $\nu=0$, with $F_j^0$ as
first member:
\begin{equation}\label{eq:optrows}
  F_j^0,\qquad
  F_j^0\pm H^{-50}\gamma_{ji}G'_{it}\quad(i\le j),\qquad
  F_j^0\pm(Q_0-F_j^0)/2 .
\end{equation}
Only the entries present are used. Denote the rows
by $d^l(0)$ and add $\nu D_j$ to each to obtain
$d^l(\nu)$. Their mean is $F_j(\nu)$.
Their number $n$ satisfies $n\le H/1000$.
Every initial member lies between $R_j^0/4$ and $2F_j^0$
by \eqref{eq:optpos} at birth and on pullback. The
rows in \eqref{eq:optrows} are affine functions of
the joint total, rather than additional constraints.
Only their increments matter in individual bricks.

\paragraph{Rows used in the proof.}
Follow a required member $p$ at each step. The actual
retained $q$ will satisfy $\nu_q\le\nu_p$. Write
\[
 \mathcal T_j=Q_p,\qquad
 Y_j=F_j^0+\nu_pD_j,\qquad
 C_j=\mathcal T_j-(\nu_p-\nu_q)D_j
                           +\sum_{i<j}\gamma_{ji}C_i .
\]
Only increments are used for $C_j$. Since every
$\sum_{i<j}\gamma_{ji}<H^{-1000}$, the expansion
\eqref{eq:siteexp} gives on increments
\begin{equation}\label{eq:optmix}
 C_j=\sum_l\alpha_l d^l(\nu_q)+h_j,\qquad
 \alpha_l\ge1/(2n),\quad \sum_l\alpha_l=1,\quad
 h_{P_h}(h_j)\le H^{20} m/R_* .
\end{equation}
Indeed after subtracting $F_j(\nu_q)$ the recursion
has just the errors $\sum_t\theta_{jt}G_{jt}$
and the small center rows at each birth. The
coefficient for step $i$ is $1$ at $i=j$ and at
most $2\gamma_{ji}$ for $i<j$. Adjust the equal
coefficients of the pairs in \eqref{eq:optrows}
by opposite amounts at most $H^{-350}$.
On a free kernel in any brick, $h_j$ is represented
modulo a local row with maximum coefficient at most
$H^{20}m/(JR_*)$, as in Section~\ref{sec:sitefamily}.
This remains true on every subset. We use linear
extensions of horizontal rows as there. Notice that
\eqref{eq:optmix} does not yet give a gap estimate
at $x$. This is what the two comparisons below supply.

\subsection{Local payment for past comparisons}
\label{sec:optdebit}
In a brick at installation $j$ write $O$ for its free
positions and $\sigma_t=1-2w_t$ for the orientation of
a bit. Use a brick subscript $u$ on allowances. For any
affine price $D$, its local loss at an ordinary choice
is the excess over the minimum on the entire corresponding
ordinary brick. When $D$ is an earlier price $F_i$, let
$\ell_i(y)$ denote this local loss on the ordinary
\emph{parent at its birth}, evaluated at the projection
of the current $y$. In particular
$\sum_u\ell_i(w_u)\le F_i(w)\le B_i$. Write $\ell(d,w)$
for local loss in the present ordinary parent.

Here are the computable allowances $a_{ju}$ before imposing
a floor. Put $S=\sum_{i<j}\gamma_{ji}F_i$, and set
\begin{equation}\label{eq:optallow}
 a_{ju}=H^{10}\left[
 \sum_l\big(\ell(d^l(0),w)+\ell(d^l(0)-S/8,w)\big)
       +\sum_{i<j}\gamma_{ji}
                      \big(\ell_i(w)+a_{iu}\big)\right] .
\end{equation}
They are known before choosing the retained scalar. Since
the two kinds of rows inside the sum are nonnegative on
the ordinary product, \eqref{eq:optanchor} and induction
give
\begin{equation}\label{eq:optasum}
                        \sum_u a_{ju}\le H^{20}b_j .
\end{equation}
Indeed $\sum_{i<j}\gamma_{ji}B_i\le5rb_j$ and
$\sum_{i<j}\gamma_{ji}b_i\le H^{-1000}b_j$.
Raise the allowance $l_u$ to at least $a_{ju}$,
fixing a brick newly exceeding $\xi$. It suffices to
round an increased $l_u$ up to a multiple of $\xi$.
The total increase in the sum over fixed bricks at this
step is at most $3H^{20}b_j$. Enter each brick with
$a_{ju}>\eta_0$ on the comparison list, as well as all
fixed bricks. These operations fit \eqref{eq:sitel}
and the list budget since $b_j\le m H^{-10^5}$.
As before the actual fixing of the enlarged record to
the new reference takes place only after the current tests.
The raw allowances may either be used exactly or rounded
up on their positive increments with a relative factor
at most two. We discuss bit lengths below.

\paragraph{A common multiplier calculation.}
We describe by induction a nonnegative vector $E_i$
on the free positions surviving each installation $i$.
Restrict it to current positions, assigning zero to
positions born later. Its defining property for current
ordinary choices $y,z$ in the given brick is
\begin{equation}\label{eq:optpast}
 \sum_t E_i(t)|y_t-z_t|
       \le H^{40}\big(\ell_i(y)+\ell_i(z)+a_{iu}
                                             +v_{a(i)}\xi\big).
\end{equation}
The last term here is paid individually, outside the
aggregate bound \eqref{eq:optasum}. At a new step put
\[
        L_t=\sum_{i<j}\gamma_{ji} E_i(t),\qquad
                   \Omega(y)=H^{-60}\sum_{t\in O} L_t|y_t-w_t| .
\]
This is a linear form up to its constant on the binary
box, with the displayed orientation. For each member
$d^l(0)$ compute a multiplier at $w_O$ for the row
$d^l(0)-\Omega$ with the current record fixed.
Its loss on this free box at the given load is at most
$l_u/H^8$. In fact by \eqref{eq:optpast}, using
$\ell_i(y)=\ell_i(w)+F_i[y-w]$, we have
\[
 \Omega(y)\le H^{-20}\sum_{i<j}\gamma_{ji}
             (2\ell_i(w)+F_i[y-w]+a_{iu}+v_{a(i)}\xi).
\]
To see the dependence on the current allowance, put $a=a_{ju}$
and $d=d^l(0)$. For every such $y$,
\[
 (d-\Omega)[w-y]\le
 (d-H^{-20}S)[w-y]+H^{-20}(2a/H^{10}+H^{-1000}\xi).
\]
Here we used $\sum_{i<j}\gamma_{ji}v_{a(i)}\le H^{-1000}$.
The first term is at most $a/H^{10}$ by
\eqref{eq:optallow}, since the row is a convex combination
of $d$ and $d-S/8$ with weight $8H^{-20}$ on the latter.
Thus the loss is at most $(a+\xi)/H^9$, as well as
$l_u/H^8$ by the floor on $l_u$. The former estimate
will allow us to charge the errors to this installation.
Take also the multiplier of $D_j$ at $w_O$ without
any subtraction. Its integral loss is zero.
By the first estimate in Section~\ref{sec:central},
outside a common union of at most $(n+1)g$ exceptions
the $D_j$ residuals in this orientation are nonnegative,
say $b_t'\ge0$. If $r_{lt}^0$ are the oriented residuals
of the \emph{unmodified} $d^l(0)$ using the multipliers
just computed, then
\begin{equation}\label{eq:optres}
   r_{lt}(\nu)=r_{lt}^0+\nu b_t'\ge H^{-60} L_t-e_{lt},
    \qquad e_{lt}\ge0,\quad\sum_{l,t}e_{lt}\le l_u/H^6 .
\end{equation}
For $r_{lt}(\nu)$ use the corresponding sum of the two
multipliers. Choose the multiplier of the first row as the
average of all the original ones in this calculation.
Its residual is now the mean of the original residuals.
It still satisfies \eqref{eq:optres} by averaging. Other
rows retain their original multipliers.
To track the change of multiplier, let $z_l$ be the original residuals on a single oriented position, before replacing the first one, and put $\bar z=\sum_l z_l/n$. Then
\[
 |\bar z|+\sum_{l>1}|z_l|
 \le(n+1)|\bar z|+2\sum_l(-z_l)_+ .
\]
This follows by writing $|z_l|=z_l+2(-z_l)_+$ and first summing over all $l$. In the absolute-value bound below keep the original error budget as well as the average for the new first row. The total increases by at most a factor two, covered by the slack from $l_u/H^8$ per row and $n\le H/1000$.
Write $E(\nu,t)=\sum_l|r_{lt}(\nu)|$. On the surviving
free positions use $E_j(t)=E(\nu_q,t)$ if the brick
is on the comparison list at this step, and zero otherwise.

To verify \eqref{eq:optpast}, write $w^{(j)}$ for the
birth anchor and $r_t$ for the oriented residual of its
first row. For an ordinary choice $y$ after recording put
\begin{equation}\label{eq:optrec}
  \mathcal R(y)=F_j[y-w^{(j)}]
       -\sum_{t\in F}r_t\, |y_t-w^{(j)}_t| ,
\end{equation}
where $F$ denotes the surviving free positions before
introducing the new equations at that birth. We prove
below that $\mathcal R(y)\ge -H^{30}v_{a(j)}\xi$ on
all admitted records and that it is zero in a fixed
brick. Thus
\[
  \sum_{t\in F}|r_t|\,|y_t-w^{(j)}_t|
  \le \ell_j(y)+H^{30}v_{a(j)}\xi+2l_u/H^6 .
\]
The averaged multiplier and \eqref{eq:optres} give
$E(\nu_q,t)\le (n+1)|r_t|+2\sum_l e_{lt}$,
including the original deviations used in the average.
For this estimate on $F$ the negative parts in fact
cost at most
$(a_{ju}+\xi)/H^6$, by the same calculation with
\eqref{eq:optallow}. Applying the estimate at both
endpoints proves \eqref{eq:optpast}. It uses only one
stored weight per position for each previous step.

\subsection{The movement estimate needed for recording}
\label{sec:optmovement}
Define
\[
               K_1=m X^{5\cdot10^9},\qquad
               R_1= m X^{6\cdot10^9}.
\]
In this subsection an allowed movement starts at $x$,
changes only free bits of the parent of $j$, respects
all pins used for the required price, and preserves
the local equations. Use the orientation from $w$ when
specifying signs of a movement, so its positive positions
are unchanged between $w$ and $x$. We shall prove
\begin{equation}\label{eq:optmove}
 C_j[d]\ge -L_u-\!X^{-9\cdot10^7}\|d\|_1
             -H^{-100}\sum_t\big(E(\nu_q,t)+L_t\big)|d_t|
\end{equation}
for movements of length at most $K_1$ avoiding the
common initial exceptions, with
\[
          L_u=l_u/4\quad\text{if low},\qquad
          L_u=l_u/4+\rho_*\quad\text{otherwise}.
\]
For this assertion we allow the following additional
exclusion. On a brick on the comparison list an
unchanged position with $E(\nu_q,t)>R_1$ need not be
used. At earlier steps the inequality on surviving
positions will hold without any such exclusion.

Here we show exactly why the estimate suffices.
Use the calculation of Lemma~\ref{lem:siteweighted}
with the same multipliers and exceptions just chosen.
Run it on $O$ with $A=s_0 A_u$, $L_0=4l_u$ and
$\tau=1/Z$, using the known family at $\nu_q$.
Its guarantee is needed at low or switched bricks.
Also use it on the second set when required, with
$A=s_0 A_u^+$ and $L_0=4(l_u+\rho_*)$ as before,
with the same initial multipliers and exceptions
restricted there. This guarantee applies also in a high
brick. Both tests can use the allowance $H^4 L_0$
and a common sufficiently large evaluation box.
The initial union of $(n+1)g$ exceptions in place of
$ng$ has no effect on the constants. By
\eqref{eq:sitetheta} the final public threshold is
at most $\xi$ and is at least $X^{-11\cdot10^5}$
before a switch. The second starting threshold is
at most $4 X^{-2\cdot10^6}$. The second surviving
set is thus contained in the first, as in
Section~\ref{sec:sitecut}. All final thresholds,
including after a switch, exceed $X^{-14\cdot10^6}$.

\paragraph{Modifications of the weighted proof.}
Write $d_*=\sum_l\alpha_l d^l(\nu_q)$ as in
\eqref{eq:optmix}. In the proof fix any affected
pins, the initial exceptions and the excluded
unchanged positions. In the orientation out of $x$
add a cost
\[
      \epsilon_1+H^{-100}(E(\nu_q,t)+L_t),\qquad
                         \epsilon_1=X^{-8\cdot10^7}
\]
per changed position to $d_*$. This defines a row
up to a constant on the binary box. Its loss at $x$
on this restricted set is at most $L_u$. Indeed
\eqref{eq:optmix} contributes an error per changed
position less than $\epsilon_1/10$ and
\eqref{eq:optmove} proves the assertion for short
movements with a further margin of $\epsilon_1/2$
per position. If the total loss were larger,
decompose an improving movement into independent
pieces of length at most $G$, keeping just the
strictly improving pieces for the modified row.
If their length exceeds $K_1$, take a prefix of
length at least $K_1-G$ and at most $K_1$.
This contradicts the margin since
$(K_1-G)\epsilon_1/2>L_u$. Otherwise use the whole
improving movement. This argument also applies on
the second set, since fixing the other coordinates
is permitted.

Use the wrong-endpoint estimate at $x$ for this
modified row. It costs $L_u\le L_0$ and at most $g$
additional exceptions. In the proof of
Lemma~\ref{lem:siteweighted}, use $R_t,U_t$ there
and replace its deficit by
\[
 D_t=\big(U_t-R_t+
             H^{-100}(E(\nu_q,t)+L_t)\big)_+ .
\]
The conclusion \eqref{eq:siteD} remains true with
$3L_0$ instead of $2L_0$. To see this, the mass
$1-\kappa$ at the original mixture gives absolute
contributions of at least $(1-\kappa)E(\nu_q,t)/(2n)$.
It gives the required $U_t$ for a surviving position
using at most half of this mass. By \eqref{eq:optres},
$H^{-60}L_t\le E(\nu_q,t)+\sum_l e_{lt}$.
The remaining mass therefore covers the new term
up to a total error at most $l_u/H^6$.
The vertex argument for a removed position is unchanged.
The sum of negative parts is bounded as before.

In the Farkas argument keep all positions except
initial exceptions, actual pins and the $g$ additional
exceptions. Use zero for the wrong-endpoint errors at
the excluded unchanged positions. An oriented primitive
circuit missing these positions is covered by the same
proof, with the following sign check. Write
$h_t=H^{-100}(E(\nu_q,t)+L_t)$ and let $E_t^x$ be the
wrong-endpoint cost at $x$ for the modified row.
Use $E_t^x$ in place of $E_t$ in the definition of $A_t$.
For a changed position $\xi_t=-\sigma_t$, and for an
unchanged one $\xi_t=\sigma_t$. Accordingly
\[
 2A_t-E_t^x-\xi_t(d_{*,t}-\mu b_t)-h_t-U_t/4
 =
 \begin{cases}
 D_t+R_t-U_t-h_t & (x_t\ne w_t),\\
 D_t+|R_t|-U_t/4-h_t & (x_t=w_t).
 \end{cases}
\]
Both expressions are nonnegative since $D_t\ge U_t-R_t+h_t$.
On a primitive circuit touching the support of $U$, the
remaining charge $\epsilon_1\|c\|_1$ is bounded by
$\sum_t U_t|c_t|/4$, since $G\epsilon_1$ is less than
a quarter of any positive $U_t$. Circuits avoiding that
support have $A_t\ge0$ throughout. A circuit meeting an
excluded unchanged position already has nonnegative
sum of the coefficients $A_t$ in that proof. Indeed
there the original mixture contributes at least
$(1-\kappa)R_1/(2n)$ in absolute readings. The sum
of all negative parts, including the vertex terms, is
at most $2L_0+2\kappa H^4 L_0$, much smaller than
$R_1/(10n)$. Thus $R_t>R_1/(10n)$ there and
$A_t\ge R_1/(10n)$, whereas every negative $A_t$
has modulus at most $\theta$. This proves the
required Farkas inequalities in both cases.
In the rest of the proof the allowance for exceptions
becomes $(n+2)g$ plus the number of actual pins in the
set. Pins occur only at high bricks where the applicable
$A$ exceeds $X^{1000}H^{10}$. Thus the stopping and
summation estimates there still give
\eqref{eq:sitedia} and \eqref{eq:siteweight}.
No actual pins or orientations at $x$ are used in
the calculation.

\section{Bricks outside the comparison list}
\label{sec:optmiss}
\paragraph{Order of proof for the local estimates.}
At step $j$ the anchor estimate uses only short increments from strictly earlier steps. The test in Section~\ref{sec:optmovement} is computed from ordinary data. Its claim for hidden movements is proved by the missed and listed cases below. The endpoint inequality for ordinary choices at the current step needs only the public multiplier test with the uniform mixture, before applying the hidden claim. After the two cases, Section~\ref{sec:optinstall} proves the restrictions and the new stored-weight inequality. Thus the current instance of \eqref{eq:optpast} must not be used to establish the current movement estimate.

We must avoid a number of separate scalar decisions
proportional to the number of input bricks. We first
describe a way to test a common history. This part is
used for bricks that remain off the comparison list.

\subsection{One undecided coefficient}
Use $\lambda_i$ for the supporting slope at a price
installation $i$, and $h_i$ for the scale of its
required fine trial. All earlier rows are read on
the current space. By \eqref{eq:optnear} and
\eqref{eq:optfine}, required prices in the proof
satisfy
\begin{equation}\label{eq:opthistory}
 h_{P_h}(\lambda_i-\lambda_j)
                \le X^{2\cdot 10^{12}}\max(h_i,h_j)
                          \qquad(i<j).
\end{equation}
Indeed immediately after step $i$ the new smallest
reference is either its fine price or the preceding
reference of scale at most $h_i$. The distance from
the fine price at $i$ in the second case is at most
$(2R_*/W+1)h_i$. Subsequent changes of reference
use new minima and obey the same bound in units
of $h_i$. Finally the price at $j$ is within
$2R_*h_i/W+h_j$ of the preceding reference. Add
\eqref{eq:optslope} at both ends and use that dual
norms do not increase on pullback.

Write $\nu_i$ for the unknown value $\nu_p$ in the
required bin at $i$. There is an enumeration with
$O(1+\log X)$ alternatives per new price giving a
forest of directed edges and some known root
coefficients. The zero coefficients are guessed and
omitted. At most one root is undecided. On a correct
choice, if $i$ has root $f$ then
\begin{equation}\label{eq:optroot}
  0<\nu_i\le\nu_f,\qquad
       \nu_i h_{P_h}(\lambda_i-\lambda_f)\le j\eta_1 .
\end{equation}
When the next positive coefficient arrives compare
it to the undecided one, if there is one. Guess which
is smaller, say $i$, and write $l$ for the larger.
Put $d=h_{P_h}(\lambda_i-\lambda_l)$. Either add
the edge $i\to l$, with the promise $\nu_i d\le\eta_1$,
or fix the exact smaller value as a separate root.
In the latter case the choices lie in
\[
             \eta_1<\nu_i d\le X^{3\cdot10^{12}}
\]
by \eqref{eq:opthistory} and
$\nu_i\le\min(\lambda_{a(i)}/h_i,\lambda_{a(l)}/h_l)$,
where the subscripts on the scale factors here mean
resolutions as in \eqref{eq:siteres}. To avoid any
ambiguity they stand for $(U_0/v_{a(i)})^{100}$ and
$(U_0/v_{a(l)})^{100}$. Their dyadic spacing gives
the stated enumeration. The larger value is now
undecided. Summing along a path proves \eqref{eq:optroot}.
These promises concern only the required trials,
not the retained representatives. No decision constrains
the later choice of representative for a bin.

\subsection{Selecting bricks by interval tests}
At each step after the initial additions to the comparison
list, take $M_0=mX^{4\cdot10^8}$. Among the remaining
bricks all but at most $M_0$ are unmarked and have
\begin{equation}\label{eq:optregular}
                         Y_i(x)\le\eta_1\quad(i\le j)
\end{equation}
in the following local sense. For an affine function
nonnegative on an ordinary product we use its individual
losses over those bricks, discarding the nonnegative
whole-product minimum. Either convention can be used
in differences. For a sum of such functions we may
instead use the sum of their individual losses,
discarding the separate minima. In particular use
$F_i^0$ and $\nu_iD_i$ separately for $Y_i$.
At the matching ordinary image at its birth the
global value of $Y_i$ is at most $H^3 b_i$.
An unmarked brick has its actual choice in that image,
up to subsequent cost- and label-preserving replacements.
Summing and adding the high bricks proves the assertion.
Call bricks satisfying these conditions regular for the
following verification only.

In an ordinary brick of the present parent use the
nonnegative sum of individual losses
\[
        A=\sum_{i\le j} F_i^0+
              \sum_{f\ {\rm fixed\ root}}\nu_f D_f .
\]
Pull back each term from its own birth. With undecided
root $k'$ find the largest candidate $t$ of that root
for which
\[
                     \min_y (A(y)+tD_{k'}(y))\le\eta_2 .
\]
Take an optimizer $z$. With no undecided root just
minimize $A$; on an empty candidate set take any
ordinary point. The tests use linear pricing on
this brick. On a regular brick the true candidate passes
by \eqref{eq:optregular}. Thus for $A_*$ including
the true undecided term we have $A_*(z)\le\eta_2$
and $A_*(x)\le j\eta_1$.

For each $i\le j$ in this brick find the interval of
candidates for $\nu_i$ satisfying
\begin{equation}\label{eq:optinterval}
  (F_i^0+\nu_iD_i)[y-z]\ge - X^{-15\cdot10^7}
 \qquad\text{for all ordinary choices in parent }i
                  \text{ within }J\text{ bits of }z .
\end{equation}
Here and below project $z$ to that parent. Test one
scalar by the binary table with a distance bound.
The feasible candidates are consecutive since each
inequality is affine in the scalar. Scanning the original
candidate list of this bin is sufficient.

On a regular brick the true value passes. In the
current parent decompose the change from $x$ to $z$
into independent pieces. Take the combined record
change and those pieces enabling $y-z$ at the earlier
parent. Their endpoint $u'$ has $A_*(u')\le
A_*(x)+A_*(z)\le2\eta_2$ by complementary exchange.
It has the record of $z$ there and agrees with it
on the changed positions. Hence $u'+y-z$ is a
choice at that parent, with the indicated price
increment. For a positive $\nu_i$ use \eqref{eq:optroot}
and cancellation of the objective terms to obtain
\[
 \nu_iD_i(u')\le \nu_iD_i(x)+
 \frac{\nu_i}{\nu_f}\nu_f(D_f(u')-D_f(x))+
                              j\eta_1(J+1)\le3\eta_2 .
\]
Only $J+1$ short changes are needed. This bounds
$Y_i(u')\le5\eta_2$, including the case $\nu_i=0$.
Nonnegativity at the other endpoint proves the test.

For each $i$ enter all empty intervals on the comparison
list, discarding the branch if there are more than
$M_0$. Enter also the $M_0$ largest left endpoints and
the $M_0$ smallest right endpoints among nonempty intervals,
taking all if necessary. Every remaining interval contains
the true value. For example, a missed left endpoint
greater than that value would give more than $M_0$
failures. The total list size over the steps including
the previous additions is at most $mX^{6\cdot10^8}$.
No knowledge of the actual high bricks was needed.
Call a brick still outside this list missed at step $j$.
It has been missed at every previous installation.
Its calculated $z$ satisfies \eqref{eq:optinterval}
for the true coefficients even if the brick is high.

\subsection{Two simultaneous comparisons at a missed brick}
All estimates here are at one such brick. Suppose
$d_1,d_2$ start at $z$ and give ordinary choices on
projection to the parents through step $i\le j$.
Suppose $d_1$ can also be reversed at $x$ in all
these parents, with the same increments and respecting
their proof pins. Put $D_0\ge\max(\|d_1\|_1,\|d_2\|_1)$
and let $g_0$ bound the actual local losses at
the required $\mathcal T_l$, $l\le i$, using either
$\eta_0$ or $X^{210000}$. Set
\[
             B_0=g_0+(2D_0+4)X^{-15\cdot10^7} .
\]
For each $l\le i$ start at its anchor and move
towards the projection of $z$. Take the combined record
change and those other pieces meeting $d_1,d_2$.
The resulting $y_l$ enables both increments and
has distance at most $(2D_0+1)J$ from that anchor.
Each piece reverses at $z$ in the old ordinary parent.
Thus $Y_l(y_l)\le B_0$ by \eqref{eq:optinterval} and
the anchor losses $a_{lu}\le\eta_0$, $D_l(w^{(l)})=0$.

We justify the local comparison
\begin{equation}\label{eq:opttwo}
 \begin{split}
   Y_l(y_l+d_1)&\le 10 B_0,\qquad
             F_l[y_l+d_1-y_l]\le 10B_0,\\
                      C_l[d_2-d_1]&\ge -100 B_0
                                      \qquad(l\le i).
 \end{split}
\end{equation}
The second inequality concerns the retained $F_l$.
For any ordinary point $y$ in this brick the loss at
each of the positive and negative rows in
\eqref{eq:optrows} at $\nu=0$ sums in the pair
to at most $2F_l^0(y)+2\eta_0$, with $F_l^0(y)$
interpreted as local loss. This follows by evaluating
the same identity first at the anchor. Consequently on
a pair of endpoints $y,y'$ each scaled spanner
increment $H^{-50}\gamma_{li}G'_{it}[y-y']$ at
that step is bounded by
$2(F_l^0(y)+F_l^0(y')+2\eta_0)$.
Using \eqref{eq:optbin} and \eqref{eq:optmix}, either
the current spanner error or its entire expansion in
$C_l-F_l$ is therefore bounded in modulus by
\[
 H^{-200}\big(F_l^0(y)+F_l^0(y')+2\eta_0\big)
                 +X^{-9\cdot10^8}\|y-y'\|_1 .
\]
To see this for the expansion, every coefficient is
at most $2H^{-400}\gamma_{li}$, and the remaining
horizontal error has the norm of \eqref{eq:optmix}.
The analogous assertion for the single current error
also includes the center correction to $F_l^0$.

Now use
\[
 Y_l[d_1]=\mathcal T_l[d_1]+\sum_{h<l}\gamma_{lh}F_h[d_1]
                       +\text{the single current error}.
\]
The reversal bounds the first term by $g_0$ and
induction bounds the second by $10H^{-1000}B_0$.
Put $a=Y_l(y_l+d_1)$ in the local loss convention.
Since $D_l$ has minimum zero at the anchor, the two
$F_l^0$ losses are at most $B_0$ and $a$, respectively.
Using $\eta_0\le B_0$ and $X^{-9\cdot10^8}D_0\le B_0$
gives
\[
 (1-H^{-200})a\le
 (3+10H^{-1000}+3H^{-200})B_0< 10(1-H^{-200})B_0.
\]
This proves the first inequality without assuming a bound
on the other forward endpoint.
For the second use that the retained expression
$F_l^0+\nu_qD_l$ is a nonnegative part of
$F_l^0+\nu_lD_l$ in this local convention. For the
last inequality bound $C_l-F_l$ at $y_l+d_1,y_l+d_2$
and absorb the small multiple of $F_l^0(y_l+d_2)$
into its positive coefficient. This proves
\eqref{eq:opttwo} for all the indicated parents.
Only $y_l+d_1$ needs the upper bound.

In a missed low brick take any current permitted movement
$d$ at $x$. Move from $z$ towards $x$ by the combined
record change and the pieces enabling $d$, obtaining
$d_1$ of length at most $J(1+\|d\|_1)$. Take
$d_2=d_1+d$. Apply \eqref{eq:opttwo} with
$g_0=\eta_0$. This gives, also for all projected earlier
steps, the stronger bound
\begin{equation}\label{eq:optmisslow}
                  C_i[d]\ge-\eta_3(1+\|d\|_1).
\end{equation}
In particular it gives \eqref{eq:optmove} at $j$.

\subsection{High bricks outside the list}
\label{sec:optmisshigh}
At a missed step run only the public multiplier test
on $O$. Its result is $F$ before cleanup. Use only one
series of the count equations \eqref{eq:siteunit}
on all of $F$, without \eqref{eq:sitewhole}. Let $S_j$
denote the positions of $O\setminus F$ and all
positions in the quota groups. This excludes the
auxiliary units at their birth. In the ordinary
parent a useful endpoint estimate is
\begin{equation}\label{eq:optend}
              \|(y-w^{(j)})_{S_j}\|_1
                 \le X^{11\cdot10^6}\big(1+\ell_j(y)\big).
\end{equation}
For an ordinary point of loss at most $\xi$ use
the weighted lemma directly on the known public test,
at uniform mixture and with no perturbation. Its
load bound is the public bound. The off-$F$ distance
is less than $J$, and the distance in the groups is
at most $4H^{10}\xi Z$. In general decompose towards
$y$ from $w^{(j)}$. The positive increments of the
retained $F_j$ sum to at most $\ell_j(y)$ since
all can be reversed together. Take separately every
piece of increment greater than $\xi/4$, and group
the other positive increments greedily up to $\xi/2$.
Put all nonpositive ones together. There are at most
$3+8\ell_j(y)/\xi$ singletons and groups. Each singleton
has length at most $J$. Each group gives a point of
loss at most $\xi$ since the anchor minimizes $D_j$
and its initial loss at $F_j^0$ is at most $\eta_0$.
This proves \eqref{eq:optend}.

For a high brick still missed we need bounds on its
record and its new counts. We explain why only one
charge of the length of a local kernel piece is needed.
In the parent of $j$, extend $z$ by the zero values
of all fixed surplus units. Split $x-z$ into raw
conformal minimal kernel pieces of length at most $G$
in all current local equations. These need not
individually preserve a recorded string. Set aside
pieces meeting actual pinned bits. Charge each remaining
piece at its first event, in chronological order:
\begin{enumerate}
\item at a cleanup, intersection with positions newly
merged into the record,
\item at a price $i$, intersection with $S_i$, the
ordinary quota units born at that step or their
fixed surplus units.
\end{enumerate}
At the current price $j$ only $S_j$ is present.
A pin of an entire record is handled at the birth of
the changed positions. Fixings in modular tests and
in width rounds cannot have occurred on a missed brick.

\paragraph{Why reversal is legitimate.}
Expand the present strings of $x$ and $z$ in the parent of the event, keeping the actual representatives selected along the path. For each earlier price parent do the same, deleting only coordinates born later. Until marking, a replacement can change the projection of $x$ as a bit string. Its projection is still admitted in that earlier brick and has exactly the earlier weight and cost. Thus it has the same loss there. After marking the recorded positions on the hidden side are never replaced. This permits evaluation of the old loss at the projected endpoint even when the algorithm originally used a different representative.

For a piece assigned to this event there is no changed position on a record already present immediately before it, on an earlier fixed surplus, or on an earlier pin. For records this follows by assigning a position to its first merger, including the initial cleanup. For pins on individual bits it follows from the initial deletion of pieces. For each earlier local row all younger columns have entry zero in that row. Deleting them therefore leaves a kernel vector. On each remaining coordinate the change is either zero or the actual difference $x_t-z_t$. Hence the sum over \emph{any} subcollection applies at the projected $z$ and reverses at the projected $x$. Neither endpoint changes its own record. The two records need not coincide. The same signed vector on the old free positions gives the same cost and weight increments, since the contribution of the unchanged record cancels separately at each endpoint. In particular the reversal in \eqref{eq:opttwo} may be evaluated with the loss of the original required tuple. If a projection is zero, it contributes no increment. At the event being counted each piece counted on $S_i$ still has a nonzero coordinate there.

At the parent of the first event the projected pieces
preserve the local equations by erasure. They avoid
all earlier records and fixed surplus units. Their sum
can therefore be applied at the projection of $z$
and reversed at the actual $x$ respecting all pins
of that parent. The same holds at each earlier price.
At a cleanup the two resulting ordinary endpoints
have their newly recorded values within the diameter
bound, since the cleanup retains all settings up to
representatives. For this use of the bound, apply (4)
before taking representatives. Hence at most $J$
pieces can meet the new record for the first time.
At a price $i$, at most $X^{10^7+1}$ pieces meet
ordinary units born at that price by \eqref{eq:siteunit}
with $l_u=\xi$. A surplus-only change on such a row
cannot be neutral since the changing surplus bits have
one sign. Each other piece first charged here must
therefore change a distinct position of $S_i$.

Let $n'$ be their number at this event. Use their
projected sum as $d_1=d_2$ in \eqref{eq:opttwo}
at $i$, with $D_0=Gn'$ and $g_0=X^{210000}$.
The two endpoints there have $\ell_i$ at most
$12B_0$. Indeed the corresponding sum of separated
losses for $F_i^0$ and $\nu_q D_i$ bounds their actual
loss and is at most that for $Y_i$. Their distance
on $S_i$ is at least $n'$. By \eqref{eq:optend},
\[
        n'\le X^{11\cdot10^6}(2+24B_0),
           \qquad B_0=X^{210000}+
                       (2Gn'+4)X^{-15\cdot10^7}.
\]
Absorb the last coefficient of $n'$. Summing these
bounds over the events, including the pins and multiplying
by $G$, costs less than $X^{12\cdot10^6}$ in total
length. This includes every earlier record or surplus
discrepancy and every new difference on $S_j$.

For precision, in the inequality for $n'$ the coefficient of $n'$ on the right is at most
$48X^{11\cdot10^6+1-15\cdot10^7}<1/2$ since $G\le X$. Thus $n'\le 60X^{11210000}$ for the present large $X$. Multiplication by $G$ and summation over the $O(r)$ price events leave room below $X^{12\cdot10^6}$. The cleanups counted here are those touching the missed brick. A width-round or modular fixing of that brick would already put it on the comparison list.

For comparison with the current anchor, take the
independent pieces from $w^{(j)}$ towards $z$ that
meet $S_j$. If there are $n''$ of them, their endpoint
has loss at $F_j$ at most $\eta_0+n''X^{-15\cdot10^7}$
by \eqref{eq:optinterval} and the separated-loss
bound. Since each piece meets $S_j$,
\eqref{eq:optend} bounds $n''$ by
$2X^{11\cdot10^6}$. The length of all these pieces
is at most $Jn''$. Thus the differences of $x$ from
$w^{(j)}$ on $S_j$ and the new record, including
the sum of new surplus counts, cost in total less
than $X^{13\cdot10^6}$. The earlier record of the
ordinary $z$ differs from that of the anchor by at
most $J$ as usual.

Restart the second set at the entire free set after
the insertion. The bounds just obtained suffice at
the high point and by its fixed new record also at
all hidden completions. In detail the old free load
difference from the anchor has norm at most
$A_u^+s_0$ by \eqref{eq:sitehigh}, but we need no
such large incoming term here. The old record
differences admit the smaller bound just proved.
The load they cause on the free span may be estimated
by extending an independent list of free columns to
a set of independent coordinate rows and using
Cramer's rule. This costs a factor at most
$s_0(s_0\Delta)^{s_0}<D$ times the actual record
distance, including fixed surplus units. The same
is true after the insertion. The resulting bound is
less than the restart baseline
$X^{2\cdot10^6}(l_u+Z\rho_*)$. Ordinary pairs already
satisfy the smaller public estimate. At a missed low
brick the public bound suffices also for the restart.
Cleanup after this operation is treated as usual.

\paragraph{The comparison inherited from the last miss.}
We need the bound at a high missed brick only for
later movements. Take a movement $d$ from $x$ after
this installation, preserving the new record, fixed
surplus, and pins. Project it to the parent. From
the raw decomposition of $x-z$ take all pieces meeting
old or new record differences, fixed surpluses or pins,
with sum $d_0$. Here the new record means the positions
removed by the price, before the final cleanup.
Their length is at most $X^{13\cdot10^6}$. Take further
pieces $d_1$ enabling $d$ at $z+d_0+d_1$, of total
length at most $G\|d\|_1$. Repartition from $z$ to
$z+d_0+d_1+d$ and take $d_3$ to be the sum of pieces
touching the same discrepancies. These are unchanged
since $d$ preserves those positions. Hence
$\|d_3\|_1\le GX^{13\cdot10^6}$. Now
$d_2=d_0+d_1+d-d_3$ starts as an ordinary movement
at $z$. The reversal of $d_1$ respects the pins.
Use \eqref{eq:opttwo} for $d_1,d_2$ with
$D_0=X^{14\cdot10^6}+(G+1)\|d\|_1$.

The error $d_0-d_3$ is a kernel vector supported on
the free positions left at the price test, before
the new equations. Its entries have modulus at most
one since both parts start at $z$. It projects to
free kernel vectors in all earlier parents. On those
positions every member of \eqref{eq:optrows} at its
retained scalar has residual of modulus at most $\xi$
at its respective installation. Hence \eqref{eq:optmix}
bounds $|C_i[d_0-d_3]|$ by $2\xi\|d_0-d_3\|_1$ for
each $i\le j$. We obtain
\begin{equation}\label{eq:optmissfuture}
 C_i[d]\ge-X^{15\cdot10^6}-\eta_3\|d\|_1
                  \qquad(i\le j).
\end{equation}
When the brick first enters the comparison list, use
this estimate or \eqref{eq:optmisslow} at its last missed
step. Current free movements respect every earlier
record and pin and project into the earlier box.
If a representative has changed since that step,
its changed positions were recorded and are absent
from the free movement. Its projection can equally
be applied before replacement. Thus no further
approximation to an earlier scalar is needed at
this transition.

\section{The comparison on listed bricks}
\label{sec:optlist}
On these bricks the common interval rule below handles
all remaining scalar choices in one ordered list. No
change of reference or of equations is made while the
rule is being applied.

\subsection{Scores on positions of the same type}
Fix the anchor and initial multipliers in the bin,
before choosing a representative. For the positions
outside the initial exceptions put
$f_t=\sum_l |r_{lt}^0|$. Write $\ell_t$ for the
oriented residual of $Q_0$ obtained by taking the
difference of the last pair of \eqref{eq:optrows}
and adding the first row. Thus $|\ell_t|\le f_t$.
For positions in a common class, meaning the same
brick and the same signed local column at the anchor,
the subtracted local multipliers cancel in differences.
If $s_t$ denotes the oriented price of
$Q_0+\sum_k\theta_{jk}G_{jk}$, then
\begin{equation}\label{eq:optscore}
 s_u-s_t\le \ell_u-\ell_t+
                 H^{-300}(f_u+f_t)+\eta_3
                        \quad\text{in each class}.
\end{equation}
In fact the pair of current spanner rows represents
$G'_{jk}$ modulo a local row with residual bounded by
$H^{50} f_t$. Use \eqref{eq:optbin}. The difference
between the center components on two positions of the
same signed type is evaluated on a free kernel vector
of length two and hence costs less than $\eta_3$.
For the $D_j$ part use $b_t'$ of \eqref{eq:optres};
in a substitution of positions in a common class we
can ignore the common local multiplier. In particular
on a neutral movement all the costs are read with this
same multiplier removed from $D_j$.

Use the nondecreasing affine scores
\[
             h_t(v)=\ell_t+H^{-300}f_t+v b_t' .
\]
If $p,q$ are members with $\nu_p\ge\nu_q$, then
\begin{equation}\label{eq:optswap}
  (s_u+\nu_p b_u')-(s_t+\nu_q b_t')
       \le h_u(\nu_p)-h_t(\nu_q)
                     +2H^{-300}f_t+\eta_3 .
\end{equation}
This form removes the error proportional to $f_u$.
For every class and every multiple of $\eta_3$ between
$-20R_1$ and $20R_1$, take the number of scores at
most that threshold, truncated at
\[
                            K_2=m X^{8\cdot10^9}.
\]
The common ordered list of candidates splits into at
most $1+K_2$ times the number of class-threshold pairs,
up to an additive one, in consecutive sublists on which
all counts are unchanged. Each count decreases at most
$K_2$ times. The numbers of bricks, types and thresholds
are all $X^{O(1)}$, so the number of sublists is
$X^{O(1)}$. Equal scalars stay together. For $\nu_p\ge\nu_q$
in a sublist and $h_t(\nu_q)\le b$ at one threshold,
either $h_t(\nu_p)\le b$ as well or at least $K_2$
positions of the class qualify at $\nu_p$. If the count
is unsaturated, equality of counts implies equality
of the qualifying sets by inclusion.

\subsection{Performing all substitutions at once}
Consider a movement $d$ for \eqref{eq:optmove}.
Every positive position satisfies $E(\nu_q,t)\le R_1$.
By \eqref{eq:optres} and nonnegativity of $b_t'$,
\[
 f_t\le E(\nu_q,t)+2\sum_l e_{lt},\qquad
                  \nu_q b_t'\le E(\nu_q,t)+\sum_l e_{lt}.
\]
Thus $|h_t(\nu_q)|<10R_1$ on each such position,
allowing an upper threshold within $\eta_3$.
For a positive position which cannot stay below this
threshold at $\nu_p$ we choose a substitute. Its value
may already have changed from the anchor at $x$.
We explain how to free all these positions simultaneously.

Take the raw difference from $w$ to $x$ in all local
rows of this parent. Include the old surplus discrepancies.
Split into minimal neutral pieces of length at most $G$.
Discard pieces meeting any differing record position,
pin or support of the given movement $d$. This costs
at most
\[
        G(mX^{3\cdot10^6}+ X^{1000}+K_1)
\]
positions. The remaining whole pieces apply at $w$
and reverse at $x$. Discard also pieces on which the
increase at $\mathcal T_j$ from $w$ is less than
$-\eta_3$. There are at most $2b_j/\eta_3$ of these,
since their union is legal at $w$ in the ordinary
parent and $Q_p(w)\le2b_j$. These discarded sets
together have size less than $K_2/4$.
When choosing substitutes avoid the discarded positions,
pins, the whole support of $d$, and all previous
choices. The class uses only free positions outside
the initial exceptions. Thus enough substitutes exist.
For every occupied substitute undo the entire remaining
piece on which it occurs. Their union has $\mathcal T_j$
increment from $w$ at least $-\eta_3\|d\|_1$.
The undoing respects the pins and record, changes no
position of $d$, and leaves every substitute free.
The substituted movement now applies because the signed
local columns agree. These two operations together are
one feasible change of the proof parent at $x$. All
estimates on the undoing used the true price.

More explicitly, let $\mathcal P$ be the set of distinct remaining pieces containing at least one occupied substitute. The reversal is performed once per member of $\mathcal P$, even if two substitutes use the same piece. We have $|\mathcal P|\le\|d\|_1$. Each reversal has cost at most $\eta_3$ at the true price, and all its positions are disjoint from the support of $d$. Consequently the total extra cost is at most $\eta_3\|d\|_1$. A substitute that is unoccupied before reversal remains so because the conformal pieces use only positions differing from the anchor. Distinctness and equality of the signed columns now imply that the modified movement respects the box and preserves every local equation.

For each positive position kept or substituted use
\eqref{eq:optswap}; for negative positions the inequality
$-(s_t+\nu_p b_t')\le -(s_t+\nu_q b_t')$ needs no
substitution. If $g_u$ bounds the true loss in this
brick, we conclude
\[
 (\mathcal T_j-(\nu_p-\nu_q)D_j)[d]\ge
      -g_u-3\eta_3\|d\|_1
             -2H^{-300}\sum_{d_t>0} f_t .
\]
The signs here are the oriented ones. Use $g_u=\eta_0$
while low and $X^{210000}$ otherwise. The last term
costs at most
$H^{-290}(\sum_t E(\nu_q,t)|d_t|+l_u)$.
The argument was in the parent and does not require
substitutes to survive the tentative restriction.

\paragraph{History on free movements.}
For each projected earlier movement on a listed brick
the same one-step comparison applies at the earlier
price. Indeed its positions survived the earlier
recording, so no earlier exception or pin is touched
and $E(\nu_q,t)\le n\xi<R_1$ there in that step's
notation. The length does not increase under projection.
For all steps before the brick entered the comparison
list use \eqref{eq:optmisslow} or
\eqref{eq:optmissfuture} at its last missed step.
Expand only the later recursion for $C_j$, stopping
at these earlier $C_i$. Each coefficient for an
earlier step is at most $2\gamma_{ji}$. The allowances
$l_u$ never decrease. Summing the estimates gives
\eqref{eq:optmove}, using the current $L_t$ for the
historical weights. This includes a brick which switched,
where $l_u\ge\rho_*$. The missed estimate with the
larger constant is needed only if the brick was high.
The correction to the original cost from every earlier
coefficient is therefore paid once for this comparison.
All calculations used to subdivide the bin are common
to the sublist, and the proof works for every representative
in the sublist whose scalar does not exceed the required
one.

\section{The cost restrictions and their permanence}
\label{sec:optinstall}
We complete the induction for one price and its proposed
representative $q$. The preceding tests justify the public
and second multiplier calculations, with the estimates
\eqref{eq:sitedia} and \eqref{eq:siteweight}.
On a missed brick run only the public calculation,
whose guarantees at $x$ are needed only while low.
The estimate \eqref{eq:optend} for ordinary choices
uses no information about $x$. The high missed bound
and restart were proved separately.

\subsection{Admitting records}
Use the distance thresholds of Section~\ref{sec:sitecut},
including $M_u,M_u^+$ with their respective ratios
and dimension drops. In a fixed brick keep just the
enlarged record of $w$ in the ordinary product. In
a nonfixed brick require distance at most $2M_u$
from this record and the one-sided test
\begin{equation}\label{eq:optadmit}
                    \mathcal R(y)\le H^{20}\xi
\end{equation}
from \eqref{eq:optrec}. The expression depends only
on the enlarged record, since its remaining dependence
on free positions is a local row. Use the actual
record in every marked brick.

Suppose $x$ is unmarked, including at the new step.
Its brick is low and not fixed. Use the short ordinary
completion $y$ of its enlarged record obtained by
prescribing the old record and the differing positions
outside $F$ in the exchange from $w$ towards $x$.
This has length at most $2GM_u<J$. The complementary
point is allowed in the price parent, so
$\mathcal T_j[y-w]\le\eta_0$. Furthermore
$D_j[y-w]\ge0$ by optimality of the anchor.
For the earlier terms in $F_j$ we have
\begin{equation}\label{eq:optearlier}
   \left|\sum_{i<j}\gamma_{ji}F_i[y-w]\right|\le \xi .
\end{equation}
Indeed this brick has never been fixed. Apply the
variation estimate \eqref{eq:optvar} below at the
earlier births to the projections of this pair,
with their allowances $\xi$, and length at most $J$.
Use $\sum_{i<j}\gamma_{ji}v_{a(i)}<H^{-1000}$.

By \eqref{eq:optbin} and \eqref{eq:optstored}, this
gives
\[
 F_j[y-w]\le\eta_0+\xi+
   H^{-200}\big(F_j^0(y)+F_j^0(w)+2\xi\big)
                           +X^{-9\cdot10^8}J
\]
where the $F_j^0$ values are local losses. Here the
current spanner and center errors are estimated by
the opposite pairs exactly as at \eqref{eq:opttwo},
using the available anchor losses at most $\xi$ in
a nonfixed brick, including a listed one. Since
$F_j^0(y)\le F_j[y-w]+F_j^0(w)$ and $F_j^0(w)\le\xi$,
the increment is at most $3\xi$.
On $F$, $y$ changes a subset of the positions changed
by $x$ from $w$. Thus \eqref{eq:siteweight} bounds
the contribution of the residuals of magnitude at
least $1/Z$ by $4H^{10}\xi$. The remainder costs at
most $J/Z$. This proves \eqref{eq:optadmit} for the
record of $x$. The distance test follows directly
from \eqref{eq:sitedia}. The short witness is used
before adding units. The actual choice $x$ is used
to satisfy the new equations.

\paragraph{Unit equations, bounds and cleanup.}
On a listed brick use \eqref{eq:siteunit},
\eqref{eq:sitewhole}, and their fixed surplus bits
as in Section~\ref{sec:sitecut}, making the split
by the second surviving set when it exists. In a
missed brick use just the first series on all of $F$
as specified above. The ordinary units are zero at
the anchor. At low or switched bricks the surplus
is zero. At listed high bricks it satisfies
\eqref{eq:siteover} on the second set and the bound
of \eqref{eq:sitewhole} elsewhere. These assertions
use the weighted estimates with $4l_u$ and
$4(l_u+\rho_*)$ respectively. At missed high bricks
the first-event bound of Section~\ref{sec:optmisshigh}
gives the new surplus and record bound.
Thus the proof of the two bounds after insertion in
Section~\ref{sec:sitecut} is unchanged on listed bricks.
On other bricks use its public part and the restart
already proved. All determinant factors, including
the ones at the final cleanup, are therefore those
of Section~\ref{sec:sitedata}.

Keep only completable ordinary records after adding
the equations. For such a record take a completion
by short exchange from the anchor in this product,
of length at most $J$ by the record diameter.
Its $F_j$ increment is at least $-\xi$ if nonfixed.
In each quota group the total absolute contribution
of residuals at this completion is at most
$2v_{a(j)}H^{20}\xi$ by its count bound. The tail
costs at most $J/Z$. Consequently on every admitted
nonfixed record
\begin{equation}\label{eq:optlower}
                     \mathcal R(y)\ge-H^{30}v_{a(j)}\xi .
\end{equation}
The term vanishes in a fixed brick. This supplies
exactly the assertion used in \eqref{eq:optpast}.
The final cleanup and any later restrictions preserve
the estimate on projection. In particular for two
ordinary choices descending from this installation
the same argument at both endpoints yields
\begin{equation}\label{eq:optvar}
 |F_j[y-y']|\le H^{40}v_{a(j)}l_u+
                                     \|y-y'\|_1/Z ,
\end{equation}
using the birth allowance and projected bits.
The tail here is estimated directly on the difference.

For computation, the table for the first merger stores
the old record and the added distance, load and weight,
keeping minimum cost at each state. The coefficient of
cost in $F_j$ is positive, so the minimum passes the
upper test whenever any choice does. Equal remaining
load, weight and distance have identical opportunities
for completion in the new rows, since the groups act
only on $F$. Thus the minimum can be used, retaining
also the anchor. In the cleanup use the same rule with
the enlarged local rows. The number of records is at
most one per load and weight plus the anchor after
each merger. All estimates for distinct record pairs
use their actual Hamming distance, at least one.
Neither the table dimensions nor the definition of
the ordinary body involve the size of the cost
coefficients.

\subsection{Short price increments}
For every elementary change in the products following
the price restriction at $j$, the increment of each
member of \eqref{eq:optrows} at $\nu_q$ has modulus
at most $X^{-980000}$. This includes every free
kernel movement of length at most $J$ on a marked
brick even if the record is absent on the ordinary
side. Indeed for a fixed record the surviving residuals
have modulus at most $\xi$, and all new units have
zero old costs and weights.
For an ordinary pair of distinct surviving records
before cleanup use the short completions in the proof
of \eqref{eq:optlower}. Their $F_j$ increments from
the anchor have modulus at most $2H^{30}v_{a(j)}\xi$
by the same calculation and \eqref{eq:optadmit}.
The loss of each individual member there is at most
the sum of the nonnegative losses, which is the sum
of their anchor losses plus $n$ times the common
$F_j$ increment. The anchor losses at $\nu_q$ do
not exceed those at zero since $D_j$ is minimized
there. They sum to at most $\xi$ in a nonfixed brick.
Subtracting the local multiplier times the record
component as in \eqref{eq:siteslab} therefore bounds
the resulting residual per pair by
$(H^{40} v_{a(j)}+2J)\xi$. The free residuals of two short
completions used for that subtraction cost at most
$2J\xi$. Cleanup and all later restrictions only
project to this calculation. A change of length at
most $J$ costs at most $J$ times the indicated bound.

As a consequence the actual representative's cost
$Q_q$ has increments of modulus at most $X^{-950000}$
on these changes. Indeed use \eqref{eq:optbin}
and \eqref{eq:optstored}, bounding each current
spanner error on a short change by the opposite
pair and its center terms, and earlier price terms
by the estimates at their own birth. In particular
on the required trial's own provisional calculation
$q=p$ every elementary change satisfies
\begin{equation}\label{eq:optinc}
           |d_{p_*}[\text{change}]|\le h X^{-900000}.
\end{equation}
Use $\lambda_a\ge1$ and \eqref{eq:optfine}, with
horizontal increment in $P_h$. This applies after
erasing auxiliary units, with the same increments
at the price parent. It requires no information
about a later choice of representative.

\subsection{Preserving windows}
The quotas and \eqref{eq:optvar} give the persistence
argument of Section~\ref{sec:sitepersist}, with the
following explicit details. At birth write
$v=v_{a(j)}$ for the grouping ratio. The matching
ordinary image $\widehat z$ of the required trial
satisfies $F_j(\widehat z)\le H^3 b_j$ at the retained
scalar. It may violate the new quotas. Let $y$ be the
first ordinary image in the new product. In a brick,
decompose from the anchor towards $\widehat z$,
keeping aside the combined record change and every
other piece meeting $O\setminus F$. Their length is
at most $J+G\|(w-\widehat z)_{O\setminus F}\|_1$.
On the remaining pieces the sum of the positive
price increases is at most $\ell_j(\widehat z)$,
since those pieces can be reversed together.
The negative oriented residuals from the anchor
have sum of magnitudes at most $l_u$. Therefore
\[
  \sum_{t\in F:\,|r_t|<1/Z}|r_t|\,|\widehat z_t-w_t|
     \le\ell_j(\widehat z)+2 l_u+
             \frac{J+G\|(w-\widehat z)_{O\setminus F}\|_1}{Z}.
\]
This proof only uses near optimality of the anchor.
If $d_u$ is the projected distance of $y$ from
$\widehat z$ in the parent, the tail at $y$ costs
at most $d_u/Z$ more. On $O\setminus F$ the first
image agrees with $w$ when fixed and differs on at
most $J$ positions otherwise. Adding the anchor
loss at most $l_u$, the record correction and
the quota bounds gives
\[
  \ell_j(y)\le\ell_j(\widehat z)+H^{40}v l_u+
                        ((1+G)d_u+(1+G)J)/Z .
\]
Apply this in marked bricks only. Other bricks
have the same cost and weight as before, up to a
representative. The sum of $d_u$ is at most
$mX^{3\cdot10^6}$, the number of terms is at most
$m/\xi+N_h$, and the birth allowances sum to at most
$m+N_h\xi$ there. Thus $F_j(y)\le H^{50}v m$.

Now compare directly to any later image, also allowing
a further movement of at most $mX^{-2\cdot10^7}$
bits inside its ordinary product. Use
\eqref{eq:optvar} on the projections of this pair
to the birth product, ignoring permanently unmarked
bricks unchanged in cost and weight. Bits replaced on
eventually marked bricks cost at most $2J$ per merger
there. There are only $O(r)$ such mergers on nonfixed
bricks. In particular the possibly very many rounds
on fixed bricks never involve replacements. Together
with the two exchanges the distance charge is at most
$2m X^{3\cdot10^6}$. The sum of the birth allowances
on affected bricks is at most $3m$ by monotonicity,
the high count and the extra movement bound.
Consequently
\begin{equation}\label{eq:optmargin}
                F_j\le H^{60} v m < B_j/8 .
\end{equation}
All these comparisons are for the actual cost of
the image, implying also the window inequality at
minimum cost. The half-box margins follow from the
same length bounds by Section~\ref{sec:tracking}.
At a center update one may choose the tile of one
successful image of diameter at most $R_* P_h/4$.
Every other image is within the required radius,
even after additional prescribed pins and the
permitted extra movements. Thus the margin statements
hold inductively.

In particular, when \eqref{eq:optstable} holds on a
candidate restriction with $q=p$, the rounds of
Section~\ref{sec:optwide} after the price give in
the parent a translate of
$(m X^{-4\cdot10^7})P_h$ within $\mathcal W$, with
$Q_p\le B_j$. Apply those rounds near an image
just after installation and use \eqref{eq:optmargin}
and the converse after \eqref{eq:optpos}.
All these assertions apply to the unretained trial's
own calculation. In particular no hypothetical future
choices of the scalar are required.

The translate just obtained also proves the essential
scale comparison when there is no descent or activation
at the required member:
\begin{equation}\label{eq:optminimal}
                       h<2G_V(p_*)/\omega .
\end{equation}
Indeed, compare the ordinary centered losses at the
image matched to $p_*$, of loss at most $\omega h$ at
that price. Nonnegativity of its loss at $p$ and
\eqref{eq:optfine} imply
\[
  0\le \sigma(p_*)-\sigma(p)
                 \le \omega h+2R_* h/R_*^2 .
\]
On every point of the translate inside the current
box we therefore have
\[
 D_{p_*}\le B_jh/\lambda_a +\omega h+
                     (2+H^3)R_*h/R_*^2<R_*h/2 .
\]
Its radius is larger than required in \eqref{eq:optscale},
so minimality of $h$ proves \eqref{eq:optminimal}.

\section{Choosing calls at a price}
\label{sec:optcalls}
Here is the order of the calculation. At a node of
positive projected dimension make the unpriced test
first. When it does not give a descent, use the price
list above. For each bin and history alternative compute
the comparison list and ordered sublists. For every
member $q$ of a sublist try the price restriction at
its own $\nu_q$, then the width rounds, then a modular
batch. The three operations use one tentative copy of
the parent. Compare with the body in the parent before
the price. Propose descent if the volume and rank
test accepts, including any retained modular row.
Otherwise test the kernel in the parent using the
priced section of the recovery argument below with
$q$ and its own scale. In detail the known set of
weights used in place of $\operatorname{conv}a(U)$
in $\mathcal O$ is the set of parent means with
$D_q\le R_*h_q$. If one additional direction is
needed, propose the price child with this direction
activated at the parent, followed by restriction of
the map to the child. In both cases the child inherits
$F_j(\nu_q)\le B_j/4$ and all earlier tests. Propagate
centers as in Section~\ref{sec:tracking}. At an activation
the relevant projected parent images are covered by
the priced section. Indeed they can be taken from
the child, since $Q_q\le B_j$ there implies
$D_q\le B_j h_q/\lambda_a<R_* h_q$, and their old
coordinates meet the center condition by the exchange
bound. We have used only the old coordinates of
the child, erasing added units.

When there is neither descent nor activation, use
the failed trial in the recovery argument. Impose
all numerical checks and discard proposals without
a site child. Retain one proposing member of smallest
$\nu_q$ per sublist and history, with all its center
choices. If the required $p$ proposes, its own run
satisfies every check, and the retained one has
$\nu_q\le\nu_p$. The local comparisons, accounting
for fixings and margins are then valid there, using
the required member's proof pins. The correct history
guesses are kept independently of which member
was retained. If the required member itself does not
propose, its own tentative calculation supplies
\eqref{eq:optstable} and \eqref{eq:optinc}, the
translate just proved and the modular corrections
\eqref{eq:sitecorr}. In this last case take
$P_1,\Lambda_1$ after the tentative modular batch.
There is no new weight coordinate. The proof product
there projects to the proof parent at the original
$x$ and the corrections at its current $x$ use the
same increments. At an unmarked brick in which $x$
has changed to another least-cost representative,
this last assertion requires care if an earlier record
is itself used in a correction. We address that point
next.

Differences between the actual and replacement
strings in this tentative calculation lie entirely
on the new record, with identical old totals, cost
and local load for the frozen part. A free change
off this record is directly applicable from the
old setting by projection. For a change of the
record itself use its stated final record directly
from the actual old setting. Its increment is
unchanged. At most one disjoint change in the
brick uses the new record, so this works for all
subsets simultaneously. Its projected support
increases by at most $2J$ positions, including a
parent record if necessary. A zero increment may
be omitted. At a brick marked in the meantime
the proof record was never replaced after the
marking and no change is made to that record.
This proves the assertion for correction families,
with projected length per family at most $X^{103}$.
Indeed the construction in Section~\ref{sec:phase}
uses at most $X^{101}$ changes of length at most $J$,
so the resulting length including record symbols
is at most $X^{101}(3J+1)<X^{103}$.
In particular one can take $X^{19000}$ successive
disjoint families, including all previously used
positions among the prohibitions. If projecting
to the parent introduces another occurrence of
the same old record, it must come from a new
record change, so the disjointness convention
already excludes it.

\subsection*{Quantifiers in the choice of a price child}

Fix a prefix following the optimum and keep the following data in the proof for every installed price $i$: its required fine member, its scale, its bin, the scalar of the member actually installed and the supporting pins at installation. The public inequalities and all local equations are those of the installed members. The slopes, scales and coefficients in \eqref{eq:opthistory} and \eqref{eq:optroot} refer to the required members. These two lists must not be interchanged.

Let $\mathcal B$ be any further set of permitted prescriptions at $x$, closing it under the record of each touched brick. Count this closure against the pin budget. Call a child correct if it continues the prefix with the old pins and any permitted such extension. In particular, if there is no correct child, there is none for \emph{each} fixed extension. For this implication the extensions are alternatives, not a union of prescriptions across different trials.

\paragraph{Fix the extension before the price.}
Mark the newly touched bricks as high. A new pin on a free bit specifies its current value. If that bit is subsequently recorded, its value is part of the actual hidden record. At a brick previously unmarked the current setting was an ordinary one. Restricting it to this setting on the prescribed positions cannot enlarge a previous loss at $x$, since the competing set only shrinks. Earlier losses are still measured in their birth products. No new pin is imposed retrospectively on a movement used to establish a previous numerical estimate. In comparisons made now, discard all pieces meeting current pins. A reversal used in an earlier price parent avoids in particular the pins of that parent. The exchange bounds include the newly touched bricks and the extra prescribed bits. Thus the count of exceptions and the old window margins apply to the extended product.

\paragraph{Freeze the comparison before sharing.}
For a permitted $p_*$ choose $h$ by \eqref{eq:optscale} on this product and a fine member $p$ by \eqref{eq:optfine}. Extend the previous forest by the true comparison involving $\nu_p$. If a smaller coefficient is fixed, the dyadic enumeration includes its exact value. Otherwise retain the edge certified by \eqref{eq:optroot}. This selects one of the enumerated histories before any member is removed. All intervals and truncated counts in that history use the same parent. A missed brick satisfies \eqref{eq:optinterval} at the required values, including when high. On a listed brick the substitutions of Section~\ref{sec:optlist} prove the movement estimate for every member $q$ of this sublist with $\nu_q\le\nu_p$. The earlier free movements use the last missed estimate before entry and the listed estimates thereafter. Thus neither the forest nor the proof pins depend on the representative ultimately selected.

\paragraph{Apply the two alternatives in order.}
Run the tentative restriction for $p$ itself. The case $q=p$ is included in the comparison. Admission, quotas, width fixings and the batch extend the same tuple as in the feasibility induction. Least-cost replacement preserves its perturbed cost by optimality and its original bits by uniqueness. The margins \eqref{eq:optmargin} therefore supply an image in a retained tile whenever descent or activation is possible. In that case $p$ is among the proposing members. The chosen proposal $q$ in this history has $\nu_q\le\nu_p$. Apply the comparison again from the unchanged parent, with this $q$. Its own equations give its extension of $x$, and its own center choices include the tile of that extension. No auxiliary assignment from the run for $p$ is copied to the run for $q$. Store the proof reference at the required fine price, since later hidden choices project to its birth product with the supporting pins intact.

Otherwise neither descent nor activation occurred for $p$. Keep its own provisional data for recovery, without replacing them by any other member's data. The failed volume test gives \eqref{eq:optstable}, the kernel test gives the covering alternative and the width translate gives \eqref{eq:optminimal}. The disjoint families use the increments of this same run by \eqref{eq:optinc}. Thus in the absence of a correct child the conclusions hold for every permitted extension separately. This is precisely the order needed when the next set of pins is chosen using a minimizing price in Section~\ref{sec:optrecovery}. The algorithm enumerates ordinary trials only.

\subsection{Accounting for calls and bit lengths}
\label{sec:optcount}
The preceding description uses at most $5r$ price
installations and at most $20r+10$ modular batches
on any path, counting also the unpriced operations.
Indeed, within a prefix the full volume $\Psi$ starts
below $X^{r/100}$ and remains at least one.
An accepted move without a new row, activation or
dimension loss saves at least a factor $X$.
Every new independent modular row saves $X^{36}$.
There are at most $r$ such rows, at most $2r$
dimension losses in all and at most $r$ activations,
since each reduces the kernel dimension. Thus even
a first attempted price beyond the budget would
contradict these bounds. The projected potential
satisfies $\Psi_T\le R_*^{100r}$ by \eqref{eq:activate}
and monotonicity on all other operations. The center
counts over a path multiply to $X^{O(r)}$ by
\eqref{eq:netcharge} and the activation calculation
there. In that calculation a priced section has
the same upper bounds on its projection and the
length in the new coordinate. Require a point
of the priced set within $2R_*P_h$ of the center in
projection. The matching image ensures this on a
required trial. The corresponding difference set
contains $4R_*P$. The
extension of a primitive kernel row therefore
gives the identical spacing and fiber bounds.

The site calculation of Section~\ref{sec:sitecount}
applies with $Y$ as above. The initial number of
sites times $R_*^{25r}$ is at most
$X^{4\cdot10^{13}r}\le Y^{r/10}$ by the root box.
Every child without activation has at most one
lift per parent site, and at most $R_*^{25}$
lifts are needed at an activation. By
\eqref{eq:optpos} and the following comparison the
retained child's projections belong to the enlarged
cap of its own representative. Thus
$\sum(2^a-1)\le r/10$ over the accepted prices.
Here $\log_{v_a} Z\le10^4\,2^a$. At most
$20003\cdot 2^a$ rows are introduced at the price,
including both quota series and the complement equation.
Even with one last tentative calculation and
$2^a\le16r$ its cumulative cost is at most
$20003\cdot22r<\bar k-s$. Thus the row count and
all prefix arguments of the feasibility search hold.
This also verifies the bounds on the
number of auxiliary positions and on the total
increases of $l_u$. None of these proofs requires a
bound on the number of cost scales in a recursive
subproblem.

The additional number of proposals per group is
$X^{O(1)}$: the width classes, $H^{O(r)}$ bins,
the history alternatives and the count sublists.
In the greedy grouping bound the logarithm of the
number of trials can now be $O(r\log X+\log(|I|))$,
using the scale list above. As a result at a node
with $N'$ sites the new bound on the sum of squares is
\[
  \sum_{\text{proposals retained}} (n_a^+)^2
       \le X^{O(1)}(1+\log(|I|))(N')^2 .
\]
The same mass argument applies. The additional factor
$(1+\log(|I|))^{O(r)}$ is absorbed by
$(2r)^{O(r)}(|I|)^{O(1)}$. Thus the number of
nodes is $X^{O(r)}|I|^{O(1)}$. Every tentative
calculation for a nonretained member is paid at its
parent. Even the full number of trials there is just
$X^{O(r)}|I|^{O(1)}$.

Here is an explicit bound for the logarithmic overhead. For $t=\ln |I|\ge0$ and $a\ge1$ the maximum of $(1+t)^a e^{-t}$ occurs at $t=a-1$. Hence $(1+\log_2|I|)^a\le (2a)^a |I|$. With $a=O(r)$ this proves the claimed absorption. This argument would fail for a factor polynomial in $|I|$ at every recursive edge. Only the logarithm of the trial count enters the greedy cover, whereas scanning the full list is charged once at the node.

All local tables use $O(k)$ rows and length and
weight ranges as in Section~\ref{sec:sitecount}.
A cost contributes only a value compared at a
table entry. Width rounds have $X^{O(1)}$ repetitions
and store only discrete data. In addition to the LP
calculations already described for the feasibility search,
the joint hull has one extra coordinate of bit length
polynomial in the perturbed cost length and the bit
length of the number of positions. Projection and
spanning calculations use the same determinant bounds
in dimension $O(k^{O(1)})$.
For choosing a vertex of the optimal slice for the
anchor, one may retain all bit coordinates in the
linear optimization oracle on the product, using
a polynomial number of additional bit perturbations
or successive face optimizations. Only the resulting
discrete choices are carried to the next step.

For clarity, new local multipliers and the $E_i$
are carried between steps, so we verify their bit
cost separately. Use common denominators per brick
for all free bit coefficients at each step. The
new scalar weights $a_{ju}$ are sums of losses of
integral solutions, hence sums with these denominators
and with integer coefficients bounded by the numbers
of positions. The local box multipliers for
\eqref{eq:optres} can be taken at vertices in the
local row space. Their linearity cells have boundaries
$\mu b_t=d_t$ for the current costs, so the denominator
grows by at most a local determinant per multiplier
apart from the incoming common denominator. For the
average include the factor $n$. The residual sums use
these same denominators, including for different bits
of that brick. No sum of rational numbers with unrelated
brick denominators is fed to the next step. Aggregate
budget checks can use integer multiples of $\xi$ for
$l_u$. The row $\Omega$ combines at most $5r$ earlier
denominators from that brick. The affine price family,
centers and their projections have common denominators
of bit length bounded by a fixed polynomial in $k$
times the incoming bound plus the original bit bounds,
as in Section~\ref{sec:sitecount}. The same recurrence
therefore suffices including the local data. The
polynomial number of linear programming variables in
the box tests does not multiply the stored bit length
by the number of columns. Over $O(r)$ levels the
bit bound is $X^{O(r)}|I|^{O(1)}$. Every operation
at a node consequently fits
$X^{O(k)}|I|^{O(1)}$ bit operations.

It remains to show that a successful path always
has a retained continuation in positive projected
dimension, or allows recovery of an optimum. The
following argument uses the scale choice
\eqref{eq:optscale}, the neighborhood \eqref{eq:optnear}
and the failed-trial guarantees of
Section~\ref{sec:optcalls}.

\section{Prices at an optimum and the geometric tests}
\label{sec:optgeometry}

We give the optimization argument in two parts. In this
section we specify the trial properties needed for the
geometric search and prove the recovery theorem under
these properties. We treat the construction of the trials
and the issue of sharing different cost scales separately.
The calculations for feasibility do not use this part.

\subsection{Data and comparisons for linear costs}
After clearing denominators assume that the given costs
are integral. Apply the binary reduction at an optimal
relaxation vertex, using the last observation in
Section~\ref{sec:framework}. Let $c^0$ denote the resulting
cost vector. Use an integral tie rule by multiplying the objective
by $4^{N_0+1}$ and adding distinct powers
$1,4,\ldots,4^{N_0-1}$ in a fixed order of the original bits. Write $c$ for the resulting cost.
The choice gives a unique best original bit string when
feasible and preserves comparisons between unequal
integral costs. All new units have cost zero. Later we
use a second perturbation only for solving a fractional
problem at a single node. Returning a feasible answer
with $c$-cost within $1/2$ of the best $c$-cost suffices
for optimality of the integral objective. We always take
the best verified answer, including answers from other
branches.

Use the current weight map $a$ and projection $T$ of
Section~\ref{sec:tracking}. Let $e=\dim TP$, $P_h=TP$.
Write $\pi$ for the projection on original linking rows,
so $\pi=\pi_0T$. Use an ordinary weight as origin.
For the proof fix the optimum $x$ followed in the hidden
product and the weight $z$ of any ordinary image of it.
Thus $Tz\in b_0+R_*P_h$. As in Section~\ref{sec:terminal}
align the hidden weights by
\[
           \widehat a(v)=z+a(v)-a(x).
\]
In particular $\widehat a(v)$ belongs to the current
lattice $\Lambda$, and $\pi\widehat a(v)=\pi z$ implies
the original linking equations. The algorithm does not
know the alignment.

Write $\mathcal X$ for the hidden product with some
positions fixed at $x$, including any prescriptions
inherited for the proof. A record is one position.
The number permitted below is $X^{1000}$. We need room
for $X^{510}$ additional prescriptions at a terminal
node. Throughout the argument use assignments together
with their weights when taking convex hulls. For a
horizontal price $p$ set
\[
 \begin{split}
 d_p(y)&=c y-pT a(y),\qquad
 H_U(p)=\min_{y\in U}d_p(y),\\
 H_{\mathcal X}(p)&=\min_{y\in\mathcal X}d_p(y),\qquad
 G_{\mathcal X}(p)=\delta_0+d_p(x)-H_{\mathcal X}(p),
                         \quad\delta_0=1/16 .
 \end{split}
\]
Use aligned weights on the hidden side in these definitions.
The first line applies to ordinary points. Absolute
translations cancel from all losses. We write
$\|p\|_* = h_{P_h}(p)$ and take the ordinary affine
origins for centers. In particular with $T$ noninjective
the norm here tests horizontal directions only.

For either product $\mathcal D$ let $A_{\mathcal D}(p,l)$
be the set of full weights obtained as means with expected
$d_p$ at most $H_{\mathcal D}(p)+l$. The exchange
bound used below is $E=mX^{3000000}\ll R_*$. With
the record and length estimates of the optimization
search, the following statements hold:
\begin{align}
 A_U(p,l)&\subseteq A_{\mathcal X}(p,l)+EP,
 &A_{\mathcal X}(p,l)&\subseteq A_U(p,l)+EP,
                                               \label{eq:opttransfer}\\
 \left|(F-G_{\mathcal X})(p)-(F-G_{\mathcal X})(q)\right|
 &\le 3R_*\|p-q\|_*,
 & F(p)&=-p b_0-H_U(p).
                                               \label{eq:optlip}
\end{align}
For the first line take a tuple on one side and a
minimizer on the other. Exchange the marked records and
prescriptions, including the record at every touched
brick. Prescribed bits use the values at $x$ on the
hidden side. The exchanges are conformal local zero
sums as in \eqref{eq:termexchange}. The cost sum and
weight sum are conserved. The resulting point near
the initial tuple, in the opposite product, has loss
at most that of the initial tuple. Its aligned difference
costs at most $E$ in $P$, using the two short exchanges
as in \eqref{eq:termexchange}. The extra prescriptions
add at most $2G(1+J)X^{1000}$ bits to the comparison.
Averaging proves both inclusions. The same proof with
the two minimizers for $p$ on one side and $q$ on
the other bounds the difference of the two minimum
increments by $E\|p-q\|_*$. Add the center error to
get \eqref{eq:optlip}. The exchange with $x$ and an
ordinary minimizer gives an ordinary choice near $x$
with loss at most $G_{\mathcal X}(p)-\delta_0$.
This last choice can differ from an ordinary image
in the presence of additional prescriptions. We use
the same window margins for these short changes.

\subsection{What is required of the trial procedure}
\label{sec:optinterface}
A trial can justify a recursive child, possibly shared
with other trials. Such a child has to preserve the
chosen optimum with the revised proof data. If a
correct child is available, no terminal guarantee at
the parent is needed. We state here the precise
properties used when there is no such child. They
are required for each permitted $\mathcal X$. This
quantifier concerns the proof. The algorithm uses
the ordinary data only.

We may assume $e>0$. If $e=0$ all hidden choices have the
same original linking total as $x$. Consequently $x$
minimizes $c$ on the hidden product. Exchange it with
an ordinary minimizer. The resulting ordinary choice
near $x$ is also a minimizer. Use any ordinary minimum as a reference, since the
complementary result of the exchange is a hidden minimum
near that ordinary minimum, feasible in the original problem.
The final distance search suffices.

For a price $p$ satisfying \eqref{eq:optnear} use the least dyadic $h$ with
$G_{\mathcal X}(p)\le\omega h$ and with the specified
width of the projected window at price loss at most
$R_* h$, where $\omega=X^{1000}$. The preliminary
width procedure and the trial construction must give
the following conclusions in the absence of a correct
child.
\begin{enumerate}
\item This dyadic number exists and
\begin{equation}\label{eq:optleast}
            G_{\mathcal X}(p)/\omega\le h<
                         2G_{\mathcal X}(p)/\omega .
\end{equation}
For the strict upper bound it suffices to show the
same width condition at $h/2$. In dimension zero
the width test is vacuous.
\item One of the algorithm's trials uses a price
$q$ at this scale with $\|p-q\|_*\le h/R_*^2$
and $G_{\mathcal X}(q)\le 2\omega h$. This part
refers to the actual trial before sharing. The
calculation tries recovery for every such proposal.
\item The tentative restriction, including its
modular batch, supplies a full-rank body $P_1$ and
lattice $\Lambda_1$ in the parent coordinates, with
\begin{equation}\label{eq:optindex}
      P\subseteq X^4 P_1,\qquad P_1\subseteq P,\qquad
      \Lambda_1\subseteq\Lambda,\qquad
      [\Lambda:\Lambda_1]\le X^3.
\end{equation}
In the proof, at $x$ there are disjoint changes
available in $\mathcal X$ with subset sums covering
a translate of $X P_1\cap\Lambda_1$ by another
subset sum. A family uses at most $X^{103}$ actual
bits and records. We can obtain $X^{19000}$ such
families disjointly. For any one of these changes
the absolute adjusted cost at $p$ is at most
$X^{-20000} h$. Here any added coordinates are
erased. A prescribed position is avoided in the
parent. For disjointness an old record must be
counted if it is changed.
\item The kernel test below certifies coverage
\eqref{eq:optcover} at the actual trial.
\end{enumerate}

We detail the accounting in the last two conditions.
If the tentative restriction drops rank or a modular
row increases rank, allow a child. Also allow a child
if the ratio of normalized volumes is at most
$X^{-2}$ by the spanning tuple estimates, using a
comparison accurate within a factor $X$. The
estimates in dimension $d\le6r$ have this accuracy
by the coordinate bound two and $(2d)^{2d}<X$.
Thus a volume child gains at least $X$, and in
the remaining case $\Psi_1/\Psi>X^{-3}$.
Both factors $\vol P_1/\vol P$ and
$1/[\Lambda:\Lambda_1]$ are at most one, so each
exceeds $X^{-3}$. The cylinder and double-cone
comparison of symmetric bodies gives
$P\subset d X^3P_1$. This proves \eqref{eq:optindex}.
A modular row which increases rank is charged as
in \eqref{eq:phasevol}, even if some dimension has
already been lost. The bound at the root on $\Psi$
therefore suffices for the same depth budgets, with
activations counted separately.

Given the tentative price bound on surviving elementary
changes, the families are from Section~\ref{sec:sitephase}.
Use $N=X^{20000}$ and prohibit all earlier positions,
with the projections of prescribed positions. Count a
whole enlarged record if any part of it is prescribed.
The total used is less than $X^{19110}$. Changes on a
new record use its actual old bits when projected.
If the old record is changed, retain its symbol among
the prescribed positions of the parent. Otherwise the
change is a free kernel vector in the parent and can
be made whenever its changed free bits have the same
values, independently of the old record. The same
holds for an alternative subset. Disjoint families
therefore project to independently applicable choices.
Before projecting, decompose a change into at most $J$
elementary changes in the tentative product. Apply
\eqref{eq:optinc} there. The projection described in
Section~\ref{sec:optcalls} preserves their total increment
including cost. If the record representative changes,
the projected support can grow to $3J$. No estimate on
the costs of a new decomposition in the parent is needed.
The change of price from $q$ to $p$ contributes at
most $h/R_*^2$ on an increment in $P$. The number of
actual bits in an enlarged record which were fixed to
equal values is irrelevant here.

\subsection{The cost-dependent kernel test}
For a trial $(q,h)$ form, in parent coordinates,
\[
 \mathcal O=(A_U(q,R_* h)+4R_*P)
          \cap T^{-1}(b_0+4R_*P_h),\qquad
 K=\mathcal O-\mathcal O,\quad Z_0=K\cap\ker T .
\]
It suffices to use this test if $A_U(q,R_*h)$ has a
point projecting into $b_0+2R_*P_h$. This holds on
a required trial by \eqref{eq:opttransfer} at $x$
and the bound on $G_{\mathcal X}(q)$. In particular
$K\supseteq4R_*P$. With $\Lambda_T=\Lambda\cap\ker T$,
apply the basis test of Section~\ref{sec:tracking} to
$Z_0$. Either we certify
\begin{equation}\label{eq:optcover}
                    \ker T=\Lambda_T+R_*^{-20}Z_0,
\end{equation}
or we activate one direction with support at most
$R_*^{21}$ on $K$ and primitive restriction to
$\Lambda_T$. In the second case allow a child with
the trial restriction. Activate the direction in
the parent coordinates before passing to the restricted
ones. A successful child needs its new ordinary images,
projected to this parent, to belong to $\mathcal O$.
The sufficient window property for these images is
ordinary loss at $q$ at most $R_*h$ and the inherited
center bound. The price construction uses the stronger
bound through its stored constraint. Thus the same
activation estimates and the same count of lifts
at spacing one as in Sections~\ref{sec:tracking} and
\ref{sec:sitecount} apply. One can first tile
$T^+\mathcal O$, then pass to the restricted affine
span, since the new images lie in this set. A change
in the projected coordinates of current images due to
short exchanges is absorbed in the radius $R_*$, as
in Section~\ref{sec:tracking}. Each activation uses
one previously unprojected dimension, so at most
$r$ are possible along a path. This test makes no
assumption about the cost of the old unrestricted
kernel directions.

\subsection{Separation of prices and a finite range of scales}
\label{sec:optgrowth}
Assume the absence of a correct child throughout
the following recovery argument. Two distinct prices
$p_1,p_2$ whose midpoint satisfies \eqref{eq:optnear}
cannot satisfy
\[
     \max\{G_{\mathcal X}(p_1),G_{\mathcal X}(p_2)\}
                       \le 2W\|p_1-p_2\|_*,
                         \qquad W=X^{5000}.
\]
Indeed put $b=\|p_1-p_2\|_*>0$ and use the trial at
$p=(p_1+p_2)/2$. Convexity gives
$G_{\mathcal X}(p)\le 2W b$. In each family the
convex hull of the increments contains a translate
of $XP_1/2$ by rounding in independent lattice vectors
in $P_1$. Take $X^{6000}$ families. Their joint
increments therefore contain in their convex hull a
translate of $X^{5996}P$, by \eqref{eq:optindex}.
The sum of absolute adjusted cost changes at $p$ is
at most $X^{-10000}h$ since each family has at most
$X^{103}$ changes. On each such point the two adjusted cost differences,
relative to $x$, are at least $-2W b$. Since their
average has modulus at most $X^{-10000}h$ and
$h<4Wb/\omega$, the modulus of their difference
is at most $5W b$. That difference is precisely the
evaluation, up to sign, of $p_1-p_2$ on the projected
increment. This contradicts the translate just
obtained.

A minimizing horizontal price $p$ for $G_{\mathcal X}$
exists by ordinary LP duality at the total $Tz$ of
$x$. Write $\gamma=G_{\mathcal X}(p)\ge\delta_0$.
Here is why only midpoints in \eqref{eq:optnear} are
needed. For the reference $\zeta$ at scale $\sigma$
we have $G_{\mathcal X}(\zeta)\le R_*\sigma$. This is
the initial cost bound at the zero price. For an earlier
required fine price it follows from \eqref{eq:optfine}
and inclusion of the later hidden product, with all
supporting pins still enforced. Put $D_*=R_*\sigma/W$.
If $\|p-\zeta\|_*\ge D_*$, choose the point at distance
$D_*$ from $\zeta$ on this segment. Its gap is at most
$WD_*$ by convexity. Pairing it with $\zeta$ contradicts
the preceding conclusion. Thus $\|p-\zeta\|_*<D_*$.
For any $q'$ at distance $t>0$ from $p$ with
$G_{\mathcal X}(q')\le Wt$ use the point on that segment
at distance $t'=\min(t,D_*)$ from $p$. When $t>D_*$,
its gap is at most $\gamma+(D_*/t)Wt\le2WD_*$.
When $t\le D_*$ its gap is at most $Wt$.
The midpoint with $p$ is admissible in both cases.
This is again impossible. In particular the minimizing
price itself is always in the permitted range. We have
proved the uniform estimate
\begin{equation}\label{eq:optgrowth}
 G_{\mathcal X}(q')\ \ge\
           \max\{\gamma,W\|q'-p\|_*\}
                  \quad\text{for all horizontal prices }q'.
\end{equation}
In the segment argument $G_{\mathcal X}(\zeta)\le WD_*$ implies $\gamma\le WD_*$. If $0<t\le D_*$ and $G_{\mathcal X}(q')\le Wt$, minimality gives $\gamma\le Wt$ as well. If $t>D_*$, the shortened endpoint and the minimum both have gap at most $2WD_*$. In either case the midpoint is at distance at most $3D_*/2$ from $\zeta$, so the midpoint restriction in the separation argument is respected.
In dimension zero use the price zero.

\section{Recovering an optimum from a trial}
\label{sec:optrecovery}

\begin{proposition}\label{pr:optrec}
Under the trial properties of Section~\ref{sec:optinterface},
a node carrying an optimum either has a correct child or
admits recovery of an optimum. The work per trial for
recovery is $X^{O(k)}|I|^{O(1)}$, with the local tables
and the bit bounds stated for the price construction.
\end{proposition}

The rest of this section proves the proposition. Work
at a node with $e>0$ with no correct child. All choices
of pins and of a price minimizing a hidden gap are made
only in the proof. The actual algorithm performs the
calculations on ordinary points described below for
each proposed trial.

\subsection{Fixing profitable changes}
Start with the hidden product and its inherited prescriptions.
At each stage $j$ choose a minimizing horizontal price $p_j$
and write $\gamma_j$ for the minimum of the current
gap function. If an elementary change at $x$ saves more
than $\gamma_j/X^{400}$ in $d_{p_j}$, reserve that
change and fix its positions at $x$, also fixing the
record in every touched brick. Each change is in one
brick and has weight in $P$. Stop if there is no such
change, called case A, or as soon as $X^{500}$ changes
have been reserved, called case B. The total additional
number of prescribed bits and record symbols is below
$X^{503}$. The changes are independently applicable.
When a change is free, later changes may use other free
positions of the same brick. Its zero local increment
makes it compatible with all of them.

Denote the final product by $\mathcal X$, the price by
$p$ and the minimum by $\gamma$. We have
$\gamma_{j+1}\le\gamma_j$ by restriction. Evaluating the
new gap at $p_j$ and using \eqref{eq:optgrowth} gives
\[
           W\|p_{j+1}-p_j\|_*\le\gamma_j.
\]
A change reserved at step $j$ has horizontal increment in $P_h$. The drift of its saving up to the last price is bounded by the sum of the consecutive dual distances, at most $X^{500}\gamma_j/W=\gamma_j X^{-4500}$. Its initial saving exceeds $\gamma_j X^{-400}$. This comparison uses the gap at the time of reservation, before replacing it by the smaller final gap.
Thus each reserved change still saves at least
$\gamma/(2X^{400})$ at $p$. Use the actual tentative
trial $(q,h)$ of \eqref{eq:optleast} for $p$ and its
lattice $\Lambda_1$. Put $t=[\Lambda:\Lambda_1]\le X^3$.
In case A use none of the reserved changes. In case B
use a subset whose combined increment is in $\Lambda_1$
and which omits fewer than $t$ changes. In the quotient
group delete nonempty zero subsums from the entire
list until its remainder has fewer than $t$ terms.
Existence follows by repeated partial sums. The deleted
terms are the subset to use. Write $v_g$ for its increment,
zero in A. In B its total saving exceeds $10\gamma$.
In both cases $v_g\in X^{500}P\cap\Lambda_1$.

\subsection{Two collections for the correction}
Use two disjoint collections of $X^{12}$ families each
from the trial. Their changes avoid all prescriptions
used so far. For collection $i=1,2$ let $v_i$ be the
sum of the central subset sums. Then
\[
 v_i\in X^{116}P\cap\Lambda_1,\qquad
 v_i+(X^8 P\cap\Lambda_1)
        \quad\text{is attainable in that collection}.
\]
Indeed any desired displacement $u$ in the second expression
belongs to $X^{12}P_1$. Split it into $X^{12}$ short
lattice vectors as follows. In independent spanning lattice
vectors in $P_1$, round the consecutive multiples
$j u/X^{12}$ with errors in $dP_1$, using the exact
endpoints $0,u$. Consecutive differences lie in
$(1+2d)P_1\cap\Lambda_1$, as needed. Each collection
has total cost change of modulus less than $\gamma/100$
at $p$ for every choice, by the trial bounds.
The total number of positions and symbols used by
both collections is less than $X^{117}$.

Let $\mathcal X_{12}$ fix all those positions at $x$,
including all records of touched bricks. Let
$\mathcal X_1$ fix just those of collection one,
again at $x$, fixing a record only if an alternative
of this collection changes it. Preserve all earlier
prescriptions. A prescribed choice of a collection
can be installed after releasing its pins. This works
at any tuple with those pinned values, since the free
part of an increment and its changed record have zero
combined local discrepancy. In $\mathcal X_1$ a
record remains available for the second collection
if that is the one changing it. The comparison
\eqref{eq:opttransfer} holds with this convention,
since exchanges prescribe the record in any touched
brick even if the record is free on both sides.
None of these last pins is inherited by a child.

\subsection{A neighborhood at low cost}
Let $b\in(W/8)P_h$. There is a mean in $\mathcal X_{12}$
of projected weight $Tz+b$ and adjusted cost at most
\begin{equation}\label{eq:optcheap}
           d_p(x)+
 \begin{cases}
       \delta_0-4\gamma/5 &\text{in case A},\\
       \gamma &\text{in case B}.
 \end{cases}
\end{equation}
For a horizontal row $\lambda$ put
\[
 \Phi(\lambda)=
  \max_{y\in\mathcal X_{12}}\big\{d_p(x)-d_p(y)
                         +\lambda T(\widehat a(y)-z)\big\}.
\]
Take a minimizer of $d_{p+\lambda}$ on $\mathcal X$
and decompose its difference from $x$ into disjoint
elementary changes. Drop the changes touching the
new pins. There are fewer than $X^{118}$. Their
saving at $p$ is at most $X^{-282}\gamma$ in A by
the stopping rule, and at most $\gamma-\delta_0$ in B
since they could be made together from $x$. Thus
\[
 \Phi(\lambda)\ge
 \max\{\gamma,W\|\lambda\|_*\}-\delta_0-X^{118}\|\lambda\|_*
 -
 \begin{cases} X^{-282}\gamma &\text{in A},\\
                \gamma-\delta_0 &\text{in B}.
 \end{cases}
\]
The bound uses \eqref{eq:optgrowth} before the new pins.
In case B the total saving of the dropped pieces is at most $\gamma-\delta_0$ because those pieces together define a single choice in the unpinned product. Counting each of them separately with this upper bound would introduce a spurious factor $X^{118}$.
The infimum of $\Phi(\lambda)-\lambda b$ is the greatest
mean saving at the requested projection, by LP duality.
Finiteness from below implies feasibility by separation.
For the lower bound substitute $(W/8)\|\lambda\|_*$
for $\lambda b$ and minimize at $\|\lambda\|_*=\gamma/W$.
This proves \eqref{eq:optcheap}.

Explicitly, put $\alpha=1/8+X^{118}/W$. Before the case-specific subtraction the infimum is bounded below by
$(1-\alpha)\gamma-\delta_0$, since $\max\{\gamma,Wt\}-\alpha Wt$ decreases up to $t=\gamma/W$ and increases afterwards. In A use $1-\alpha-X^{-282}>4/5$. In B subtracting $\gamma-\delta_0$ leaves $-\alpha\gamma\ge-\gamma$. This verifies both signs in \eqref{eq:optcheap}.

Write $u=v_g+v_1$. Apply \eqref{eq:optcheap} at
$b=-T(u+v_2)$, which is permitted by the length
bounds. At this mean release the second collection
and use its alternatives. The convex hull of
$X^8P\cap\Lambda_1$ contains $P$. Indeed use
independent spanning vectors of $\Lambda_1$ in
$P_1\subseteq P$ and round within $dP$.
Consequently there is a point $w$ with $Tw=Tz$ such
that every element of
\begin{equation}\label{eq:optball}
                           w-u+P
\end{equation}
is an aligned mean of $\mathcal X_1$ with adjusted cost
at most $d_p(x)+b_1$, where $b_1=\delta_0-3\gamma/4$
in A and $b_1=2\gamma$ in B. The point $w-u$
uses the central subset of the second collection.
The offset $u$ is only a translation, not an asserted
change applicable at arbitrary fractional points.

For this trial $w\in\mathcal O$. In fact, at $w-u$
the $q$-loss in $\mathcal X_1$ is at most
\[
      2\gamma+G_{\mathcal X}(q)+X^{501}\|q-p\|_*
                                                    <R_* h .
\]
This follows by comparison with $x$ and $Tw=Tz$.
Use \eqref{eq:opttransfer} and add $u\in X^{501}P$.
Conversely every $y\in\mathcal O$ has $y-u$ within
$6R_*P$ of a mean in $\mathcal X_1$ of adjusted
cost at most $d_p(x)+2R_*h$. To see this, apply
\eqref{eq:opttransfer} to a witness in $A_U(q,R_*h)$.
The resulting mean has $q$-cost at most $d_q(x)+R_*h$.
Its projection differs from $Tz$ by at most $11R_*P_h$,
so the change from $q$ to $p$ costs less than $R_*h$.
The displacement includes $4R_*P$, the exchange error
and the translation by $u$.

\subsection{A list of lattice points}
Choose $c_1\in\mathcal O$ with
$c_1+\rho K\subseteq\mathcal O$, $\rho=1/(4d+4)$,
and put $\eta=R_*^{-6}$ and $n=(1-\eta)w+\eta c_1$.
Using \eqref{eq:optball} and the preceding converse
estimate we obtain
\begin{equation}\label{eq:opttube}
       n-u+\eta\rho K+\tfrac12 P
          \ \subseteq\
       \{\text{aligned means in }\mathcal X_1
                 \text{ with }d_p\le d_p(x)+b_2\},
\end{equation}
where $b_2=\delta_0-2\gamma/3$ in A and $3\gamma$ in B.
Indeed $6\eta R_*+1/2<1-\eta$ and
$\eta(2R_* h+|b_1|)<\gamma/100$.

The algorithm needs a lattice point $y$ with $Ty=Tz$,
$y-z\in\Lambda_1$ and $y-u$ in the left hand side of
\eqref{eq:opttube}. It knows none of $z,u,\Lambda_1,w$.
Use the net, projection enumeration and nearest-plane
calculation of Section~\ref{sec:terminal} with the current
$\mathcal O,K$. In addition try every integer $t'$ from
one to $X^3$. For the projection use all
\emph{sites at the parent}, prescribing the entire
horizontal total. This list contains $Tz$ by the
window invariant. It would be insufficient to prescribe
just $\pi z$, since an unbounded price can act on the
other horizontal coordinates. For each affine lattice
of fixed horizontal projection enumerate its cosets modulo $t'$ times its
difference lattice. There are at most $(t')^d$ such
cosets by an integral basis. Apply nearest-plane rounding
separately to each. Keep the resulting points as a list.

Here are the details ensuring coverage. Use $t'=t$ and
the coset $z+t\Lambda_T$. By \eqref{eq:optcover} and
$Tw=Tz$, some lattice point of this coset lies in
\[
           n+5\eta R_*P+t R_*^{-20}Z_0 .
\]
Indeed first shift by $5\eta R_*P$ to correct the
projection of $n$, then round in $t\Lambda_T$.
The closest net point to $n$ within $R_*^{-12}K$
therefore has a coset member within
$D_0=R_*^{-11}K+R_*^{-4}P$. The nearest-plane bound
in Section~\ref{sec:terminal} gives a listed point $y$
within $R_*D_0$ of this net point. Then $Ty=Tz$,
$y-z\in t\Lambda_T\subseteq\Lambda_1$ and
$y-u$ lies in \eqref{eq:opttube}. Indeed, multiplication by the index $t$ annihilates the finite group $\Lambda/\Lambda_1$, even if the group is not cyclic. Thus $t\Lambda_T\subseteq\Lambda_1$. The lattice covering loss is $tR_*^{-20}\le R_*^{-19}$, and the final two errors satisfy $R_*^{-12}+R_*^{-10}\le\eta\rho$ and $R_*^{-3}<1/2$.
The zero kernel
case simply uses $z$ at its prescribed projection.
This is the only use of the small quotient index in
the enumeration. The number of additional trials is
$X^{O(r)}$.

\subsection{Rounding and recovering the correct value}
For the next argument add to $c$ a perturbation
using all current bits, including fresh units,
with distinct powers of $B=4X^r+1$. Divide these
powers by a common power of $B$ large enough that
their sum is below $1/(10000 X^r)$. Call the result
$c'$. For example, on $n'$ bits use exponents
$1,\ldots,n'$ and divide by $B^{n'+10}$. Fixed
surplus bits can be omitted from this perturbation.
The diameter argument of Section~\ref{sec:terminal}
holds for $c'$ after subtracting any full price.
Indeed a relation on disjoint changes with coefficients
of modulus at most $X^r$ must first cancel the integral
cost part, since the total absolute contribution of the
perturbation in that relation is less than one. Its
highest nonzero power cannot then cancel. Thus two
minimizers on the same product at a given full price
differ on at most $dJ$ bits, with weight difference
in $dP$.

At the successful listed point $y$ minimize expected
$c'$ in $\mathcal X_1$ with aligned mean $y-u$.
This is only an existence argument. The supporting
full price from LP duality shows that every support
tuple is within $dP$ in weight of the mean. Take one
such tuple $v$ of adjusted cost $d_p(v)$ at most
$d_p(x)+b_2+1/100$ by averaging and
\eqref{eq:opttube}. Decompose $v-x$ in $\mathcal X_1$
into independent elementary changes. Undo fewer than
$t$ changes at $v$ with the same combined residue
modulo $\Lambda_1$ as $\widehat a(v)-z$. Existence
follows by deleting zero subsums as before. Write $v'$
for the result. In case A the increase in adjusted
cost is at most $t\gamma/X^{400}$, since these changes
were available at $x$ in $\mathcal X$. In B the
increase is at most $\gamma-\delta_0$, since they
could have been installed together at $x$. We now have
\[
          y-u-\widehat a(v')\in(d+t)P\cap\Lambda_1 .
\]
Release collection one, install its central subset with
this correction, and make the reserved gains selected
earlier. The prescribed values on their supports are
still present. Their combined increment is
$v_1+y-u-\widehat a(v')+v_g=y-\widehat a(v')$.
We obtain a tuple $\widetilde x$ of weight $y$.
Since $Ty=Tz$, its original constraints hold and its
cost change from $x$ equals the adjusted cost change.
In case A this is at most
\[
   \delta_0-2\gamma/3+1/100+t\gamma/X^{400}+\gamma/100<1/2.
\]
In B the upper bound is
$3\gamma+1/100+\gamma+\gamma/100-10\gamma<1/2$.
Thus $\widetilde x$ is optimal in the original problem.
It differs from $v$ in fewer than $X^{505}$ bits.

Finally transfer $v$ to an ordinary minimizer at its
supporting full price for $c'$ by the exchange of
\eqref{eq:opttransfer}. The two optimality inequalities
are equalities. There is such a minimizer within $E$
bits of $v$ and within $2R_*P$ in weight of $y$.
Enumerate $\Lambda\cap(y+2R_*P)$ and solve the
ordinary fractional problem minimizing expected $c'$
at each enumerated mean, exactly as in
Section~\ref{sec:terminal}. At the required mean
every recovered support tuple differs from the above
ordinary minimizer by at most $dJ$ bits. The final
search within $3R_*$ original bits therefore contains
an optimum. Store the least original cost for each
key, including ties arbitrarily, and compare the
answers from all trials. In horizontal dimension zero
one uses the ordinary minimizing reference described
above. The number of operations, oracle calls and
cost bit lengths have the stated bounds. This proves
Proposition~\ref{pr:optrec}.

\paragraph{Completion of Theorem~\ref{th:opt}.}
Start with the binary reduction at an optimal section
vertex. If the original problem has an optimum, follow
the best perturbed original string, initially in the full
product. Use the root cleanup and the initial modular batch.
At a node run the calculations of Section~\ref{sec:optcalls}
and retain the best checked original solution found in
any terminal calculation. Every required trial either
preserves the optimum at some child, with the supporting
prescriptions in the proof, or is covered by the hypotheses
of Proposition~\ref{pr:optrec} if there is no such child.
The proof of that proposition takes fewer than $X^{510}$
additional prescriptions at one node. Even accumulated over
the depth of Section~\ref{sec:optcount} these fit $X^{1000}$.
Induction on the remaining depth now proves recovery,
including the case of zero projected dimension.
If no answer is found there was no feasible string.
By Section~\ref{sec:optcount} the node and trial bounds
and the recovery costs together give
$X^{O(k)}|I|^{O(1)}=(2k\Delta)^{O(k^2)}|I|^{O(1)}$.

\section{Optimization with the product of the local caps}
\label{sec:optmixed}
\begin{theorem}\label{th:optmixed}
For arbitrary rational linear objectives and finite
bounds, the conclusion and running times of
Theorem~\ref{th:mix} hold for optimization, including
the length of the objective in $|I|$.
\end{theorem}

\begin{proof}
Use $D$ and the elementary modifications of
Section~\ref{sec:mixed} throughout the optimization
argument. In particular signed types number at most
$3^{\bar k}B$ per brick, and each determinant estimate
uses the product of the relevant row caps. For the
restart in Section~\ref{sec:optmisshigh}, a changed
recorded column has its original cap in every old
row and cap one in added rows. Cramer's rule using
independent rows therefore costs at most
$\bar k^{\bar k+1}B<D$ per position. A count of
classes times a range of scalar values in
Section~\ref{sec:optlist} still costs $X^{O(1)}$.
This gives the elementary bound and proves the
assertion for $r\ge s$.

For $r<s$ use the local implementation of
Section~\ref{sec:mixed}. We detail the modifications
because the stored prices have unbounded coefficients
in the objective coordinate, and the number of unpriced
rounds can be large.

\paragraph{The record test including cost.}
Keep all passing records implicitly as in
Section~\ref{sec:mixrecords}. The role of tracking
there is played here by fixing a brick. Use the same
linear distance tests and rounded modular labels.
In a nonfixed brick the upper test \eqref{eq:optadmit}
is allowed a transition from $H^{20}\xi$ to
$H^{21}\xi$. This leaves \eqref{eq:optlower} and
\eqref{eq:optvar} unchanged and preserves the factor
$H^{40}$ in the short price calculation. For every
complete choice in the price parent passing the
distance test we have the preliminary bound
\begin{equation}\label{eq:optmixfloor}
                         \mathcal R(y)\ge -(J+1)\xi .
\end{equation}
Use the short completion from the anchor before any
new count equations. Its cost increase at $F_j$ is
at least $-\xi$, since $w$ minimizes $D_j$ and
its loss at $F_j^0$ is at most $\xi$. The surviving
residuals contribute at most $J\xi$ in modulus.
The expression depends only on the proposed record.

Compute an integer approximation $E$ to
$C\mathcal R(y)$ with $C=X^{1100000}$. Besides the
load and weight differences used in
Section~\ref{sec:mixrecords}, include the contribution
of cost to the recorded part of the increment.
Round the \emph{full priced coefficient} of each
recorded bit for this cost contribution after
multiplication by $C$, and apply it to the bit
difference from the fixed anchor. The error on this
part is at most $J$ by the distance test. Round the
other coefficients on weight and load differences
as in that section. The total error is at most $X^4$.
Set $M_0=2X^{1200000}$, $T_0=2CH^{20}\xi$ and
$E_0=M_0/2+E$. By \eqref{eq:optmixfloor} this is
nonnegative on the preceding tests. The test
\[
                        0\le E_0\le M_0/2+T_0
\]
has the required transition in \eqref{eq:optadmit}.
Apply the coefficientwise quotient and remainder
rule of Section~\ref{sec:mixrecords}, imposing the
displayed interval only on the adjusted remainder,
and minimizing the omitted quotients first in the
objective. Since $M_0/2+T_0<M_0$, the first nonzero
quotient is positive, as required in that argument.
All new constraint caps are $X^{O(1)}$. This
implementation retains every record needed at the
actual optimum. No representative substitutions are
necessary.

All other scalar comparisons use only linear
optimization on one current or earlier factor,
possibly with a prescribed distance to one known
string. In particular $z$ in \eqref{eq:optinterval}
is already known when the constraint is tested.
The variables representing earlier modular labels
remain available in a later factor. Pullback of a
price to a later factor is a linear objective in
these variables, the recorded bits and free bits.
Each call uses the actual linear objective after the
omitted quotients. The latter are not incorporated
into the price itself. Thus neither the interval
tests nor the computation of the common anchor
requires a large coefficient in a new constraint.

\paragraph{Bodies, movements and multiplier tests.}
Use the same common length for a recorded pair as in
Section~\ref{sec:mixrecords}, and search for changes
of length at most $J/2$ in the modular and width
calculations. This includes all elementary changes
needed in decompositions and the spanning estimate
of Section~\ref{sec:optwide}. A movement of physical
length $d_0$ between ordinary endpoints now has
increment in $d_0 P$, sufficient for the errors there
and in \eqref{eq:opttwo}, including
$X^{-9\cdot10^8}d_0$. On a free kernel the stronger
$d_0 P/J$ estimate is unchanged. For bounds on
individual price increments, the normalized pair
residual is bounded by the previous estimate since
the common length is at least one. For the image
comparisons the additional charge of at most $J$
per changed record fits the stated length margins.
The search near the final reference and the
construction of all short increment lists use the
same local oracle and the same output coordinates
as for the mixed-cap feasibility problem.

Use Sections~\ref{sec:mixvol} and~\ref{sec:mixbook}
for the index, norm, coefficient bound and real
update factors. In particular use the new larger
$M_u,M_u^+$ with sixth powers of the estimated
ratios. The modifications of the weighted proof
in Section~\ref{sec:optmovement} alter only the
wrong-endpoint errors and the treatment of excluded
positions. The dependence on the extension bound
$K(O,F)$ is unchanged. Thus the two displayed
threshold and distance estimates following
\eqref{eq:mixsame} in Section~\ref{sec:mixvol}
apply with the current $A,L_0$. Since $\rho\le D$
and $D^{10}< X$, the public lower threshold before
switching still exceeds $X^{-11\cdot10^5}$,
and the lower bound in every case exceeds
$X^{-14\cdot10^6}$. The containment of surviving
sets and the weighted estimates still hold.
The estimate in \eqref{eq:optend} used only a
distance below $J$ at a nonfixed brick.

For the modular calculation use
Section~\ref{sec:mixphase} with $N=X^{20000}$.
Each explicit deletion has size at most $X^{20010}$,
so use $X^{21000}$ instead of $X^{140}$ as the
additive term, with the fixed-brick baseline
$X^{30000}l_u/\xi$. The separate second-set and
switch estimates use the increased baselines of
Section~\ref{sec:optstart}. All pin prohibitions fit
in the reserve accounting there.

\paragraph{Rounding an index only once over all rounds.}
The number of rounds in Section~\ref{sec:optwide}
could exceed the number of modular tests. During a
single such operation the reference is unchanged,
and the round choices do not use the intermediate
allowances. In a brick touched $w_0>0$ times let
$S,S'$ be the initial and final sets for one chain.
Use the real ratios in its proof throughout the
rounds. At equal ranks the estimate
\eqref{eq:mixsame} uses just the ratio and the
additive charge. At a loss of rank $a$ the bound
$H^{100a}(I_{\rm before}/I_{\rm after})^6$
of Section~\ref{sec:mixbook} suffices. The small
deletions and multiplicity cleanup need only
$X^{21000}$ in additive charges per touched round
before applying these factors. With $a_0$ the total
rank loss, the resulting bound is therefore at most
\[
  H^{100a_0}
       \left(\frac{I_S}{I_{S'}}\right)^6
                       (A+w_0 X^{21000}).
\]
Here one can start $A$ at the larger of the incoming
allowance and the baseline for the final $l_u$,
including prospective fixing. No new equations
are added during these rounds. Compute a single
upper estimate of $I_S/I_{S'}$ for this expression.
This adds at most one ratio estimate per operation
in the chain of Section~\ref{sec:mixbook}.
In particular the rounding cost before taking powers
is at most
\[
 (1+H^{-2})^{(20r+10)(H(2s_0+4)+4)}<2 .
\]
To check the strict inequality, let $M=(20r+10)(H(2s_0+4)+4)$. Then $M/H^2\le 300r s_0/H$. Here $H=10^6s_0\lceil\log_2 X\rceil$ and $\log_2 X\ge r$, so $M/H^2<\ln 2$. Apply $\ln(1+H^{-2})\le H^{-2}$. The rounding is done after the exact ratios telescope, not after each of the potentially many width rounds.
The accumulated additive terms still fit the increase
of $l_u$ as in Section~\ref{sec:optwide}. Restarts
need a new chain only from the restart itself.
This completes the numerical checks for this
implementation.

All local queries now have the local oracle cost of
Section~\ref{sec:mixed}. The cost coefficients used in
the lexical comparison have bit bounds polynomial
in the stored data, and only the individual genuine
prices, multipliers and discrete choices are carried
to the next step. The construction of
Section~\ref{sec:optcount} therefore uses
$X^{O(r)}|I|^{O(1)}$ such queries or ordinary
polynomial calculations. Substitution of the value
of $D$ proves the assertion.
\end{proof}

\section{Consequences and the remaining row factor}\label{sec:ext}

\begin{corollary}[Other bounds and objective functions]
Theorem~\ref{th:full} extends to linear optimization with
missing interval endpoints, including detection of unboundedness.
On finite intervals it also applies to separable integer-valued
costs with nondecreasing first differences. In the latter
statement include in $|I|$ uniform bounds on the bit length
and cost of a function evaluation at an admissible argument.
\end{corollary}

\begin{proof}
For missing endpoints shift or reflect a singly bounded variable
and split a free variable into a difference of nonnegative ones.
This keeps the caps unchanged. Temporarily put the problem
in nonnegative equality form, with slack equations for the
remaining upper bounds. Suppose there are $q$ independent
equations and $t$ variables, and let $M$ bound the absolute
values of all entries and right-hand sides, with $M\ge1$.
Every vertex and every primitive integral extreme ray
has entries at most $q!M^q$ in modulus. For vertices this is
Cramer's rule. The positive support of an extreme ray
has nullity one, so a vector of minors on that support
suffices. The zero-row case is immediate.

The polyhedron is pointed. By the vertex and ray
representation and conic Carath\'eodory, a feasible
integer point is a convex combination of vertices plus a
nonnegative combination of at most $t$ such rays. Subtract
the integer parts of their multipliers. This leaves an
integer point with coordinates at most $(t+1)q!M^q$.
Use this cap on the split variables, retaining the original
intervals and dropping the temporary slack equations. It has
polynomial bit length. After establishing integer feasibility
check the recession cone for negative cost by linear
programming. A negative rational ray can be scaled to an
integer direction, proving unboundedness. Otherwise the
subtraction never increases cost. Thus the capped linear
problem attains the true optimum. No extra local or linking
rows enter the algorithm.

Now take finite boxes and a separable convex cost. Find a
feasible point first. Let $G_0=(3s)^s B$. Every difference
between feasible points is a sign-compatible sum of kernel
vectors of one-norm at most
\[
                       g_0=G_0(2raG_0+1)^r .
\]
Indeed partition each brick difference into minimal signed
local zero sums of length at most $G_0$. Their linking
images, of maximum norm at most $aG_0$, sum to zero.
Partition again into minimal zero sums. The two length bounds
follow by Steinitz, with row scaling in the first application.
The support reduction of Section~\ref{sec:framework} with
$t$ the total original width now gives $O(t\log(2tg_0))$
distinct vectors for a difference to an optimum. Splitting
multiplicities into powers of two uses polynomially many
scaled vectors. Each of them is feasible from the current
point. Their improvements sum to at least the total gap,
since every move is in the direction of the optimum in
each coordinate and successive marginal costs are nondecreasing
in that direction.

For each power of two $\lambda$ up to the largest interval
length, introduce for variable $i$ and sign $\sigma=\pm1$
up to $g_0$ bits, stopping when $x_i+\sigma j\lambda$
would leave the interval. Use signed matrix columns with
right-hand side zero, and linear cost on bit $j$ equal to
\[
 f_i(x_i+\sigma j\lambda)-f_i(x_i+\sigma(j-1)\lambda).
\]
The common scale cancels from the equations. No length row
is needed. A minimum can be put in prefix order for each
sign, since these differences are nondecreasing. Cancel
opposite bits at the two ends of the prefixes. This leaves
all equations valid and never increases cost, by convexity.
The resulting objective is the true change. All short steps
at the given scale were available, so taking the best answer
closes an inverse polynomial fraction of the current gap.
The integrality and bit bound on costs give polynomially many
iterations. Expanding by $2g_0$ and using a fixed polynomial
in the expanded length respects Theorem~\ref{th:full}, since
\[
 \log(2g_0)=O\big(r\log(2r)+rs\log(2s)+r\log(aB)\big).
\]
\end{proof}

A linking or local inequality can also be represented by
one slack variable, using a separate brick with no local
equations for the linking slacks. Unit entries do not
increase the caps. For finite boxes a sufficient bound
on a slack follows by summing the largest absolute term
in each column and adding the absolute right-hand side.
The parameters count rows before the introduction of slacks.

\subsection{An independent bound by Graver augmentation}
\label{sec:JSaugmentation}
Theorem~2 of our earlier preprint~\cite{JS} establishes, for bounded generalized $n$-fold programs, the following parameter factor for both linear and separable discrete convex objectives:
\[
  2^{O((r+s)\log^2(2(r+s))+r^2s\log(2rs))}
  \Delta^{2r(r+1)(s+1)}.
\]
The input factor is polynomial (including oracle costs and answer lengths in the convex case). This result uses the ordinary few-row algorithm, rather than the price restrictions of the present paper. We retain it as an alternative and refine it to different caps. In particular it provides an independent route, conditional only on the ordinary solver (F), for the convex objective case.

\begin{proposition}[Separated caps in the augmentation approach]
\label{prop:jsaug}
Assume (F), and write $d=r+s$, $a=\max(1,\Delta_A)$ and $b=\max(1,\Delta_D)$. For finite integral boxes, both linear and separable discrete convex optimization can be solved deterministically in
\[
 2^{O(d\log^2(2d)+r^2s\log(2rs))}
 a^{2r(r+1)}b^{2rs(r+1)}|I|^{O(1)}.
\]
If $B$ bounds the product of the local row caps, and $a_j$ are the individual linking caps, the coefficient factor may instead be
$(\prod_{j=1}^r a_j)^{2(r+1)} B^{2r(r+1)}$.
\end{proposition}
\begin{proof}
We use the short-move decomposition from Section~\ref{sec:ext}. First take uniform caps and put
\[
 W=(2sb+1)^s,\qquad G=W(2raW+1)^r,\qquad R=aG.
\]
Every conformally minimal nonzero integer kernel vector of the full block matrix has one-norm at most $G$: decompose the signed coordinates within each brick into minimal local zero sums, of length at most $W$ by Steinitz; their linking images lie in the $r$-dimensional box of radius $aW$. A minimal outer zero sum uses at most $(2raW+1)^r$ such pieces, again by Steinitz. It follows that every prefix of the linking contributions of a Graver direction, in the given brick order, has norm at most $R$.

At a feasible point $x$, consider all powers of two $\lambda$ not exceeding the maximum interval length. Let $J_{ij}$ be the integer interval
\[
 [-G,G]\cap
 [\lceil(\ell_{ij}-x_{ij})/\lambda\rceil,
   \lfloor(u_{ij}-x_{ij})/\lambda\rfloor].
\]
For each brick $i$ and $p\in[-2R,2R]^r\cap\Z^r$, compute the minimum change $C_i(p)$ under $B_i y=0$, $A_i y=p$ and $y_j\in J_{ij}$. The objective is
$\sum_j(f_{ij}(x_{ij}+\lambda y_j)-f_{ij}(x_{ij}))$.
It is discrete convex because each marginal is a sum of $\lambda$ consecutive original marginals. A value query is implemented with two in-domain queries. Infeasible entries are set to $+\infty$ and a minimizing witness is stored for every finite entry. Proposition~\ref{fewordinary}, with accuracy one, gives a cost per entry of
$2^{O(d\log^2(2d))}(a^rb^s)^2|I|^{O(1)}$.

Use the state set $S=[-R,R]^r\cap\Z^r$ and initialize $D_0(0)=0$, $D_0(z)=+\infty$ for $z\ne0$. For $i=1,\ldots,n$ compute
\[
 D_i(z)=\min_{z'\in S}\{D_{i-1}(z')+C_i(z-z')\}.
\]
A finite path to $D_n(0)$ concatenates into a legal step; the zero step is available. Every feasible scaled Graver direction appears as a path because its prefixes belong to $S$. Thus the minimum dominates all such directions at that scale. The conformal decomposition and power-of-two argument above imply that some scaled short move closes an inverse polynomial fraction of the objective gap. For rational linear costs clear denominators; for rational exact oracle costs assume a polynomial bound on all answer bit lengths. The difference between distinct objective values is then bounded below by the reciprocal of a number of polynomial bit length (multiply the denominators at the two assignments), so polynomially many iterations suffice. When no improving path exists the point is optimal. A starting point is obtained by adding positive and negative artificial unit columns for the residuals of the local and linking equations, and minimizing their sum. The linking artificial variables may be placed in the first brick. Residuals have polynomial encoding length; a zero minimum gives feasibility, whereas a positive minimum proves infeasibility.

The parameter-dependent cost of an iteration, apart from polynomial input factors, is
\[
 O\big((4R+1)^{2r}+(4R+1)^r
      2^{O(d\log^2(2d))}(a^rb^s)^2\big).
\]
We have
$R\le 2^{O(rs\log(2rs))}a^{r+1}b^{s(r+1)}$.
Since $r(r+1)\ge2r$ and $rs(r+1)\ge2s$, the displayed cost is bounded by the claimed expression. The number of scales, the logarithm of the gap, and the encoding lengths of the auxiliary problems are polynomial in $|I|$.

For unequal caps use $W=(3s)^s B$ and the rectangular outer box with coordinate caps $a_jW$. Scaling each row before applying Steinitz bounds the outer length by $\prod_j(2ra_jW+1)$. Thus take $G=W\prod_j(2ra_jW+1)$ and the state box with coordinate radii $a_jG$. Its size is at most
$2^{O(r^2s\log(2rs))}(\prod_j a_j)^{r+1}B^{r(r+1)}$.
The local-call coefficient factor is $(B\prod_j a_j)^2$ by Proposition~\ref{fewordinary}. Squaring the state size dominates that factor times the state size, as in the uniform-cap calculation, and proves the assertion.
\end{proof}

\paragraph{Comparison of the row factors.}
For a single linking row, the alternative is
\[
 2^{O(s\log^2(2s))}a^4 b^{4s}|I|^{O(1)}.
\]
For constant $r$ it has the same asymptotic row exponent $O_r(s\log^2(2s))$ as Theorem~\ref{th:full} but makes the powers of the caps explicit. At $r=s=k$, the earlier augmentation factor is $2^{O(k^3\log(2k))}$ with a cubic common-cap exponent, compared with $2^{O(k^2\log(2k))}$ and a quadratic common-cap exponent for the price construction. For $r\ge s$ the price construction can therefore be preferable, especially when $s$ grows. These are upper-bound comparisons, not separations between actual running times. Taking the minimum of the applicable estimates is legitimate. In particular, Theorem~2 of~\cite{JS} does not imply the stronger few-row scale assumptions in the secondary-results supplement, and does not by itself establish an additive or nearly linear input term.

\paragraph{Scope: relative row relaxation.}
A different Hexagon preprint, by Chen, Chen, Jansen, Schumacher and Zhang~\cite[Theorem~1.1]{RA}, treats relative violation of the finite right-hand sides, with nonnegative data in relaxed rows and no deterioration of a linear objective. It gives $(2/\varepsilon)^{O(r+s)}|I|^{O(1)}$ when all rows may be relaxed and $2^{O(t)}(2/\varepsilon)^{O(r)}|I|^{O(1)}$ when the local rows remain exact and block width is at most $t$. With a common linking matrix it also gives a bound $f(t,1/\varepsilon)|I|^{O(1)}$ preserving linking rows. These bounds allow relative deviations and are not alternatives for exact optimization. The role of the coefficient cap is consequently different from that studied here.

\paragraph{Separating the factors.}
Set $E=rk\log(2k)+\mathbf 1_{\{r<s\}}s\log^2(2s)$.
The elementary inequality $4wxyz\le w^4+x^4+y^4+z^4$
for nonnegative numbers gives
\[
  2^{O(E)}+a^{O(r)}+b_{\rm loc}^{O(rs)}+|I|^{O(1)} .
\]
This change of form need not preserve a prescribed degree
on $|I|$. In particular an additive degree close to one
requires a separate input reduction. It cannot be inferred
from the displayed estimate.

\section{A separate bound that uses the number of bricks}
\begin{proposition}\label{fewordinary}
Let $m=r+ns$. For every fixed $0<\epsilon\le1$ the ordinary
few-row theorem (F) implies
the following time for finite boxes, including separable discrete
convex costs.
\[
 \boxed{\quad 2^{O_\epsilon(m\log^2(2m))}
              (a^r b^{ns})^{1+\epsilon} |I|^{O_\epsilon(1)} .\quad}
\]
One may replace $a^r b^{ns}$ by the product of the actual row caps.
\end{proposition}
\begin{proof}
Set $\delta=\epsilon/3$, $T=\sum_{j=1}^m\lceil\log(2c_j)\rceil$,
$h=\lceil\delta T/m\rceil$, and $R=2^h$. Expand each coefficient
with the sign of the coefficient on its digits. For a row with
$k_j=\lceil\lceil\log(2c_j)\rceil/h\rceil$ digit forms $v_\nu(x)$
and demand $d$, impose
\[
 v_0(x)+Rz_1=d,\qquad
 v_\nu(x)+Rz_{\nu+1}=z_\nu\quad(1\le\nu<k_j),\qquad z_{k_j}=0.
\]
The last zero is a constant. For $k_j=1$ the row is simply
$v_0(x)=d$. Back substitution determines the carries uniquely
as the higher digit sums. The first equation then gives the original
equation. After shifting to $0\le x\le u$, absolute carry bounds
$2c_j\sum_i u_i$ suffice, and carries have zero cost.

The new row count $m'$ is at most $m+T/h\le(1+1/\delta)m$.
The common cap is $R$. Hence
\[
 (1+\delta)m'\log R\le(1+\delta)(mh+T)
 \le(1+\delta)^2 T+(1+\delta)m.
\]
Now $(1+\delta)^2\le 1+\epsilon$ and
$T\le\sum_j\log c_j+2m$. Apply (F) with
accuracy $\delta$ and absorb the row terms.
\end{proof}
For $n=1$ this gives power $(1+\epsilon)(r+s)$ on a common cap.
For $n\le r$ it gives at most $(1+\epsilon)r(s+1)$.
A lower bound using an unbounded number of bricks cannot be used to
exclude this improvement at small $n$.

\begin{example}
Let $r=s=8$ and let $n=2$. With the same cap on all entries, the power in the preceding result is $24(1+\epsilon)$. With different caps the contribution is $(\Delta_A^8\Delta_D^{16})^{1+\epsilon}$. The row factor depends on $24$, whereas Theorem~\ref{th:full} has a row factor independent of $n$. Thus the minimum of the two bounds is useful even for explicit input.
\end{example}
\section{Conclusions and outstanding proof checks}
The principal target is the explicit row factor with separate coefficient powers. The local count-extension step and selected Fourier, lattice and arithmetic estimates have been checked independently. The essential remaining verification is a single induction over every restriction: actual record strings must stay compatible with all earlier restrictions, both endpoint bounds must hold over their full domains, ordinary images must exist, and earlier price windows and centers must persist. This must be combined with the separate arbitrary-precision optimization verification. No assertion of a complete independent correctness certificate is made. The independent few-brick and augmentation bounds require (F), not the continuation argument. The checked few-row theorem also refutes both ITCS ILP conjectures; the independent checks of the novel continuation and optimization proof remain necessary. A better prefactor for ordinary few-row optimization, a smaller balanced row exponent, and an absolute nearly linear input term remain natural questions.
\paragraph{Acknowledgment.} Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation), project 453769249, \emph{Fine-grained complexity and algorithms for scheduling and packing}.
\paragraph{AI Use.} ChatGPT assisted in developing arguments, comparing bounds, checking intermediate calculations and editing the text. These checks do not constitute independent verification.

\end{document}